\documentclass[11pt]{article}
\usepackage[a4paper,margin=25mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{mathtools}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Minimizing the real p-frame potential for d+2 unit vectors},
            pdfauthor={Zhiqiang Xu, Zili Xu}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\R}{\mathbb R}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\E}{\mathcal E}
\allowdisplaybreaks
\numberwithin{equation}{section}
\title{Minimizing the real $p$-frame potential\\for $d+2$ unit vectors in $\mathbb R^d$}
\author{Zhiqiang Xu, Zili Xu}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We minimize the real $p$-frame potential of $N=d+2$ unit vectors in $\R^d$. For five vectors in $\R^3$, we resolve the global optimality problem left open by Riley and Okoudjou. We prove that for every $p>2$ the regular pentagon at the latitude they determined is the unique global minimizer up to orthogonal transformations, sign changes and permutations.

For $0<p<2$ we determine the minimum and all minimizers in every dimension. Two regular simplexes grow until the dimension constraint becomes active. In odd dimension $2a-1\ge3$ there is a final transition to a pair of lifted simplexes at $2-(1+o(1))/(2a^2\log 2)$. For $p>2$ we recover every minimizer from a planar system with finitely many critical values. For all sufficiently large $N$, at most nine row directions suffice uniformly in $p>2$, and three lifted simplexes of balanced sizes give the unique minimizing orbit for $2<p\le N\log(27/2)/6$. The balanced lift minimizes for all $p>2$ when $3\mid N$ and fails to minimize for $p\ge3N$ when $3\nmid N$. As $N\to\infty$ in a fixed residue class modulo three with $N/(p-1)$ tending to a finite limit, we determine the constant term in the expansion of $(N/M_p(d))^{1/(p-1)}$, where $M_p(d)$ is the minimum energy. For $3\nmid N$ we express this term by an optimization over two variables. We also obtain the constant term in the reciprocal of the optimal line coherence for each residue class. We use computer assistance for the pentagon and, for odd $N$ with $5\le N\le29$, for exponents just below two.
\end{abstract}

{\small
\begin{quotation}
\end{quotation}
}

\section{Introduction and main results}

Let $X=[x_1\ \cdots\ x_N]$ be a list of unit vectors in $\R^d$,
where $d\ge1$ is an integer and $N=d+2$. For $p>0$ write
\[
 G=X^\top X,\qquad \E_p(X)=\sum_{1\le i\ne j\le N}|G_{ij}|^p,
 \qquad M_p(d)=\min_X\E_p(X).
\]
We allow repetitions and count both orders. Including the diagonal
adds $N$. The minimum exists by compactness. We identify lists up to
a common orthogonal map, sign changes of individual columns and
permutation, and call an equivalence class an orbit. We study all $p>0$.
We use the Euclidean inner product and norm. We write $\tr$ for the
trace, $\mathrm{Id}_r$ for the identity matrix of order $r$,
$\mathrm i$ for the imaginary unit, and $\Re$ and $\Im$ for real
and imaginary parts.

\paragraph{Background.}
The frame potential measures how far a list is from having
all its columns mutually orthogonal. When there are more vectors
than dimensions, some correlations are unavoidable. At $p=2$ the minimizers are
unit-norm tight frames, as shown by Benedetto and Fickus~\cite{bf}. Indeed
\[
 N+\E_2(X)=\tr((XX^\top)^2)\ge(\tr(XX^\top))^2/d=N^2/d
\]
by Cauchy--Schwarz, with equality just when
$XX^\top=(N/d)\mathrm{Id}_d$. The configurations below also show attainment here.

For $0<p<2$, reducing the number of nonzero inner products can lower
the energy even at the expense of tightness. When $N$ is a multiple of
$d$, Ehler and Okoudjou~\cite[Theorem~3.5]{eo} showed that every
minimizer consists of $N/d$ copies of an orthonormal basis up to
sign changes and permutations. This covers $d=2$ here.
For $d+1$ vectors Chen et al.~\cite[Conjecture~4.5]{cg}
predicted successive changes
in the dimension of a single regular simplex completed by orthogonal
vectors. Xu and Xu~\cite[Theorem~1.2]{xx} proved their conjecture.

\paragraph{What changes for two extra vectors.}
For $d>2$ the rank bound in Park~\cite[Theorem~I.1]{park}
and Glazyrin and Park~\cite[Theorem~3.2]{gp} gives $M_p(d)\ge4$
for $1\le p\le2\log(5/4)/\log(3/2)$. It applies to a minimizing
Gram matrix since a minimizer spans, as recalled below. Repeating two distinct
members of an orthonormal basis attains four. The conclusion
extends down to $0<p<1$ because each summand is nonincreasing in $p$.

For $d>2$ we extend the range in which $M_p(d)=4$ to the sharp
endpoint $\log 3/\log 2$. More generally, we settle the threshold
question in the first range $d<N<2d$ of Park's
conjecture~\cite[Conjecture~III.1]{park}, also stated
in~\cite[Conjecture~5.1]{gp}. For $N=kd+m$ with $1\le m<d$,
a balanced repetition of an orthonormal basis uses $m$ basis
vectors $k+1$ times each and the other $d-m$ vectors $k$ times
each. Counting both orders gives the energy
$(d-m)k(k-1)+m(k+1)k=dk(k-1)+2km$.
For $k=1$, Section~\ref{simp:section} shows that this value $2m$
is minimal precisely for $0<p\le\log 3/\log 2$.

For $d+2$ vectors we go further and determine the minimum and
all minimizing orbits throughout $0<p<2$.
The transition exponents for $d+1$ vectors persist as long as
two copies of the optimal simplex fit in $\R^d$. In odd dimension
equal simplex dimensions cannot exhaust the space. We determine
when the two simplexes should share an axis and how their height
then depends on $p$.

\paragraph{Above two.}
Chen et al.~\cite[Theorem~3.7(a)]{cg} identified the optimal four
lines in the plane. For the wider circle problem see also
Riley~\cite[Theorems~1.1--1.2]{ri}. Glazyrin~\cite[Theorems~8 and~10]{gl}
bounded the energy by estimating a moment in the complementary
dimension and constructed optimal codes from tight simplexes.
In complementary dimension two this gives an exact answer when
$3\mid N$. For $3\nmid N$ the equality conditions require three
equal integer multiplicities and cannot be met.

Our first result above two is an exact characterization at
every finite $N$. Theorem~\ref{plus:critical} recovers all minimizing
Gram matrices from a planar system with finitely many possible
values of one scalar. We show that a minimizer has at most two
orthogonal pairs, necessarily disjoint. For sufficiently large $N$
the system needs at most nine planar vectors with integer
multiplicities, uniformly over the entire half-line $p>2$.

We determine the optimal rounding of the three group sizes and
prove that the resulting lift minimizes throughout an explicit
interval growing linearly with $N$. We also give a finite-dimensional
comparison that excludes this lift for $p\ge3N$ if $3\nmid N$.
In the intervening range we determine the first two terms of
$(N/M_p(d))^{1/(p-1)}$ as $N$ grows. The same formula applies
when $p/N$ tends to infinity. The connection with line packing
follows from $\mu_N^p\le M_p(d)\le N(N-1)\mu_N^p$, where
$\mu_N=\min_X\max_{i\ne j}|G_{ij}|$ is the optimal coherence.
In particular, for fixed $N$ we have $M_p(d)^{1/p}\to\mu_N$ as
$p\to\infty$~\cite[Proposition~2.2]{cg}. Theorem~\ref{scale:limit}
refines the packing bound of Bukh and Cox~\cite{bc} for both
nonzero residues of $N$ modulo three.

For $N\ge7$ with $3\nmid N$, the finite planar characterization
remains implicit outside the explicit ranges below.

\paragraph{Five vectors in three dimensions.}
Riley and Okoudjou~\cite[Proposition~1 and Corollary~1]{ro}
proved that the $(5,3)$-Grassmannian frame does not minimize
$\E_p$ for any finite $p>0$ and that no fixed configuration
minimizes $\E_p$ for all sufficiently large $p$. They constructed
regular pentagons at a latitude depending on $p$~\cite[Section~III]{ro}.
These interpolate between a tight frame at height $1/\sqrt3$ for
$p=2$ and the Grassmannian frame at height $1/\sqrt5$ as $p\to\infty$.

We resolve the global optimality problem left open by Riley and
Okoudjou. For every $p>2$, Theorem~\ref{pent:main} shows that their
pentagon is the unique minimizer up to equivalence among all lists
of five unit vectors in $\R^3$. The proof uses a weighted moment
inequality for five points on the circle. Together with
Theorem~\ref{main} and the tight-frame characterization at $p=2$,
this completes the classification for $(N,d)=(5,3)$ for all $p>0$.

\paragraph{Idea of the proof.}
A relation is a vector $c\in\ker X$ with support $\{i:c_i\ne0\}$.
We use the spanning argument of Chen et al.~\cite[Proposition~2.1]{cg}.
In a minimizing list some two columns have nonzero inner product
since $N>d$. If the span were proper,
replacing one of these columns by a unit vector perpendicular to
the span would decrease the energy. Hence a minimizing list spans,
and $\ker X=\ker G$ is a plane by rank--nullity.
Our use of this plane is inspired by the packing argument of Bukh
and Cox~\cite{bc} and its application to frame energies
in~\cite[Lemmas~2.1--2.2]{gp}.

For $0<p<2$ we use the orthogonal projection $P$ onto the plane of relations.
The identity
$\tr(GP)=0$ transfers the problem to an upper bound on a sum of
powers of the off-diagonal entries of $P$. Its equality cases
determine the sizes of the two simplexes. When these no longer fit,
we study a matrix whose columns form a basis of the plane.
We first solve the problem assuming its rows lie on at most three
lines. In a basis obtained from the first derivatives of the energy,
the second variation forces rows on a common line to have equal
length. Three lines then give two simplexes with a common axis.
A curvature argument shows that their heights agree.

To prove the bound of three lines we compare the diagonal of $P$
with that for the mixed pair. Near $p=2$ we need more information.
For $N\ge9$ we remove one row and locate two groups close to two
lines. Comparing the optimality equations at the extreme angles
of each group puts it on a single line. For $N=5,7$ and $p$ close to
two from below, we exclude four or more directions directly.

Above two the same plane plays a different role. A variational
argument turns the second largest eigenvalue of a symmetric
matrix into an exact formula for the minimum. In planar coordinates
the equations have only finitely many distinct critical values.
A quantitative version of Glazyrin's moment bound places the planar
rows near three lines when $p/N$ is small. The angular equations
force each cluster onto a single line. For larger $p$ individual
rows can stay far from the three lines. We keep these rows in
the calculation and show that their contribution is governed by
a regular hexagon. A concavity argument leaves at most two rows
between its vertices in the limit. Counting zeros of the angular
equation then bounds the total number of directions. For five
vectors we use a different normalization and interpolate at the
two distances of a regular pentagon. The proofs above two are
independent of the proofs below two.

\subsection{Configurations below two}

For an integer $j\ge1$ let $\Delta_j$ be the regular simplex
of $j+1$ unit vectors in $\R^j$ with mutual inner products $-1/j$.
Its Gram matrix vanishes on constant vectors and acts by
$1+1/j$ on their orthogonal complement. This proves existence
by factorization and shows that the vertices sum to zero. Write
$I_b$ for an orthonormal list of $b$ vectors for each integer $b\ge0$,
with $I_0$ empty.
The symbol $\oplus$ denotes concatenation in mutually orthogonal
subspaces. Define
\[
 L_j(p)=(j+1)j^{1-p}=\mathcal E_p(\Delta_j),\qquad
 p_j=\frac{\log((j+2)/j)}{\log((j+1)/j)}\quad(j\ge1),\qquad p_0=0.
\]
We use natural logarithms and the same energy convention for
lists of any length. The exponent $p_j$ solves $L_j(p)=L_{j+1}(p)$.

In dimension $d=2a-1$, $a\ge2$, the \emph{mixed pair}
$\Delta_{a-1}\oplus\Delta_a$ has energy
$S_p=L_{a-1}(p)+L_a(p)$. To form the other candidate, take a unit
vector $e$ and two copies $(u_i^+)_{i=1}^a,(u_i^-)_{i=1}^a$ of
$\Delta_{a-1}$ in orthogonal subspaces of $e^\perp$. The \emph{lift}
at squared height $0\le z\le1$ consists of
\[
 e,\qquad
 \sqrt{1-z}\,u_i^++\sqrt z\,e,\qquad
 \sqrt{1-z}\,u_i^--\sqrt z\,e\qquad (1\le i\le a).
\]
Counting ordered pairs within groups, between groups and incident
with $e$, respectively, gives its energy
\[
 A_p(z)=2a(a-1)\left|\frac{1-az}{a-1}\right|^p
             +2a^2 z^p+4az^{p/2},\qquad 0\le z\le1 .
\]

At $p=2$ substitution gives $N+\E_2=N^2/d$ for
$\Delta_{d/2}\oplus\Delta_{d/2}$ when $d$ is even and for the lift
with $z=1/(ad)$ when $d=2a-1\ge3$. This is automatic for $d=1$.

\subsection{The classification below two}

\begin{theorem}\label{main}
Let $0<p<2$. For $d=1$ there is one orbit and $M_p(1)=6$.
For $d\ge2$ put $k=\lfloor d/2\rfloor$.
\begin{enumerate}
\item For $1\le j\le k$ and $p_{j-1}<p<p_j$, the only minimizing
orbit is $\Delta_j\oplus\Delta_j\oplus I_{d-2j}$, of value $2L_j(p)$.
At $p=p_j$ the same value is attained precisely by
\[
 \Delta_b\oplus\Delta_c\oplus I_{d-b-c},
 \quad b,c\in\{j,j+1\},\quad b+c\le d .
\]
If $d=2k$, the pair $\Delta_k\oplus\Delta_k$ is the unique minimizing
orbit for $p_k<p<2$.
\item Let $d=2a-1\ge3$. There is a unique $\tau_a\in(p_{a-1},2)$
satisfying
\[
 \min_{2/5\le t\le1}A_{\tau_a}(t/a^2)=S_{\tau_a}.
\]
It obeys
\[
 \frac12<a^2(2-\tau_a)<\frac1{2\log2},\qquad
 \lim_{a\to\infty}a^2(2-\tau_a)=\frac1{2\log2}.
\]
For $p_{a-1}<p<\tau_a$ the mixed pair alone minimizes the energy,
with value $S_p$. For $\tau_a\le p<2$, let $z_p$ be the unique
solution of the following equation in the indicated interval.
\[
 a\left(\frac{1-az_p}{a-1}\right)^{p-1}
       =az_p^{p-1}+z_p^{p/2-1},\qquad
 2/p-1<az_p<1/a.
\]
For $\tau_a<p<2$ the lift at squared height $z_p$ is the only
minimizing orbit and $M_p(d)=A_p(z_p)$. At $p=\tau_a$ precisely the
mixed pair and this lift minimize, with $S_p=A_p(z_p)$.
\end{enumerate}
\end{theorem}

\paragraph{Scope of the computation.}
Put $C_2=3/4$ and $C_a=0.73$ for integers $a\ge3$.
The proof below two is analytic for even $N$ and for $N\ge31$.
For odd $5\le N\le29$ the main theorem requires interval arithmetic
only when $0<2-p<C_a/a^2$, to bound the number of row directions.
The comparison of the mixed pair with the lift is analytic in every dimension.

\begin{proof}[Proof of Theorem~\ref{main} assuming the results below]
For $d=1$ every product has modulus one.
Section~\ref{simp:section} proves part~1. For part~2,
Proposition~\ref{lift:main} reduces the problem to showing that the
rows of a basis matrix for the relations of each minimizer lie on
at most three lines. The reduction uses the variational
results of Section~\ref{str:sec}, which depend on the projection
estimates of Section~\ref{mix:section}.

For $a^2(2-p)\ge C_a$, Lemma~\ref{mix:main} gives the mixed pair.
Its two simplex relations have disjoint supports, giving just two
row directions. For smaller $a^2(2-p)$ and $N\ge9$ we use the
angular criterion of Proposition~\ref{th:trans26} and the estimates
of Section~\ref{mid:csec}. Theorem~\ref{th:young61} verifies the
criterion for $N\ge31$ and Proposition~\ref{th:middle} for
$9\le N\le29$. For $N=5,7$ the bound follows from Lemma~\ref{sm:main}.
\end{proof}

\subsection{At and above two}

At $p=2$ the trace argument gives $M_2(d)=2N/d$.
Equivalently, the minimizing Gram matrices are precisely
$(N/d)(\mathrm{Id}_N-P)$ for orthogonal projections $P$ of rank
two with diagonal $2/N$. Indeed tightness makes the nonzero
eigenvalues of $G$ equal to $N/d$, and the converse follows by
factorization.

To state the result for $p>2$, take positive integers $n_1,n_2,n_3$
with sum $N$. For $n_i>1$ lift the $n_i$ vertices of
$\Delta_{n_i-1}$ to height $\sqrt{z_i}$ on a common unit axis,
multiplying their original components by $\sqrt{1-z_i}$.
Use mutually orthogonal simplex spaces normal to the axis.
Here $0\le z_i\le1/n_i$. A singleton is the axis vector, with $z_i=1$.
The dimensions add up to $1+\sum_i(n_i-1)=d$.
Write $n=(n_1,n_2,n_3)$ and $z=(z_1,z_2,z_3)$. Put
\begin{equation}\label{plus:cost}
 \mathcal A_p(n,z)=
 \sum_{i:n_i>1} n_i(n_i-1)
       \left(\frac{1-n_i z_i}{n_i-1}\right)^p
 +\sum_{i\ne j} n_i n_j(z_i z_j)^{p/2}.
\end{equation}
This is the energy, since the products between groups are
$\sqrt{z_i z_j}$ and those within a group are $(n_i z_i-1)/(n_i-1)$.

Call the sizes \emph{balanced} if they differ by at most one.
Up to permutation write them as $(m,m,\ell)$ with $|\ell-m|\le1$.
For $p>2$, $b\ge1$ and $v>0$ put
\[
 Z_p(b,v)=\frac1{b+(b-1)v^{1/(p-1)}} .
\]
The \emph{balanced lift} uses
\begin{equation}\label{plus:root}
 z_1=z_2=Z_p(m,1+\xi),\qquad z_3=Z_p(\ell,2/\xi),\qquad
 \xi=\frac{\ell}{m}\left(\frac{z_3}{z_1}\right)^{p/2}.
\end{equation}
We prove that this determines a unique $\xi>0$.

\begin{theorem}\label{plus:main}
Let $p>2$. If $d=1$ there is one orbit of value six.
For $d=2$ the unique orbit consists of the four lines at angles
$0,\pi/4,\pi/2,3\pi/4$ and has value $8\cdot2^{-p/2}$.
For $N\ge5$ the following statements hold.
\begin{enumerate}
\item If $3\mid N$, the only minimizing orbit is the balanced
lift, of value
\[
 N\left(\frac N3(1+2^{-1/(p-1)})-1\right)^{1-p}.
\]
\item For all sufficiently large $N=3k+r$, $r=1,2$, the only
minimizing orbit is the balanced lift, of value \eqref{plus:cost}
at \eqref{plus:root}, throughout the range
\[
 2<p\le
 \begin{cases}
 (N/6)\log18 & r=1,\\
 (N/6)\log(27/2) & r=2 .
 \end{cases}
\]
\item Suppose $3\nmid N$. For $p\ge3N$ no lift in \eqref{plus:cost}
minimizes. No minimizer has a nonzero relation supported on at
most $\lfloor2N/3\rfloor$ labels if $N\equiv1\pmod3$ and $p\ge3N$,
or if $N\equiv2\pmod3$ and $p\ge8N$.
\item For all sufficiently large $N$, uniformly for $p>2$, the
rows of any matrix whose two columns form a basis of the plane
of relations of a minimizer lie on at most nine lines through
the origin.
\end{enumerate}
For every $N$ and $p>2$, Theorem~\ref{plus:critical} gives the
minimum and all minimizing Gram matrices by planar equations.
\end{theorem}

Part 1 specializes Glazyrin's result~\cite{gl} to real frames
of complementary dimension two. Parts 2 and 3
locate, up to constant factors, the scale at which the balanced
lift ceases to be optimal when $3\nmid N$. We do not assert
that there is only one change of optimizer above two. The size
thresholds in parts 2 and 4 are existential. In particular
part 2 also gives the range $2<p\le cN$ for some absolute
$c>0$ and every $N$, by decreasing $c$ to make the interval
empty in the finitely many remaining cases.

Section~\ref{plus:plane} proves the planar characterization and
the four-line case. Sections~\ref{plus:three} and~\ref{plus:loc}
prove part 1 and handle $p/N\to0$. Section~\ref{plus:high} proves
part 3. Section~\ref{scale} treats the transition, completing
parts 2 and 4.

\paragraph{The minimizing pentagon.}
For $N=5$ and $p>2$, Theorem~\ref{pent:main} gives the minimum
attained by the pentagon of Riley and Okoudjou. Its ordered
off-diagonal energy is
\[
 5\left(2\cos^{p/(p-1)}(\pi/5)
       +2\cos^{p/(p-1)}(2\pi/5)\right)^{1-p}.
\]
The proof for $N=5$ and $p>2$ uses a single finite verification
independent of $p$. All three verification programs are included
as comments at the end of the source file.

\section{The simplex phases}\label{simp:section}

The rank-one assertion of the next lemma is the extremal problem of
Xu and Xu~\cite[Lemma~2.1]{xx} after squaring the coordinates
of a unit vector. We obtain the estimate for arbitrary rank by
adding a correction to each row that cancels between opposite entries.

\begin{lemma}[Off-diagonal moments]\label{simp:projection}
Let $P$ be a real orthogonal projection of order $r$ and rank
$m\ge1$.  For $1<p<2$ put $q=p/(p-1)$.  Then
\begin{equation}\label{simp:moment}
 \sum_{i\ne h}|P_{ih}|^q
 \le m\max_{j\ge1}\frac{j}{(j+1)^{q-1}},
\end{equation}
where $j$ runs over positive integers.  Equality holds precisely when a
permutation and sign changes of the coordinate axes turn $P$ into
a direct sum of $m$ nonzero blocks and a possibly empty zero block.
Each nonzero block has size $j+1$ and all its entries equal
$1/(j+1)$, with a maximizing index $j$ chosen for each block.

If $r=m(b+1)$ for a positive integer $b$, one can restrict the
maximum to $1\le j\le b$, with the same equality rule for this
restricted maximum.  In particular, for a unit vector $v\in\R^r$,
$r\ge2$,
\[
 \sum_{i\ne h}|v_i v_h|^q
 \le \max_{1\le j<r}\frac{j}{(j+1)^{q-1}}.
\]
Equality in the last display means that $v$ has constant modulus on
a support of size $j+1$ for a maximizing $j$.
\end{lemma}

\begin{proof}[Proof of part~1 from Lemma~\ref{simp:projection}]
We give the trace argument for any number of relations, since
we also need it for dependent sublists. Let $G_0$ be the Gram
matrix of $r$ unit vectors, and let $P$ be the orthogonal
projection onto any $m$-dimensional subspace of $\ker G_0$,
$m\ge1$. For $1<p<2$ put $q=p/(p-1)$. Extending the
single-relation H\"older argument in \cite[Section~2]{xx},
take the trace of $G_0P=0$ to get
\[
 m=-\sum_{i\ne h}(G_0)_{ih}P_{ih}
 \le\left(\sum_{i\ne h}|(G_0)_{ih}|^p\right)^{1/p}
     \left(\sum_{i\ne h}|P_{ih}|^q\right)^{1/q}.
\]
Since $(j/(j+1)^{q-1})^{1-p}=L_j(p)$, the lemma gives
\begin{equation}\label{simp:trace}
 \sum_{i\ne h}|(G_0)_{ih}|^p\ge m\min_{j\ge1}L_j(p).
\end{equation}
If $r=m(b+1)$ for an integer $b\ge1$, one may take the minimum
over $1\le j\le b$. In particular a dependent sublist of length
$r$ has energy at least $\min_{1\le j<r}L_j(p)$, by taking $m=1$.

To locate the minimum, note that $1<p_j<2$ since $1+1/j<1+2/j<(1+1/j)^2$.
The derivative of $(t+1)t^{1-p}$ for $t>0$ is
$t^{-p}((2-p)t-(p-1))$. At $p=p_j$, equal values at $j,j+1$
therefore imply
\begin{equation}\label{simp:break}
 j<\frac{p_j-1}{2-p_j}<j+1 .
\end{equation}
Thus $p_j$ increases strictly to two, since $p\mapsto(p-1)/(2-p)$
increases from zero to infinity on $(1,2)$. Since $L_{j+1}/L_j$ decreases
through one at $p_j$, the minimizing index is $j$ between
$p_{j-1}$ and $p_j$, with $j+1$ also allowed at $p_j$.
With $j\le b$ imposed, the index stays at $b$ after $p_b$.

For the first interval take $r=d+m$, $1\le m\le d$. At least
$m$ independent relations exist by rank--nullity.
For $1<p\le p_1$, \eqref{simp:trace} gives $2m$, attained by
repeating $m$ distinct basis elements once. For $0<p\le1$ use
$\E_p\ge\E_{p'}$ pointwise for any $1<p'<p_1$. Equality forces
equality at $p'$. If $m<d$, one doubled element and one unrepeated
element can be replaced in their plane by $\Delta_2$. This saves
$2-L_2(p)>0$ for every $p>p_1$, proving sharpness.

Return to $m=2$, $r=N$, $G_0=G$. For $1<p<2$ the bound becomes
$2\min_jL_j(p)$, with $j\le k$ imposed when $d=2k$.
In the ranges of part~1 with $p>1$ we can choose two minimizing
indices with sum at most $d$. The stated lists attain the bound.
Conversely, at equality the projection onto the plane of relations
must have the block form in the lemma.
After signing, H\"older equality makes $G_{ih}$ a common negative
multiple of $P_{ih}^{q-1}$ for $i\ne h$. Thus the blocks are
orthogonal, and $GP=0$ makes the constant off-diagonal entry
in a block of order $j+1$ equal to $-1/j$. The zero block supplies
orthogonal singletons. This determines the orbit since equal Gram
matrices give an isometry of spans, which extends orthogonally.
The equality implication at $p'$ above also proves uniqueness for
$0<p\le1$.
\end{proof}

\subsection{Proof of the projection estimate}
\begin{proof}[Proof of Lemma~\ref{simp:projection}]
It suffices to treat $q_j=p_j/(p_j-1)$ for $j\ge1$.
Indeed the maximizing indices minimize $L_j(p)$, so the logarithm
of the bound is affine between successive $q_j$. For
$q=(1-\theta)q_{j+1}+\theta q_j$, $0<\theta<1$, H\"older's inequality
bounds the sum at $q$ by the product of the two endpoint sums
raised to $1-\theta$ and $\theta$, respectively. Equality in the
bound thus requires both endpoint equalities, leaving only their
common block size. For $q>q_1$, multiply the bound at $q_1$ by
$2^{q_1-q}$ since the orthogonal matrix $\mathrm{Id}_r-2P$ gives
$|P_{ih}|\le1/2$ off the diagonal. Only blocks of size two survive.
For $r=m(b+1)$ and $2<q<q_b$ interpolate instead between $q_b$ and
\[
 \sum_{i\ne h}|P_{ih}|^2=m-\sum_iP_{ii}^2\le mb/(b+1).
\]
At $q_b$ all $m$ blocks must have size $b+1$ by the available order.
Conversely, substitution gives equality for the specified blocks
whenever they fit. The rank-one assertion follows with $P=vv^\top$.

\paragraph{The row correction.}
Fix $j\ge1$, set $q=q_j$, and write
\[
 s=q-2,\qquad \ell=j+1,\qquad
 \xi=\frac1{\ell+1},\qquad \eta=\frac1\ell,\qquad
 C=\xi^s(1-\xi)=\eta^s(1-\eta).
\]
The two expressions for $C$ agree because $L_j(p_j)=L_{j+1}(p_j)$.
We have $1/\ell<s<1/(\ell-1)$ by \eqref{simp:break}, so $0<s<1$.
We seek the bound $mC$.

We will reduce the moment estimate to a scalar inequality by
adding terms to individual rows that cancel when summed over
the matrix.  For this purpose put
\[
 T=\frac{s}{2(1+s)},\qquad
 \phi(t)=\big(\max\{t,T\}-\tfrac12\big)\max\{t,T\}^{s},
 \qquad D(t)=\tfrac12t^{1+s}-t\phi(t)
 \quad(0\le t\le1).
\]
The function $(t-\tfrac12)t^s$ decreases up to $T$ and increases
strictly thereafter.  Thus $\phi$ is nondecreasing and
$\phi(t)\le(t-\tfrac12)t^s$.  We claim that every finite
probability vector $(z_h)_h$ (nonnegative entries with sum one)
satisfies
\begin{equation}\label{simp:prob}
 \sum_h D(z_h)\le C,
\end{equation}
with equality exactly for a vector uniform on $\ell$ or $\ell+1$
positive coordinates.

To apply the claim, let $a_i=P_{ii}$ and fix a row with $a_i>0$.
Put $b_h=|P_{ih}|^2/a_i$.  Since $P^\top P=P$, the numbers $b_h$
sum to one, $b_i=a_i$, and Cauchy--Schwarz gives $b_h\le a_h$.
We have
\begin{align*}
 \sum_{h\ne i}b_h
    \big[(a_i b_h)^{s/2}+\phi(a_i)-\phi(a_h)\big]
 &\le (1-a_i)\big(\tfrac12a_i^s+\phi(a_i)\big)
                  +\sum_{h\ne i} D(b_h)\\
 &\le \sum_h D(b_h)\le C .
\end{align*}
The first inequality uses $(a_i b_h)^{s/2}\le(a_i^s+b_h^s)/2$
and $\phi(b_h)\le\phi(a_h)$.  The second follows by subtracting
the first term on the right from $D(a_i)$, which gives
$(a_i-\tfrac12)a_i^s-\phi(a_i)\ge0$.
After multiplication by $a_i$, the term
$a_i b_h(a_i b_h)^{s/2}$ equals $|P_{ih}|^q$.
The additional term at $(i,h)$
is $|P_{ih}|^2(\phi(a_i)-\phi(a_h))$.  This cancels with the
term at $(h,i)$.  Rows with $a_i=0$ vanish, so summation over
the rows proves \eqref{simp:moment} since $\sum_i a_i=m$.

If equality holds, every nonzero row distribution is uniform by
\eqref{simp:prob}.  Each nonzero entry in row $i$ therefore
satisfies $b_h=a_i\ge\xi>T$.  Equality also requires
$\phi(a_h)=\phi(b_h)$, forcing $a_h=b_h$.  We obtain
$|P_{ih}|^2=a_i a_h$.  Hence any two nonzero columns of $P$ are
either proportional or orthogonal.  Grouping proportional columns
and choosing signs gives the stated constant blocks.  Each such
block has rank one, so there are exactly $m$ of them.

\paragraph{Proof of the scalar claim.}
For $g(t)=D(t)-Ct$ we must prove $\sum_h g(z_h)\le0$.
On $[T,1]$ we have $D(t)=F(t):=t^{1+s}(1-t)$.
Put $c=s/(2+s)$. Then $0<T<c<\xi$ since
$0<s<1/(\ell-1)\le2/\ell$.
Since $F(t)/t=t^s(1-t)$ is strictly concave on $(0,1)$
and $D(t)/t$ increases strictly on $(0,T)$, the sign pattern is
\[
 g(0)=g(\xi)=g(\eta)=0,\qquad
 g>0\ \text{on }(\xi,\eta),\qquad
 g<0\ \text{on }(0,\xi)\cup(\eta,1].
\]
The function $g$ is continuously differentiable across $T$
because the derivative of $(t-\tfrac12)t^s$ vanishes there.
We have $g''>0$ on $(0,T)$, while on $(T,1)$
\[
 g''(t)=F''(t)=(1+s)t^{s-1}\big(s-(2+s)t\big).
\]
Thus $g'$ increases strictly up to $c$ and then decreases strictly.

For related reductions to two distinct coordinate values, see
\cite[Lemma~3.1]{gp} and \cite[Lemma~3.1]{xx}.
Fix the number of coordinates and consider a maximizer of
$\sum_h g(z_h)$ on the probability simplex.  We need only treat
a nonnegative maximum.  The positive coordinates have a common
derivative value by varying two at a time.  If they are all equal,
their value is a reciprocal integer.  Since no reciprocal integer lies strictly
between $\xi$ and $\eta$, the sign pattern gives the conclusion.

Otherwise there are two distinct positive values, one on each
side of $c$.  The smaller value $t$ occurs once, since separating
two equal coordinates below $c$ would strictly increase the sum.
As $g(t)<0$, the other value $w$ must lie in $(\xi,\eta)$.
Its multiplicity satisfies
\[
 \ell-1<\frac{1-\xi}{\eta}<\frac{1-t}{w}<\frac1{\xi}=\ell+1,
\]
so it is $\ell$.  Consequently $w=\eta(1-t)$, and
$u\mapsto g(u)+\ell g(\eta(1-u))$ has a local maximum at $u=t$.

The second derivative there is $g''(t)+\eta F''(w)$, taking the
right second derivative at $T$.  We show it is positive.
If $t\ge T$, then
$F'(t)=F'(w)$.  The function $F''$ is strictly convex and decreasing,
as
\[
 F'''(u)=-s(1+s)\big((1-s)u^{s-2}+(2+s)u^{s-1}\big)
\]
is negative and strictly increasing.  Integrating $F''$ and its
secant on $[t,w]$ gives $0<(F''(t)+F''(w))/2$.
Since $F''(w)<0$, this implies $F''(t)+\eta F''(w)>0$.

If $t<T$, differentiation below $T$ and monotonicity of $F''$
give
\[
 g''(t)=\tfrac12s(1+s)t^{s-1}\ge (1+s)^2T^s,
 \qquad
 -\eta F''(w)\le(1+s)\ell^{-1-s}(2+s-\ell s).
\]
The first lower bound exceeds the second upper bound.
Indeed, the weighted geometric mean of $1$ and $s/(1+s)$,
with weights $1-s$ and $s$, exceeds their harmonic mean.  Thus
\[
 (\ell T)^s\ge \left(\frac{s}{1+s}\right)^s
 >\frac1{1-s+s(1+s)/s}=\frac12
 \ge\frac1{\ell}>\frac{2+s-\ell s}{\ell(1+s)},
\]
where the last step uses $\ell s>1$.  Again
$g''(t)+\eta F''(w)>0$, a contradiction.  This proves
\eqref{simp:prob} and completes the proof.
\end{proof}

\section{The last transition}\label{lift:sec}

Let $d=2a-1\ge3$ and $p_{a-1}<p<2$. For a minimizing list,
put any basis of the plane of relations in the columns of a matrix.
By a row direction we mean the line through a nonzero row and
the origin. Changing the basis preserves the number of directions
and the partition of the nonzero rows among them.

\begin{proposition}\label{lift:main}
The equation defining $\tau_a$ in Theorem~\ref{main} has exactly one
solution in $(p_{a-1},2)$, with the stated bounds and limit.
At any $p$ in this interval for which every minimizer has at most
three row directions, the classification and minimum in part~2 of
that theorem hold.
\end{proposition}

\begin{proof}
We use two facts proved independently in Section~\ref{str:sec}.
By Lemma~\ref{str:three}, a minimizer with at most three directions
is either the mixed pair or has three directions with multiplicities
$a,a,1$. By Lemma~\ref{str:rows}, we can choose a basis matrix $Y$
whose rows on each repeated line have equal length and satisfy
\[
 y_i^\top y_j=-\operatorname{sgn}(G_{ij})|G_{ij}|^{p-1}
 \qquad(i\ne j),
\]
where $y_i^\top$ denotes row $i$ and $\operatorname{sgn}$ is the sign
function, with value zero at zero. These facts leave just two heights
to optimize.

Label the singleton $0$ and the two groups $A,B$. Change column
signs, with the same changes to the rows of $Y$, so that the rows
agree within each group. The products within either group are then
constant and negative. Products across the groups are constant too.
A vector normal to the common row of $B$ gives, on multiplication
by $Y$, a relation with equal nonzero coefficients on $A$ and a
nonzero coefficient at $0$. Thus the mean of $A$ is a nonzero
multiple of $x_0$, and likewise for $B$. By flipping whole groups,
write these means as $\sqrt{z_A}\,x_0$ and $-\sqrt{z_B}\,x_0$.

Taking inner products with the means shows that within group $A$
the common product is $(az_A-1)/(a-1)$, so $0<az_A<1$, and
similarly for $B$. The common cross product is $-\sqrt{z_Az_B}$.
Consequently subtracting the means gives two mutually orthogonal
regular simplexes perpendicular to $x_0$. After rescaling each to
unit length these are copies of $\Delta_{a-1}$. Conversely the lift
construction allows both squared heights to vary independently.

We finish using two claims proved below.
\begin{enumerate}
\item At any minimum with three directions $z_A=z_B=z_p$,
where $2/5<a^2z_p<1$ and $z_p$ is the unique solution of
\begin{equation}\label{lift:equation}
 a\left(\frac{1-az_p}{a-1}\right)^{p-1}
   =az_p^{p-1}+z_p^{p/2-1},\qquad 2/p-1<az_p<1/a .
\end{equation}
\item The function of $p$ given by
\[
 \frac{a^p}{2a}\left(\min_{2/5\le t\le1}A_p(t/a^2)-S_p\right)
\]
is continuous and strictly decreasing. It has one zero, with
the bounds and limit claimed for $\tau_a$.
\end{enumerate}
Both the mixed pair and the lifts in this comparison are admissible.
The first claim places every minimizer under consideration among
them. Thus the sign in the second claim decides which family wins.
At a tie the lift has no zero products and the mixed pair does,
so their orbits are distinct. Conversely, whenever the lift attains
the global minimum, it cannot be the mixed pair, so the first claim
also gives uniqueness of its height.
\end{proof}

\subsection{Why the heights agree}

Put $\rho=2/p-1$, $\xi=az_A^{p/2}$, $\zeta=az_B^{p/2}$, and define
\[
 \sigma(w)=a^{-\rho}w^{1+\rho},\qquad
 \Phi(w)=w+\frac{a}{2}(a-1)^{1-p}(1-\sigma(w))^p
 \qquad(0<\sigma(w)<1,\ w>0).
\]
Since $\sigma(\xi)=az_A$ and $\sigma(\zeta)=az_B$, counting
pairs gives half the energy as $\Phi(\xi)+\Phi(\zeta)+\xi\zeta$.
With $\Psi=\Phi''$, stationarity and the positive semidefinite
Hessian at this interior minimum give
\begin{equation}\label{lift:stationary}
 \Phi'(\xi)=-\zeta,\qquad \Phi'(\zeta)=-\xi,\qquad
 \Psi(\xi),\Psi(\zeta)>0,\qquad \Psi(\xi)\Psi(\zeta)\ge1 .
\end{equation}
If $\xi\ne\zeta$, the first two equations say that the mean of
$\Psi$ between them is one. We will contradict this by showing
that $\log\Psi$ is strictly concave there. Its mean would exceed
the average of its endpoint values, which is nonnegative by
\eqref{lift:stationary}. Jensen's inequality would then give a mean
greater than one for $\Psi$.

Abbreviating $\sigma=\sigma(w)$, differentiation gives
\[
 1-\Phi'(w)=a^{1-\rho}(a-1)^{1-p}w^\rho(1-\sigma)^{p-1},
 \qquad w\Psi(w)=(1-\Phi'(w))\frac{\sigma-\rho}{1-\sigma}.
\]
Hence both arguments lie on the branch $\sigma>\rho$ where
$\Phi'$ increases. At $w=a^{1-p}$ we have $\sigma=1/a>\rho$
by \eqref{simp:break}, and $\Phi'(w)=0$. Thus
$\rho<\sigma<1/a$ throughout the interval between $\xi$ and $\zeta$.
There
\[
 w^2(\log\Psi)''=
 \frac{2\rho((2+\rho)\sigma-1)}{(1-\sigma)^2}
 -\frac{\rho(1+\rho)((2+\rho)\sigma-\rho)}{(\sigma-\rho)^2}<0 .
\]
Indeed the first term is at most $4\rho^2$ since $\sigma\le1/2$,
and the subtracted term exceeds $\rho(1+\rho)^2/\sigma$.
This proves $\xi=\zeta$.

Write $z=z_A=z_B$ and $\lambda=az$. Then
$\Phi'(\xi)+\xi=0$ becomes
\begin{equation}\label{lift:root2}
 \left(\frac{1-\lambda}{1-1/a}\right)^{p-1}
 =\lambda^{p-1}+(a\lambda)^{p/2-1},
 \qquad \rho<\lambda<1/a.
\end{equation}
This is \eqref{lift:equation}. It has at most one solution in this
interval since $\Phi'(w)+w$ increases strictly on the branch in question.

\paragraph{Locating the positive minimum.}
We show $a\lambda>2/5$, which keeps the comparison away from
the boundary. By \eqref{lift:stationary}, $\Psi(\xi)\ge1$.
As $\xi=az^{p/2}\ge az=\lambda$, this gives
\[
 1\le(1+1/\xi)\frac{\lambda-\rho}{1-\lambda}
 \le(1+1/\lambda)\frac{\lambda-\rho}{1-\lambda}.
\]
Hence $\rho\le2\lambda^2/(1+\lambda)$ and
$\beta=2-p\le4\lambda^2$.
Suppose instead that $a\lambda\le2/5$. Then $\lambda\le1/5$
and $w=1/a\ge5\lambda/2$. Equation \eqref{lift:root2} reads
\[
 \left(\frac{1-\lambda}{1-w}\right)^{1-\beta}
 =\lambda^{1-\beta}+(w/\lambda)^{\beta/2}.
\]
After division by $(w/\lambda)^{\beta/2}$, the left side
increases in $w$ because $(1-\beta)w/(1-w)>\beta/2$
is equivalent to $w>\rho$, and the right side decreases.
At $w=5\lambda/2$, before division,
the left side is at least
\[
 1+\frac{(3\lambda/2)(1-4\lambda^2)(1-2\lambda^2)}
             {1-5\lambda/2}>1+\lambda+4\lambda^2 .
\]
The first bound uses the mean value theorem and
$\log((1-\lambda)/(1-5\lambda/2))\le\log(8/5)<1/2$.
The second follows from
$\tfrac32(1-6\lambda^2)>(1+4\lambda)(1-5\lambda/2)$.
Meanwhile $\lambda^{1-\beta}\le\lambda(1+2\lambda)$ and
$(5/2)^{\beta/2}\le1+2\lambda^2$. These follow from
$4\lambda\log(1/\lambda)\le(4/5)\log5<1.3$,
$\log(5/2)<0.92$ and $\log(1+b)\ge b/(1+b)$ for $b\ge0$.
This excludes equality and completes the first claim.

\subsection{Comparing the two energies}

Write $\beta=2-p$. For $2/5\le t\le1$, set
\[
 h=1-1/a,\quad v_t=1-t/a,\quad
 \gamma=\log(1/h),\quad b_t=\log(v_t/h),\quad
 \Gamma=\frac{a^2}{a-1}.
\]
The scaled difference is
\begin{align}
 B_\beta(t)
 &=\frac{a^{2-\beta}}{2a}\left(A_{2-\beta}(t/a^2)-S_{2-\beta}\right)
 \notag\\
 &=\Gamma\big(v_t^2 e^{-b_t\beta}-\tfrac12 e^{-\gamma\beta}\big)
   +\frac{t^2}{a}e^{\beta\log(a/t)}
   +2t e^{-\beta\log t/2}-\frac{a+1}{2}.
 \label{lift:scaled}
\end{align}
We prove that its minimum in $t$ increases strictly with $\beta$
and has opposite signs at $\beta=1/(2a^2)$ and $\beta=C_*/a^2$,
where $C_*=1/(2\log 2)$. Both tests lie in the required range, since
\eqref{simp:break} gives
$2-p_{a-1}>1/(a+1)>C_*/a^2$.

\paragraph{Monotonicity.}
The derivative of the first summand in \eqref{lift:scaled}
with respect to $\beta$ is at least
$\Gamma e^{-\gamma\beta}(t-1/2)\gamma$. Indeed
\[
 v_t^p b_t\le v_t\log(v_t/h)\le(1-t)\gamma
\]
by convexity on $[h,1]$, since $v_t=(1-t)+th$.
For $t\ge1/2$ this gives the sign immediately, as the second
term has positive derivative and the third has nonnegative
derivative. For $2/5\le t\le1/2$, use
$\Gamma\gamma\le4\log2$ and
$-t^{p/2}\log t\ge-t\log t\ge(\log2)/2$.
The former holds with equality at $a=2$, and for $a\ge3$
follows from $\gamma\le1/(a-1)$. Thus the derivative is again
positive. Compactness gives continuity and strict increase of
the minimum.

\paragraph{The two sign tests.}
For use in both estimates let $u_t=t-1/2$, $R=a/(a-1)$ and
$L=\log 2$. Direct expansion gives
\begin{align*}
 a^2 B_0(t)&=-R/4-Ru_t+(2a+R)u_t^2,\\
 g(t):=\left.\partial_\beta B_\beta(t)\right|_{\beta=0}
   &=\Gamma(\gamma/2-v_t^2 b_t)
     +\frac{t^2}{a}\log(a/t)-t\log t .
\end{align*}
Here and throughout, terminating decimals in estimates are rational
bounds. To check fixed numerical comparisons, reduce logarithms
by powers of two to $1\le x\le2$. Integrating the geometric
series for $2/(1-v^2)$ from $0$ to $b$ gives
\[
 0\le\log x-2\sum_{j=0}^{19}\frac{b^{2j+1}}{2j+1}
 \le\frac{2b^{41}}{41(1-b^2)}<10^{-20},\qquad b=\frac{x-1}{x+1}.
\]
For exponentials on $[-1,1]$ the degree-twenty Taylor polynomial
has error at most $3/21!$. Halve larger arguments and square
the result as needed.

First take $\beta=C_*/a^2$. Bounding the positive exponential
terms below by their tangents at zero and the subtracted term
using $e^{-b}\le1-b+b^2/2$ for $b\ge0$ yields
\[
 B_\beta(t)\ge B_0(t)+\beta g(t)-\Gamma\beta^2\gamma^2/4 .
\]
For $F(v)=v^2\log(v/h)$, one has $F''(v)\ge3$ on $[h,1]$.
Applying the chord inequality to $F(v)-3v^2/2$ gives
$v_t^2 b_t\le(1-t)\gamma-3t(1-t)/(2a^2)$.
Two further bounds, from the second derivatives on $[2/5,1]$, are
\begin{align*}
 -t\log t
 &\ge L/2+(L-1)u_t-5u_t^2/4,\\
 t^2\log(a/t)
 &\ge\tfrac14\log(2a)+(\log(2a)-1/2)u_t
          -\max(3/2-\log a,0)u_t^2 .
\end{align*}
Substitution gives
$a^2 B_\beta(t)\ge k_0/(a-1)+k_1u_t+k_2u_t^2$, where
\begin{align*}
 k_0&=\frac{3C_*}{8}-\frac14+
 \frac{C_*}{4}(1-1/a)\log(2a)-\frac{C_*^2\gamma^2}{4},\\
 k_1&=-R+C_*\left(\Gamma\gamma+L-1+
                          \frac{\log(2a)-1/2}{a}\right),\\
 k_2&=2a+R-C_*\left(\frac{3}{2(a-1)}+\frac54+
                       \frac{\max(3/2-\log a,0)}{a}\right).
\end{align*}
Here $k_0>1/16$ since $(1-1/a)\log(2a)\ge L$,
$\gamma\le L$ and $C_*>2/3$. Also $k_2>a$ since
$a+R\ge4$ and $C_*<0.725$.
The first two terms of the power series for $\gamma$ and the
trapezoid bound for the integral of $1/x$ on $[h,1]$ give
\[
 R+\frac1{2(a-1)}\le\Gamma\gamma\le (R+R^2)/2 .
\]
Since $(\log(2a)-1/2)/a\le2e^{-3/2}<0.45$, we have
\[
 -\tfrac12+\frac{3C_*/2-1}{a-1}\le k_1
 \le -R+C_*\big((R+R^2)/2+0.15\big)<\tfrac12,
\]
where the convex upper bound is checked at $R=1,2$.
Thus $|k_1|<1/2$, and completing the square proves
$a^2 B_\beta(t)>1/(16(a-1))-1/(16a)>0$.

For the negative sign take $\beta=1/(2a^2)$ and $t=1/2$.
For $a\ge4$ the derivative in $s$ of the first term in
\eqref{lift:scaled} with exponent $2-s$, $0\le s\le\beta$, is bounded above by
\[
 \Gamma e^{-\gamma s}(\gamma/2-v_t^{2-s}b_t)
 \le\Gamma(\gamma/2-v_t^2 b_t)
 \le\frac{3+2\gamma}{8(a-1)}.
\]
The last two steps use the nonnegative midpoint gap of $F$ and
$F''\le3+2\gamma$. Since $e^b-1\le b/(1-b/2)$ for $0\le b<2$
by the power series, we obtain
\[
 a^2 B_\beta(1/2)\le -\frac R4+\frac{3+2\gamma}{16(a-1)}
 +\frac{\log(2a)/(8a)+L/4}{1-\log(2a)/(4a^2)}<0 .
\]
Indeed $\gamma<1/2$ and the last fraction decreases from a value
below $0.247$ at $a=4$. For $a=2,3$ substitution in
\eqref{lift:scaled} gives $a^2 B_\beta(1/2)<-0.009,-0.016$,
respectively.

\paragraph{Limit of the crossing.}
Let $c_a=a^2(2-\tau_a)$, a bounded sequence by the two sign tests.
Uniformly for $2/5\le t\le1$, the expansion
\[
 a^2 B_{c_a/a^2}(t)=a^2B_0(t)+
 c_a\big(t-1/2-t\log t\big)+o(1)
\]
follows from Taylor's theorem. Indeed $\gamma=1/a+O(a^{-2})$,
$b_t=(1-t)/a+O(a^{-2})$, and \eqref{lift:scaled} gives a uniformly
bounded second derivative in $\beta$ on $0\le\beta\le C_*/a^2$,
since $\Gamma\gamma^2$ and $\log^2(a)/a$ are bounded.
At a minimizing $t_a$ the left side is zero, so the formula for
$a^2 B_0$ forces $t_a\to1/2$. Dropping the nonnegative quadratic
term at $t_a$ gives $0\ge-1/4+c_a L/2+o(1)$. Evaluating at
$1/2$ gives the reverse inequality up to $o(1)$. Therefore
$c_a\to1/(2L)$, completing the second claim.

\section{The interval of unequal simplex dimensions}\label{mix:section}

\begin{lemma}\label{mix:main}
Let $d=2a-1\ge3$ and $p_{a-1}<p<2$. If $a^2(2-p)\ge C_a$,
with $C_a$ as defined after Theorem~\ref{main}, then only the mixed pair
minimizes the energy, with value $S_p$.
\end{lemma}

In this section we fix a minimizing list $X$ for $d=2a-1\ge3$ and
$p_{a-1}<p<2$. It spans by the argument in the introduction and
$\mathcal E_p(X)\le S_p$. For the orthogonal projection $P$ onto $\ker G$,
write $t_i=P_{ii}$. Then $\sum_i t_i=2$ and $0\le t_i<1$ since no
coordinate vector belongs to $\ker G$. The mixed pair has $a+1$
entries $x=1/(a+1)$ and $a$ entries $y=1/a$. Let $I$ index the
$a+1$ smallest entries, breaking ties arbitrarily. Comparing their
mean to $2/N$ gives
\[
 \delta=2\sum_{i\in I}t_i-2\le 2/N .
\]

\begin{lemma}\label{mix:light}
If $\delta\le0$, then $\delta=0$ and $X$ is equivalent to
$\Delta_{a-1}\oplus\Delta_a$.
\end{lemma}

\begin{proof}[Proof of Lemma~\ref{mix:main}, assuming the estimates below]
By Lemma~\ref{mix:light} we need only exclude $\delta>0$.
Moving the group means closer together may reduce the diagonal
bound, but costs energy through the angles between the rows of a
kernel basis. Lemma~\ref{mix:young} and \eqref{mix:parity} quantify
this cost. We compare at $x,y$ in Lemma~\ref{mix:coarse} for
$\beta=2-p\ge x$, and at the actual means in Lemma~\ref{mix:fine}
for $C_a y^2\le\beta\le x$.
\end{proof}

\subsection{The angular correction}

Write $P=UU^\top$ with $U$ an $N$-by-$2$ matrix with orthonormal
columns. The rows of $U$ have
the form $\sqrt{t_i}(\cos\theta_i,\sin\theta_i)$, choosing any angle
for a zero row. Put $z_i=\exp(2\mathrm i\theta_i)=\xi_i+\mathrm i\eta_i$
and $c_{ij}=(1+\Re(z_i\overline z_j))/2$.
Column orthonormality and the double-angle identities give
$\sum_i t_i z_i=0$ and $P_{ij}^2=t_i t_j c_{ij}$.
A rotation of the basis rotates the $z_i$ by twice the angle.
Thus we can diagonalize the weighted second moment of
$(\xi_i,\eta_i)$, placing the smaller eigenvalue second. Then
$\sum_i t_i\xi_i\eta_i=0$ and $\sigma=\sum_i t_i\eta_i^2\le1$
since the trace is two.

Write $\beta=2-p$, $q=p/(p-1)=2+s$ and $\alpha=s/2$, so
$s=\beta/(1-\beta)$. For $u\ge0$ put
$f_u(t)=put-(p-1)u^q t^{1+s}(1-t)$ on $[0,1]$.
For $0<t<1$ differentiation gives
\[
 H(t)=\max_{u\ge0} f_u(t)=\left(\frac t{1-t}\right)^{1-\beta},
 \qquad v(t)=\operatorname*{arg\,max}_{u\ge0} f_u(t)=H(t)/t .
\]
Thus $f_{v(t)}$ and $H$ agree in value and derivative at $t$.
For the angular terms in the rest of this section use
\[
 h_\alpha(c)=\frac{c-c^{1+\alpha}}{\alpha}\quad(0\le c\le1),
 \qquad \lambda_\alpha=\frac{1-2^{-\alpha}}{\alpha}.
\]
For any choice of nonnegative multipliers $u_i$ write $B_i=u_i^q t_i^s$.

\begin{lemma}\label{mix:young}
Take $u_i$ in nondecreasing order of the $t_i$, with arbitrary
ordering within ties.
Then
\begin{align}
 \mathcal E_p(X)&\ge\sum_i f_{u_i}(t_i)
 +\frac{\beta}2\sum_{i,j}t_it_j
           \frac{B_i+B_j}{2}h_\alpha(c_{ij}),\label{mix:yineq}\\
 \sum_{i,j}t_it_j h_\alpha(c_{ij})
      &\ge\lambda_\alpha\sigma(2-\sigma).\label{mix:aineq}
\end{align}
\end{lemma}

\begin{proof}
The diagonal of $GP=0$ gives $t_i=-\sum_{j\ne i}G_{ij}P_{ij}$.
Use Young's inequality
$|G_{ij}|^p\ge-pu_iG_{ij}P_{ij}-(p-1)u_i^q|P_{ij}|^q$.
In the last term write
$|P_{ij}|^q=P_{ij}^2(t_it_j)^\alpha c_{ij}^{\alpha}$.
On adding the two orders of a pair we can use
\[
 (u_i^q+u_j^q)(t_it_j)^\alpha\le B_i+B_j,
\]
since $(u_i^qt_i^\alpha-u_j^qt_j^\alpha)(t_i^\alpha-t_j^\alpha)
\ge0$.  Splitting $c^\alpha=1-(1-c^\alpha)$ and using
$\sum_{j\ne i}P_{ij}^2=t_i(1-t_i)$ and $(p-1)\alpha=\beta/2$
proves \eqref{mix:yineq}.

For \eqref{mix:aineq}, let $b_{ij}=\xi_i\xi_j+\eta_i\eta_j$.
Every positive integral power of $b_{ij}$ sums to a nonnegative
number with weights $t_it_j$, by expanding it as a sum of products
of monomials and then summing squares.  The first power sums to zero.
In the binomial series of $h_\alpha((1+b)/2)$, the odd coefficients
from degree three onwards are positive and all nonconstant even
coefficients are negative, because $0<\alpha<1$.  The series
converges absolutely also at $|b|=1$, since the ratios of successive
absolute binomial coefficients are $1-(2+\alpha)/(j+1)$
from degree $j\ge2$ to degree $j+1$. Indeed, multiplying these
ratios and using $1-u\le e^{-u}$ gives coefficients of order
$O(j^{-2-\alpha})$.
The even part is $\lambda_\alpha/2$ at zero and vanishes at one.
Replacing each positive even power of $b$ by $b^2$ therefore gives
the lower bound $\lambda_\alpha(1-b^2)/2$ for this part.
Now $\sum_{i,j}t_it_j b_{ij}^2=(2-\sigma)^2+\sigma^2$, which proves
the claim.
\end{proof}

\subsection{Supporting lines and the two groups}

The assumptions on $p$ and \eqref{simp:break} give
\[
 0<s<s_*=-1-\frac{\log(1-y)}{\log(1+y)},\qquad
 y<s_*<\frac{y}{1-y},\qquad \beta<y.
\]
In particular $s_*<0.71$, by the case $a=2$ and monotonicity of
the breakpoints.  We use
\[
 H'(t)=\frac{(1-\beta)v(t)}{1-t},\qquad
 \frac{H''(t)}{H'(t)}=\frac{2t-\beta}{t(1-t)}.
\]
Since $v(y)=L_{a-1}(p)>L_a(p)=v(x)$ and $y>x$, we get
$H'(y)>H'(x)$.

\begin{lemma}\label{mix:cut}
Every $t_i$ exceeds $r=0.4x$.  The tangent to $f_{v(x)}$ at $x$
lies below that function on $[r,1]$, and the tangent to $f_{v(y)}$
at $y$ lies below it on $[0,1]$.  Both inequalities are strict
away from the point of tangency.
\end{lemma}

\begin{proof}
For each $u>0$, $f_u''$ changes sign from negative to positive
at $s/(2+s)=\beta/(2-\beta)<x$.  Hence for either tangent we
need only check the left endpoint.  At zero the gap for the
second tangent is $yH'(y)-H(y)>0$ because $\beta<y$.

If some $t_i=t\le r$, take all multipliers equal to $v(y)$
in \eqref{mix:yineq} and use the tangent at $y$ on the other $2a$
entries. Since $S_p=v(x)+v(y)$, this yields
\[
 0\ge\mathcal E_p(X)-S_p\ge v(y)-v(x)+f_{v(y)}(t)-tH'(y).
\]
This excludes $t=0$. For $t>0$ the last expression times $(1+s)/v(y)$ is
\[
 (1+s)\big[1-(1+y)(1-y)^{1/(1+s)}\big]
 +t\left[2+s-\frac{1+(t/y)^s(1-t)}{1-y}\right].
\]
It is concave in $s$ by convexity of $b\exp(c/b)$ for $b>0$
and fixed $c$, and convexity of $(t/y)^s$ in $s$.
At zero it equals $y^2-t(2y-t)/(1-y)>0$. Indeed its minimum
for $0\le t\le 0.4y/(1+y)$ is at the right endpoint, and after
multiplication by $(1-y)(1+y)^2/y^2$ the minimum becomes
$0.36+0.2y-y^2-y^3>0$ for $0<y\le1/2$.
At $s=s_*$ the first term vanishes
and the bracket is smallest at $r$ since $r<s_* /(1+s_*)$.
The gap at $r$ above the tangent at $x$, scaled by $(1+s)/(x v(x))$,
is $0.4[1-0.4^s(1+0.6y)]-0.6(s-y)$, also concave and positive at zero.

Using $(1+y)^{-s_*}=1-y^2$, both endpoint tests at $s=s_*$ reduce to
\[
 1-0.4^{s_*}(1+0.6y)>\max\{y/(1-y)-s_*,\,1.5(s_*-y)\}.
\]
For $y\le1/5$, the right side is at most $0.3s_*$ since
$y<s_*<y/(1-y)$. The left side divided by $s_*$ is at least
$0.916-0.6+0.5496y-0.421(1+0.6y)s_* >0.3$, using
$0.4^s\le1-0.916s+0.421s^2$ and $s_*\le1.25y$.
For $a=2,3,4$ the surplus exceeds $0.007$ in each case, using
$s_*$ within $0.00001$ above $0.70951,0.40942,0.28922$, respectively.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{mix:light}]
Use $v(x)$ on $I$ and $v(y)$ on its complement.  The tangent
inequalities give
\begin{equation}\label{mix:fixed}
 \sum_i f_{u_i}(t_i)\ge S_p-\frac{\delta}2(H'(y)-H'(x)).
\end{equation}
For $\delta\le0$, equality holds in \eqref{mix:fixed} and
\eqref{mix:yineq}. Since $B_i>0$, \eqref{mix:aineq} forces
$\sigma=0$. Thus $\delta=0$, each entry equals its point of tangency
and $z_i=\pm1$, each sign having total weight one.
A sign with $b$ entries of weight $x$ and $c$ of weight $y$
satisfies $ab+(a+1)c=a(a+1)$. Reduction modulo $a$ gives
$c=0$ or $a$, so each sign contains exactly one group.
The corresponding rows of $U$ are parallel within groups and
orthogonal across groups. After sign changes the rows agree within
each group. Equality in Young's inequality gives
$G_{ij}=-|u_i P_{ij}|^{q-2}u_iP_{ij}$ for $i\ne j$,
zero across groups and $-1/a,-1/(a-1)$ within them.
\end{proof}

\subsection{The cost of a positive imbalance}

Assume $\delta>0$ and let $t=\min_i t_i$.  The $a$ entries
remaining in $I$ after deleting a smallest one have total at most
that of the original complement of $I$.  Hence
$t\ge\delta$.  We will use the bound
\begin{equation}\label{mix:parity}
 \sigma\ge\delta h,\qquad h=2-\delta/t+\delta/2 .
\end{equation}
Indeed, assign each index the sign of $\xi_i$, choosing either
sign at zero.  One class has at least $a+1$ indices and therefore
weight at least $1+\delta/2$. As $\sum_i t_i\xi_i=0$, the sum
of $t_i|\xi_i|$ in each class is at most $1-\delta/2$, the weight
bound for the smaller class in mass. Thus
$\sum_i t_i(1-|\xi_i|)\ge\delta$. With
$\nu=\min_i|\xi_i|$ it follows that $\sigma\ge(1+\nu)\delta$.
At an index $j$ attaining the minimum, use
$\sum_{i\ne j}t_i\eta_i=-t_j\eta_j$ and Cauchy--Schwarz to obtain
\[
 \sigma\ge\frac{2t_j(1-\nu^2)}{2-t_j}
          \ge\frac{2t(1-\nu^2)}{2-t}.
\]
The increasing and decreasing bounds agree at $\nu=1-\delta/t+\delta/2$,
which gives \eqref{mix:parity}.

\begin{lemma}\label{mix:coarse}
If $\beta\ge x$, then $\delta>0$ is impossible.
\end{lemma}

\begin{proof}
Use the multipliers in \eqref{mix:fixed}. Since $h_\alpha(1)=0$,
only distinct pairs matter. Since $u_i\ge v(x)$ and
$v(x)^qx^s=H'(x)/(1-\beta)$, we have
$B_i\ge(t_i/x)^sH'(x)/(1-\beta)$ and
$\sigma(2-\sigma)\ge\delta(2-2/N)$ by \eqref{mix:parity}.
Thus Lemma~\ref{mix:young} gives $\mathcal E_p(X)>S_p$ if
\[
 2(2-2/N)(1-2^{-s/2})
 \min_{i\ne j}\frac{(t_i/x)^s+(t_j/x)^s}{2}
 >\frac{(1-y)^\beta}{(1-y^2)^2}-1 .
\]
The right side is $H'(y)/H'(x)-1$, decreasing in $\beta$.
For fixed $t_i$ the left side increases in $s$ by
Lemma~\ref{mix:cut}, since $(\log2)/(2(2^{s/2}-1))>\log(5/2)$
for $s\le0.71$. It suffices to take $\beta=x$, or $s=y$.

For $a\ge3$ concavity of $1-2^{-y/2}$ gives a lower bound
$(24/7)\,0.4^{1/3}\,3(1-2^{-1/6})y>0.82y$ on the left.
Using $(1-y)^x\le1-xy$ gives an upper bound
$(2-1/(1+y))y^2/(1-y^2)^2<0.53y$ on the right.
For $a=2$ the three smallest entries sum to more than one,
and the third is below $1/2$ since the largest two sum to less
than one. Thus the smallest two, divided by $x$, sum to more
than $1.5$. By concavity the mean of their square roots is at least
$(\sqrt{0.4}+\sqrt{1.1})/2$. This gives a left side above $0.427$
and a right side below $0.412$.
\end{proof}

\subsection{The two smallest diagonal entries}

\begin{lemma}\label{mix:fine}
If $C_a y^2\le\beta\le x$, then $\delta>0$ is impossible.
\end{lemma}

\begin{proof}
Suppose $\delta>0$. The angular term in \eqref{mix:yineq} involves
\emph{two distinct} indices. We keep the cost of moving both
smallest entries away from their group mean. This gives two squares
that absorb the possible loss in the angular estimate.

Put $b=\delta/2$, $u=x(1+b)$ and $v_*=y(1-b)$.
These group means satisfy $\beta\le x\le u\le v_*\le y$.
Take multipliers $v(u),v(v_*)$ on the respective groups,
in the required order since $v'(t)/v(t)=(t-\beta)/(t(1-t))$.
Write the two smallest entries as $t_{(1)}=t$ and $t_{(2)}$, and put
\[
 w_i=\max\{0,1-t_{(i)}/u\}\quad(i=1,2),\qquad
 z=\delta/t,\quad T=\delta/u=z(1-w_1),\quad h=2-z+b .
\]
Since $t\le u$, the expression for $T$ is exact. We have $0<z\le1$
and $0\le w_2\le w_1\le2/3$ by Lemma~\ref{mix:cut} and $b\le1/N$.
Define $B=C_a y^2$, $s_0=B/(1-B)$ and
$P_0=C_a(0.693-0.121s_0)/(1-B)$.

\paragraph{Reduction to two squares.}
We claim that with the constants in the following table,
\[
\begin{array}{c|cccc}
 &\kappa&\gamma& n&\rho\\\hline
 y\le 1/3&0.4-0.61y&1.5&y/2&0.8 y^2\\
 y=1/2&0.17&1.29&1/5&3/13
\end{array}
\]
the normalized excess satisfies
\begin{align}
 \frac{\mathcal E_p(X)-S_p}{2bH'(u)y^2 P_0(1+b)}
 &\ge \frac{(1+y)k}{yz}(w_1^2+w_2^2)-\ell(w_1+w_2)\notag\\
 &\quad+\frac{h(1-bh)-(2-Nb)(1-\kappa y-\gamma y b)}{1+b},
 \label{mix:squares}
\end{align}
where $k=0.77+0.2z$ and $\ell=\rho(2-z)/2$.
The last quotient equals
\[
 2\kappa y-z+\frac{b}{1+b}
 [N+1-h^2-(N+2)\kappa y+\gamma y(2-Nb)+z].
\]
Since $t\le 2/N$, we have $b=zt/2\le z/N\le nz$.
Using these bounds and $b/(1+b)=yz(1-w_1)/(2+2y)$ gives the lower bound
$y(2\kappa-J)-(z-yJ)w_1$, where
\[
 J=\frac{z}{2+2y}\big[(2+3y)\kappa-z-\gamma y(2-z)+(2-z+nz)^2\big].
\]
After this substitution, the terms involving $w_1,w_2$ have
minimum over $\R^2$ equal to
\[
 -\frac{yz}{4(1+y)k}\big[(z-yJ+\ell)^2+\ell^2\big]
\]
by completing squares. We obtain a contradiction to
$\mathcal E_p(X)\le S_p$ provided
\begin{equation}\label{mix:shorttest}
 4k(1+y)(2\kappa-J)> z\big[(z-yJ+\ell)^2+\ell^2\big].
\end{equation}

For $0\le y\le1/3$ the left side is concave in $y$,
since the quadratic coefficient of $2(1+y)(2\kappa-J)$ is
$-2.44+1.83z-z^3/4$. On the right replace $J$ by its value at
$y=1/3$, keeping the other occurrences of $y$ unchanged.
Indeed $0\le J\le2.4z$. To see this, the derivative of its bracket in $y$ is
\[
 -0.02-3.66y-1.5(2-z)+z(2-z+yz/2)<0,
\]
using $z(2-z)\le1$. At $y=1/3$ the bracket decreases in $z$
and is positive at $z=1$. At $y=0$ it is at most $4.8$.
In particular $J$ decreases in $y$ for $z>0$, so the replacement
can only increase $z-yJ+\ell\ge0$. The new right side is convex
as a sum of squares of nonnegative
convex functions times $z$. Thus only $y=0,1/3,1/2$ need checking.
For each value expand the left minus right of \eqref{mix:shorttest}
in $r_0=z-0.7$. In ascending order the coefficients lie between
the corresponding entries of
\[
 (0.023,-0.104,1.81,-2.25,-0.79,0,0,-0.012),
 \qquad (0.29,0.073,3.48,0,0,0.14,0.071,0),
\]
as follows by multiplying out the displayed cubic $J$.
On $-0.7\le r_0\le0.3$, the terms of degree at least two are bounded
below by $0.6r_0^2$, since
$1.81-2.25\cdot0.3-0.79\cdot0.7^2-0.14\cdot0.7^3-0.012\cdot0.3^5>0.6$.
The resulting lower bound $0.023-0.104|r_0|+0.6r_0^2$ is positive
by its negative discriminant.

\paragraph{Diagonal terms in \eqref{mix:squares}.}
The decrease from moving the means is bounded by
\[
 S_p-(a+1)H(u)-aH(v_*)\le b(1-Nb/2)(H'(y)-H'(x)).
\]
Indeed its derivative in $b$ is $H'(v_*)-H'(u)$, zero at $1/N$
and convex because $y/v_*\ge x/u$ and
\[
 t^2H'''(t)=(1-\beta)t^{-\beta}(1-t)^{\beta-4}
 [6t(t-\beta)+\beta(1+\beta)]
\]
is increasing for $t\ge\beta$. Indeed both the bracket and
$t^{-\beta}(1-t)^{\beta-4}$ increase there, the latter having
logarithmic derivative $(4t-\beta)/(t(1-t))$. Integrate the chord
bound on the derivative from $0$ to $b$.

Both tangents at the means support their functions globally by
the curvature change of each $f_{u_i}$ and $H'(u)\ge v(u)$, $H'(v_*)\ge v(v_*)$.
At $u(1-w)$, $0\le w\le w_1$, the gap above the tangent to
$f_{v(u)}$ divided by $uH'(u)$ is
\[
 (1-u)(1-(2+s)w)+w-(1-w)^{1+s}(1-u+uw)\ge uw^2 F_s(w),
\]
where, using $(1-w)^s\le1-sw-s(1-s)w^2/2$,
\[
 F_s(w)=1-s(1/u-2+w)+\tfrac12s(1-s)(1-w)(1/u-1+w)
 \ge (1+y)(1-w+yT/2)/2 .
\]
For the last inequality use concavity in $s\in[0,y]$.
At zero the bound is immediate. At $s=y$ substitute
$1/u=1+1/y-T/2$ to get the surplus $y(1-y)w(1-w+T/2)/2$.
On the right of $u$, $f_{v(u)}''$ increases from $2H'(u)F_s(0)$
by differentiation. The entries in the first group above $u$
number at most $a$ and have total excess at least $u(w_1+w_2)$.
By Cauchy--Schwarz their gaps therefore contribute at least
$yH'(u)F_s(0)u^2(w_1+w_2)^2$. Include the two deficits, using
$(w_1+w_2)^2\ge w_1^2+w_2^2$, $1-w_i\ge1-w_1$ and $T=z(1-w_1)$.
The total gap is at least
\[
 H'(u)u^2(1+y)^2(1-w_1)(1+yz/2)(w_1^2+w_2^2)/2 .
\]

\paragraph{Angular terms and constants.}
For distinct $i,j$ the mean of $B_i,B_j$ in Lemma~\ref{mix:young}
is at least $H'(u)\sum_{m=1}^2(1-w_m)^s/[2(1-\beta)]$.
Use \eqref{mix:aineq} and \eqref{mix:parity}. Each
$s\lambda_{s/2}(1-w_m)^s$ increases for $s\le1/2$ since
$(\log2)/(2(2^{s/2}-1))>\log3$.
At $s=s_0$ we have $s_0\lambda_{s_0/2}\ge y^2P_0$ by
$1-e^{-t}\ge t-t^2/2$ for $t\ge0$ and $0.693<\log2<0.694$.
Also $(1-w)^{s_0}\ge1-\rho(w+w^2)$ because $s_0\le\rho$
and $(-\log(1-w)-w)/w^2$ increases to less than one at $2/3$
by the logarithm series. The normalized angular term is thus at least
\[
 \frac{h(1-bh)}{1+b}-\ell\sum_{m=1}^2(w_m+w_m^2),
\]
using $h/(1+b)\le2-z$.
Dividing the diagonal gap by the denominator in \eqref{mix:squares}
and using $2b=zu(1-w_1)$ gives a coefficient of $w_1^2+w_2^2$
at least $(1+y)(1+yz/2)/(2P_0yz)$. It absorbs the quadratic loss since
\[
 \frac{1+yz/2}{2P_0}-\frac{yz\ell}{1+y}\ge k .
\]
For $y=1/2$ substitute directly, using $z(2-z)\le1$.
For $y\le1/3$ the left side is at least
$0.988(1-0.73y^2)(1+yz/2)-0.4y^3$, concave in $y$ and
at least $k$ at both endpoints.

It remains to bound the loss from moving the means. Its normalized
upper bound is
\[
 \frac{2-Nb}{1+b}\frac{H'(y)-H'(x)}{4y^2P_0 H'(u)} .
\]
The ratio $H'(y)/H'(u)$ is nonincreasing in $\beta$, while
$H'(x)/H'(u)$ is nondecreasing, since the factor depending on
$\beta$ in $H'(t)/(1-\beta)$ is $((1-t)/t)^\beta$.
Thus it suffices to take $\beta=B$, where the factor
$(H'(y)-H'(x))/(4y^2P_0 H'(u))$ equals
\[
 R(1+b)^B(1-yb)^{2-B},\qquad
 R=\frac{(1-y)^B/(1-y^2)^2-1}{4y^2P_0}.
\]
We have $R\le1-\kappa y$. For $y=1/2$ use $2^{-3/16}<0.8782$.
For $y\le1/3$ put $D=1-B$ and expand $(1-y)^B$ through degree
three, dropping a negative tail. It suffices that
\[
 4(1-\kappa y)C_a(0.693D-0.121B)(1-y^2)^2
 -D^2\big[2-y^2-C_a y(1+Dy/2+D(1+D)y^2/6)\big]>0.
\]
Substitute $y=\nu/(3+3\nu)$, $\nu\ge0$, and multiply by $(1+\nu)^{11}$.
The coefficients in ascending order exceed
\[
 (0.023,0.23,1,2.48,3.97,4.28,3.21,1.68,0.60,0.13,0.016,0.0004).
\]
The endpoint $y=1/3$ uses the leading coefficient.
Finally
\[
 (1+b)^B(1-yb)^{2-B}\le
 (1+Bb)(1-(2-B)yb+(1-B)y^2b^2),
\]
by concavity and the positive binomial coefficients of degree
at least two, whose sum is $1-B$. For $y\le1/3$ this is at most
$1-(2-B-B/y-y/N)yb\le1-1.62yb$, and $1-\kappa y\ge0.93$.
For $y=1/2$ the displayed cubic is convex in $b$ (the quadratic
and cubic coefficients are positive). Its chord from zero to $1/5$
has slope less than $-0.71$. In either case multiplication by
$1-\kappa y$ gives at most $1-\kappa y-\gamma yb$.
This proves \eqref{mix:squares} and completes the proof.
\end{proof}

\section{The two-dimensional space of relations}\label{str:sec}

Throughout Sections~5--10, $d=2a-1\ge3$, $p_{a-1}<p<2$,
and $X$ is a minimizer with Gram matrix $G$. The condition
$0<2-p\le C_a/a^2$ used later implies $p>p_{a-1}$, since
\eqref{simp:break} gives $2-p_{a-1}>1/(a+1)>C_a/a^2$. Put
$q=p/(p-1)$, $s=q-2$ and $\beta=2-p$, so $0<s<1$
by \eqref{simp:break}. As in Section~\ref{mix:section}, the
space of relations $\ker G=\ker X$ has dimension two.
Two matrices whose columns are bases of
$\ker G$ differ by an invertible coordinate change on the right.
Thus the partition of their nonzero rows into lines is intrinsic.
We choose a basis from the first derivatives of the energy.
A second variation then shows that if exactly three lines
occur, one contains a single row.

\subsection{A stress matrix and the second variation}

\begin{lemma}\label{str:rows}
There is a matrix $Y$ whose columns form a basis of $\ker G$ and
whose stress matrix $R=YY^\top$ satisfies
\[
 R_{ii}=\sum_{j\ne i}|G_{ij}|^p,\qquad
 R_{ij}=-\operatorname{sgn}(G_{ij})|G_{ij}|^{p-1}\quad (i\ne j).
\]
Write $y_i^\top$ for row $i$ of $Y$,
and $\rho_i=\|y_i\|$. No row vanishes. On any line occupied by
at least two rows the lengths are equal, and their common length
$r$ satisfies $r^{2q-2}\ge s/q$. If there is a nonzero relation
supported on at most $a$ indices, in particular if a line contains
at least $a+1$ rows, the list is the mixed pair.
\end{lemma}

\begin{proof}
First let $c$ be a unit relation supported on at most $a$ labels.
For the orthogonal projection $P$ onto $\ker G$, $P-cc^\top$
is a projection. Thus the diagonal of $P$ sums to at least one
on the support of $c$. The $a+1$ smallest entries sum to at most
one, so Lemma~\ref{mix:light} applies. A line with $a+1$ rows
gives such a relation by taking coefficients perpendicular to it.
Lemma~\ref{mix:cut} gives $P_{ii}>0$ at every label, so every
basis matrix has nonzero rows.

\paragraph{The stress.}
Define $R$ by the displayed entries. Stationarity on each sphere
gives $XR=0$. Indeed the gradient in column $i$, divided by $2p$,
is parallel to $x_i$, and its inner product with $x_i$ is $R_{ii}$.
Each $R_{ii}$ is positive, since a column orthogonal to all others
would force $P_{ii}=0$ by $GP=0$. As $\dim\ker X=2$, the matrix
$R$ has rank at most two. We claim it has two positive eigenvalues.
Otherwise $R=bb^\top-b'(b')^\top$ for real vectors $b,b'$,
allowing $b'=0$. Change column signs to make $b_i>0$.
Then $b_i>|b_i'|$ makes all entries of $R$ positive.
Thus $\mathrm{Id}_N-G$ has positive off-diagonal entries and
largest eigenvalue $1$ with multiplicity two. But every maximizing
unit vector has one strict sign. Taking absolute values rules out
opposite signs by the Rayleigh quotient,
and the eigenvector equation rules out zeros. Hence two orthogonal
maximizers cannot exist. This proves the claim, giving $R=YY^\top$
with $\operatorname{range}Y=\ker G$.

\paragraph{A second-order test.}
For an $N$-by-$2$ real matrix $\dot Y$ set $D_{\dot Y}=\dot Y Y^\top+Y\dot Y^\top$
and define a symmetric matrix $H$ by
\[
 H_{ii}=0,\qquad H_{ij}=(q-1)|R_{ij}|^s(D_{\dot Y})_{ij}\quad(i\ne j).
\]
We claim that
\begin{equation}\label{str:var}
 Y^\top HY=0\quad\Longrightarrow\quad
 \mathcal B(\dot Y):=\tr(\dot Y^\top HY)-\|X\dot Y\|_F^2\le0 ,
\end{equation}
where $\|\cdot\|_F$ denotes the Frobenius norm.
The hypothesis lets us realize $-H$ as the first variation
of the Gram matrix. Choose orthonormal coordinates on the label
space with last two basis vectors spanning $\ker G$. There
$X=[L\ 0]$ with $L$ invertible, and $H$ has block form
$\left(\begin{smallmatrix}A&B\\B^\top&0\end{smallmatrix}\right)$.
Taking $\dot X=-L^{-\top}[A/2\ B]$ gives $X^\top \dot X+\dot X^\top X=-H$.
Back in the original coordinates $H_{ii}=0$ makes each velocity
$\dot X_i$ tangent to the sphere at $x_i$.

Normalize the columns of $X+t\dot X$ and differentiate the energy twice.
The normalized column is $x_i+t\dot X_i-t^2\|\dot X_i\|^2x_i/2+O(t^3)$.
A zero inner product has zero first variation, so its contribution is $O(|t|^{2p})=o(t^2)$. For $i\ne j$ with $G_{ij}\ne0$, we have
$(p-1)|G_{ij}|^{p-2}H_{ij}=(D_{\dot Y})_{ij}$. Thus, dividing the
second derivative by $2p$ gives
\[
 0\le \tfrac12\sum_{i,j}(D_{\dot Y})_{ij}H_{ij}-\tr(\dot X R\dot X^\top)
 =\tr(\dot Y^\top HY)-\|\dot X Y\|_F^2 .
\]
In the trace, the diagonal terms $-R_{ii}\|\dot X_i\|^2$
come from normalization and the others from $\dot X^\top\dot X$.
Since $HY=-X^\top\dot X Y$, Cauchy--Schwarz gives
\[
 \|\dot X Y\|_F^2\le\tr(\dot Y^\top HY)\le\|X\dot Y\|_F\|\dot X Y\|_F .
\]
Hence $\|\dot X Y\|_F\le\|X\dot Y\|_F$, proving \eqref{str:var}.

\paragraph{Lengths on a common line.}
Use a real vector $h=(h_i)$ and take rows $h_i y_i^\top$ in $\dot Y$.
Then $H_{ij}=-(q-1)(h_i+h_j)G_{ij}$ for $i\ne j$.
Using $GY=0$ and $G_{ij}R_{ij}=-|R_{ij}|^q$ off the diagonal gives
\[
 Y^\top HY=2(q-1)\sum_i h_i y_i y_i^\top,\qquad
 \mathcal B(\dot Y)=s\sum_i\rho_i^2h_i^2+
                  q\sum_{i\ne j}|R_{ij}|^q h_i h_j .
\]
For two rows on the line of a unit vector $u$, the identity
$\rho_i^2=\sum_{l\ne i}|R_{il}|^q$ gives
$\rho_i^{-s}+\rho_i^q=\sum_l|u^\top y_l|^q=\rho_j^{-s}+\rho_j^q$.
Suppose $\rho_i^2=bt<b=\rho_j^2$. Put $\alpha=s/2$. Then
$b^{q-1}=(1-t^\alpha)/(t^\alpha(1-t^{1+\alpha}))$.
Taking $h_i=1$, $h_j=-t$ and zero elsewhere gives $Y^\top HY=0$ but
\[
 \frac{\mathcal B(\dot Y)}{2bt}
 =\alpha(1+t)-2(1+\alpha)t\,\frac{1-t^\alpha}{1-t^{1+\alpha}}>0 .
\]
Indeed for $v=-\tfrac12\log t>0$ the fraction equals
$t^{-1/2}\sinh(\alpha v)/\sinh((1+\alpha)v)$, and
$\sinh(cv)/c$ increases strictly for $c>0$ by its power series.
The difference therefore exceeds $\alpha(1-\sqrt t)^2$. This contradicts
\eqref{str:var}. With equal lengths $r$ the choice $h_i=1$,
$h_j=-1$ gives $r^{2q-2}\ge s/q$ directly.
\end{proof}

\subsection{Angular variations and three occupied lines}

Write $y_i=\rho_i u_i$ with
$u_i=(\cos\vartheta_i,\sin\vartheta_i)^\top$.
The line of $y_i$ is its \emph{stress direction}, specified
by $\vartheta_i$ modulo $\pi$. Put
\[
 \omega_i=\rho_i^q,\quad f(t)=|\cos t|^q,\quad
 K(t)=\sum_j \omega_j f(t-\vartheta_j),\quad
 v_i=\omega_i\sum_j \omega_j|\cos(\vartheta_i-\vartheta_j)|^s\sin^2(\vartheta_i-\vartheta_j).
\]
The equation $GY=0$ reads
$y_i=\sum_{j\ne i}|y_i^\top y_j|^s(y_i^\top y_j)y_j$.
Its two components give
\begin{equation}\label{eq:rig-k}
 K'(\vartheta_i)=0,\qquad K(\vartheta_i)=\rho_i^{-s}+\rho_i^q .
\end{equation}

\begin{lemma}\label{str:index}
If there are at least three distinct directions, then $v_i>0$.
For every real vector $h$ such that $\sum_i h_i v_i e^{2\mathrm i\vartheta_i}=0$,
\[
 Q(h):=\sum_{i<j} \omega_i \omega_j f''(\vartheta_i-\vartheta_j)(h_i-h_j)^2\le0.
\]
At every repeated direction $\vartheta$ one has $K''(\vartheta)\le0$.
\end{lemma}
\begin{proof}
For a planar vector $b$ write $b^\perp$ for its positive quarter-turn.
Use \eqref{str:var} with rows $h_i(y_i^\perp)^\top$ in $\dot Y$.
For every symmetric $2$-by-$2$ matrix $A$,
\[
 \tr(A Y^\top HY)
 =2(q-1)\sum_i h_i v_i u_i^\top A u_i^\perp .
\]
Indeed, expanding $H$ and resolving $y_j$ along $u_i,u_i^\perp$
eliminates the component along $u_i$ by $K'(\vartheta_i)=0$.
Now $u_i^\top A u_i^\perp$ is a linear combination of
$\sin(2\vartheta_i)$ and $\cos(2\vartheta_i)$, so the constraint
on $h$ gives $Y^\top HY=0$.
Each $v_i$ is positive since some direction is neither parallel
nor perpendicular to $u_i$.

To evaluate $\mathcal B$, rotate row $i$ at speed $h_i$.
The function
\[
 Y\longmapsto\frac1{2q}\sum_{i\ne j}|y_i^\top y_j|^q
                    -\tfrac12\|Y\|_F^2
\]
has zero gradient at $Y$ by $GY=0$. Differentiating twice along
the line $Y+t\dot Y$ gives $\mathcal B(\dot Y)$, and along the rotations
gives $Q(h)/q$. These derivatives agree by stationarity.
Thus \eqref{str:var} gives $Q(h)\le0$.
Within one repeated direction take a nonzero $h$
supported there with $\sum_i h_i \omega_i=0$. It satisfies the
constraint since $v_i/\omega_i$ is constant there. Expanding the
squares gives $Q(h)=K''(\vartheta)\sum_i \omega_i h_i^2$.
\end{proof}

\begin{lemma}\label{str:three}
A minimizer with at most three stress directions is either the
mixed pair or has exactly three directions with multiplicities
$a,a,1$.
\end{lemma}
\begin{proof}
The rows span a plane. With two directions one contains at least
$a+1$ labels, so Lemma~\ref{str:rows} gives the mixed pair.
Suppose there are three.
All three cyclic gaps on the projective circle have length less
than $\pi/2$. Otherwise the directions are contained in a closed
arc of length $\pi/2$ and $K'$ is nonzero at an extreme point, by
the presence of an interior direction. Denote the gaps by
$A\le B\le C$ and label each vertex by its opposite gap.
Write
\[
 F(x)=\sin x\cos^{1+s}x,\qquad 0<x<\pi/2.
\]
The total weights $\sum \omega_i$ at the three vertices are proportional
to $F(A),F(B),F(C)$, since the two terms from the other vertices
balance in each angular equation in \eqref{eq:rig-k}. Normalize
by this common positive multiplier for the next computation.

At the vertex opposite $C$, the resulting $K''/q$ is
\begin{align*}
 -F(C)-F(A)F'(B)-F(B)F'(A)
 &=(\cos A\cos B)^s\sin C\cos C\\
 &\hspace{4mm}\cdot\big[1+s(1+1/r)-r^s\big],
 \qquad r=\frac{\cos C}{\cos A\cos B}.
\end{align*}
This follows from $A+B+C=\pi$ and
$F'(x)=\cos^s x(\cos(2x)-s\sin^2 x)$. Since $A\le\pi/3$ and
$C\ge B$, we have $r\le1/\cos A\le2$. Convexity of $2^s$ gives
$r^s\le 2^s\le 1+s$, so the curvature is strictly positive.
By Lemma~\ref{str:index}, this vertex is a singleton.
If either other multiplicity were at least $a+1$, a kernel vector
supported on at most $a$ indices would exist, forcing the mixed
pair by Lemma~\ref{str:rows}. That list has only two stress
directions. Thus the other two multiplicities are both $a$.
\end{proof}

\section{From two groups to two directions}

Remove one row. We show that two sufficiently concentrated
classes of the remaining rows must each occupy a single line.
The proof compares the angular equations at the two extreme
angles in a class. We express concentration in terms of the
orthogonal projection onto the plane of relations, since this
is what the energy estimates in the next sections will control.

\begin{proposition}\label{th:trans26}
Let $N=2a+1\ge9$, $0<\beta=2-p\le 0.73/a^2$,
$m=N/2$ and $\lambda=m-1$. For a minimizer write $mP=ZZ^\top$,
$Z^\top Z=m\mathrm{Id}_2$, where $P$ projects orthogonally onto $\ker G$.
Write the rows of $Z$ as $\sqrt{w_i}(\cos\theta_i,\sin\theta_i)$
and put $z_i=e^{2\mathrm i\theta_i}$, identifying the plane with $\mathbb C$. Thus
$\sum_i w_i=N$ and $\sum_i w_i z_i=0$ by taking the trace,
the diagonal difference and the off-diagonal entry of $Z^\top Z$.
Index the columns of $X$ and the corresponding rows of $Z$ by $0,\ldots,N-1$. Call label $0$ the singleton and put $w=w_0$.
Suppose there is a partition
of the other labels into two classes $I_+,I_-$ of size $a$ each.
Put $V=\sum_i(w_i-1)^2$ and suppose
$0\le\lambda^p\mathcal E_p(X)-N\lambda\le B_N$, where $B_N=0.15$ for $N=9,11$ and $B_N=0.11$ otherwise.
Under any of the following hypotheses the stress rows of each
class lie on one line, and the two lines are distinct.
\begin{enumerate}
\item[(i)] Let $N\ge13$. For $\sigma\in\{+,-\}$ set
\[
 M_\sigma=\sum_{i\in I_\sigma}w_i,\qquad
 z_\sigma=\frac{1}{M_\sigma}\sum_{i\in I_\sigma}w_i z_i,\qquad
 Q_\sigma=M_\sigma(1-|z_\sigma|^2).
\]
Put $Q=Q_++Q_-$, $x=M_+-M_-$ and
\[
 \xi=\frac1w\left(x-\frac{(N-w)(Q_+-Q_-)+xQ}{2(N-2w)}\right).
\]
Assume
\[
 NV\le 0.40,\qquad w\le1.04,\qquad
 |x|\le 0.5,\qquad |\xi|\le 0.4,\qquad Q\le 0.08.
\]
\item[(ii)] Let $N\ge31$, $NV\le0.72$. In some orthonormal
coordinates write $z_i=\xi_i+\mathrm i\eta_i$, with $M_\pm$ as in (i).
Suppose $\xi_i$ is strictly positive on one class and strictly
negative on the other, and that
\[
\begin{gathered}
 |\xi_0|\le H_0,\qquad \sum_{i\ne0} w_i\eta_i^2\le R_0,\\
 (H_0,R_0)\in\{(0.45,0.157),(0.56,0.122),(0.68,0.075),(0.75,0.035)\}.
\end{gathered}
\]
\item[(iii)] Let $N=9$ or $11$, with $M_\sigma,Q_\sigma,Q,x$
as in (i), $NV\le0.28$, $0.86\le w\le1.04$, $|x|\le0.30$.
In the successive intervals for $|x|$ with the upper endpoints
shown, assume that $Q$ obeys the corresponding upper bound below.
\[
\begin{array}{c|rrrrrr}
 |x|\text{ up to}&0.05&0.10&0.15&0.20&0.25&0.30\\ \hline
 N=9 &0.061&0.058&0.054&0.049&0.039&0.027\\
 N=11&0.050&0.045&0.040&0.035&0.025&0.012
\end{array}
\]
At a common endpoint either adjacent bound suffices.
\end{enumerate}
\end{proposition}

\begin{proof}
Recall that $s=\beta/(1-\beta)$. If one class splits, its extreme slopes
force a certain power mean to exceed $0.278$. We derive this lower
bound first. To contradict it we transfer the projection estimates
to the stress and control the angular means and variances. When both
classes split we take the one with the larger mean angle. When only
one splits the power mean involves a single interval.

\paragraph{The comparison at two extreme slopes.}
Use temporarily any system of angles satisfying the angular equation in \eqref{eq:rig-k}
with positive weights $k_j$, one angle zero and none perpendicular
to it. Write $b_j$ for their tangents. Suppose the positive slopes
have extremes $t<u$. The equation at zero forces a negative slope. For a negative slope $-\ell$ put
\[
 y=1+tu,\qquad A_\ell=(t\ell-1)/y,\qquad B_\ell=(u\ell-1)/y.
\]
Give the negative labels probabilities proportional to
$a_j\ell(u+\ell)$, where $a_j=k_j(1+b_j^2)^{-1-s/2}$.
Given the label, draw $\mathsf T$ uniformly on
$[A_\ell,B_\ell]$. We claim that
\begin{equation}\label{sec:pow}
 \big(\mathbb E|\mathsf T|^s\big)^{1/s}>0.278 .
\end{equation}

Indeed, with $g(v)=v|v|^s$, the equation at any occupied slope
$r$ reads $\sum_j a_j(b_j-r)g(1+rb_j)=0$, by the angle difference
formulas. Taking a linear combination at $t,u,0$ gives
$\sum_j a_j H(b_j)=0$, where
\[
 H(b)=\frac{(b-t)g(1+tb)/t-(b-u)g(1+ub)/u}{u-t}
                   -\frac{b g(y)}{tu}.
\]
We have $H(0)=0$ and $H(b)\ge0$ for $t\le b\le u$.
In fact, after division by $b/(tu)$ this is Jensen's inequality
for $g$ at $1+tb,1+ub$, with weights
$u(b-t)/(b(u-t))$ and $t(u-b)/(b(u-t))$ and mean $y$.

For $b=-\ell$, write $A=A_\ell$, $B=B_\ell$ and
$f_s(v)=(v-g(v))/(1+v)$ for $v>-1$. Substitution gives
\begin{align*}
 \frac{uH(-\ell)}{y^s\ell(u+\ell)}
 &=\frac{1+B}{B-A}\big(f_s(B)-f_s(A)\big)\\
 &=1-f_s(A)-(1+s)\int_0^1|(1-r)A+rB|^s\,dr .
\end{align*}
The last step integrates $g'$. The maximum of $f_s$ is
$1-(1+s)\xi_s^s$, where $\xi_s>0$ solves
$\xi_s^s(1+s+s\xi_s)=1$. Indeed the derivative has the sign of
$1-|v|^s(1+s+sv)$, positive also on $(-1,0)$ since $\log x<x-1$ for $0<x<1$.
Taking logarithms gives $-\log\xi_s<1+\xi_s$, so $\xi_s>0.278$
since $-\log(0.278)>1.278$. The negative labels contribute a
nonpositive sum. Averaging the displayed identity with the stated
probabilities gives $(1+s)\mathbb E|\mathsf T|^s\ge(1+s)\xi_s^s$,
proving \eqref{sec:pow}. For a single negative slope it also
gives $f_s(B)\le f_s(A)$.

\paragraph{From the projection to the stress.}
Since both $Y$ and $Z$ are basis matrices, we can write
$S=\lambda^{p-1}R=ZCZ^\top$ with $C$ positive definite.
Thus $ZC^{1/2}$ differs from $\lambda^{(p-1)/2}Y$ by an orthogonal
change of basis, by equality of the row Gram matrices.
Write $r_i=S_{ii}$, $k_i=r_i^{1+s/2}$ and $\phi_i$ for the doubled
angles of the rows of $ZC^{1/2}$. The weights $k_i$ and angles
$\phi_i/2$ satisfy the angular equation in \eqref{eq:rig-k},
since the scaling changes it by a common factor. By doubled
displacement we mean the smaller angle from $z_i$ to
$e^{\mathrm i\phi_i}$.
With $\Delta=\|C-\mathrm{Id}_2\|_{\rm op}$, the Euclidean operator norm, we use
\[
\begin{array}{c|ccccc}
 &\Delta&|k_i/w_i-1|&k_i&\text{doubled displacement}&s\\\hline
\mathrm{(i)}&<0.024&<0.027&>0.801&<0.0242&<0.021\\
\mathrm{(ii)}&<0.0041&<0.0044&>0.84&<0.0042&<0.00326\\
\mathrm{(iii)}&<0.057&<0.063&>0.77&<0.058&<0.048
\end{array}
\]

To verify the table, the stress formula gives
$0\le\operatorname{tr}C/2-1\le B_N/(2m\lambda)$ and
$S_{ij}=-\operatorname{sgn}(G_{ij})|\lambda G_{ij}|^{1-\beta}$
for $i\ne j$. Set $\mathsf F_{ii}=0$ and $\mathsf F_{ij}=S_{ij}(|S_{ij}|^s-1)$
otherwise. Then $S+\mathsf F=\operatorname{diag}(r_i)+\lambda(\mathrm{Id}_N-G)$.
Since $GZ=0$,
\[
 m(C-\mathrm{Id}_2)
 =m^{-1}Z^\top(\operatorname{diag}(r_i-1)-\mathsf F)Z .
\]
Taking traceless parts and using $0.823<w_i<1.177$ yields
\[
 (m-1.177)\Delta\le \frac{B_N}{2\lambda}
 +\frac{\sqrt{(N+V)V}}{2m}
 +s\sqrt{N(N-1)/2}\max\{0.368,T^{1+s}\log T\}
\]
when $T>1$ bounds $|S_{ij}|$. Indeed,
$|r_i-w_i|\le1.177\Delta$, and $Z/\sqrt m$ is an isometry.
For $w_i-1$ apply Cauchy--Schwarz to $\sum_i w_i|w_i-1|$,
as the traceless part of each row outer product has operator norm
$w_i/2$. The traceless compression of $\mathsf F$ has operator norm at most
$\|\mathsf F\|_F/\sqrt2$ by its two opposite eigenvalues, and the mean value
theorem in the exponent bounds each entry as indicated.

Initially $|S_{ij}|\le\sqrt{r_ir_j}\le1.177\tr C<2.37$.
At subsequent steps use $T=1.177(1+\Delta)$. For clarity the
successive upper bounds on $\Delta$ are
\[
\begin{array}{c|ccc}
 \mathrm{(i)}&0.084&0.024&\\
 \mathrm{(ii)}&0.013&0.0041&\\
 \mathrm{(iii)}&0.210&0.070&0.057
\end{array}
\]
Use $s\sqrt{N(N-1)}<0.259,0.100,0.408$ respectively, obtained at
the smallest $N$ in each range since $s\le0.73/(a^2-0.73)$.
The weight bounds follow from $w_i(1-\Delta)\le r_i\le w_i(1+\Delta)$
and $|w_i-1|\le\sqrt V$.
Applying $C^{1/2}$ moves a unit vector by at most $1-\sqrt{1-\Delta}$,
so its doubled angle changes by at most $2\arcsin(1-\sqrt{1-\Delta})$.
Indeed the distance from the original unit vector to the image
ray is the sine of the angular change. For a unit vector $b$,
the derivative of the new angle with respect to the old one is
$\sqrt{\det C}/\|C^{1/2}b\|^2$, by taking the determinant with
the tangent. It is at most $\sqrt{(1+\Delta)/(1-\Delta)}$ since the denominator
is at least the smaller eigenvalue of $C$.

\paragraph{Angular means and variances.}
We use ordinary stress angles relative to the singleton, writing
$\mathsf P_i$ on $I_+$ and $-\mathsf D_j$ on $I_-$, after a possible
reflection. The magnitudes are acute. Let $\mathsf P,\mathsf D$ be
independent draws of these magnitudes with probabilities proportional
to $k_i$ in each class and put
\begin{gather*}
 \bar P=\mathbb E\mathsf P,\quad \bar d=\mathbb E\mathsf D,\quad
 \delta=\bar P+\bar d-\pi/2,\quad W_\sigma=\sum_{i\in I_\sigma} k_i,\\
 v=\operatorname{Var}\mathsf P+\operatorname{Var}\mathsf D,\qquad
 L_*=W_+\operatorname{Var}\mathsf P+W_-\operatorname{Var}\mathsf D .
\end{gather*}
We justify the choice of angles and record the bounds
\[
\begin{array}{c|cccc}
 &\bar P,\bar d &\delta&L_*&v\\\hline
\mathrm{(i)}&(0.50,1.062)&(-0.030,0.118)&<0.02184&<0.004\\
\mathrm{(ii)}&(0.33,1.24)&(-0.086,0.086)&\le0.272R_0&<0.003\\
\mathrm{(iii)}&(0.555,1.16)&(-0.069,0.202)&\le0.303Q&<0.0052
\end{array}
\]

In (i) and (iii) take $\upsilon_i=\arg z_i-\arg z_\sigma$ modulo
$2\pi$ in $[-\pi,\pi]$ for $i\in I_\sigma$. In each pair of bounds below, the first applies to (i) and the second to (iii).
We have $M_\sigma\ge5.73,3.83$ and $|z_\sigma|>0.9929,0.992$.
Since
\[
 \sum_{i\in I_\sigma}w_i(2\sin(\upsilon_i/2))^2=\frac{2Q_\sigma}{1+|z_\sigma|},
 \qquad \sum_{i\in I_\sigma}w_i\sin \upsilon_i=0 ,
\]
we get $|\upsilon_i|<0.315,0.28$ and
$\sum_{i\in I_\sigma}w_i \upsilon_i^2\le1.013Q_\sigma,1.015Q_\sigma$,
using $2\sin(|\upsilon_i|/2)\ge |\upsilon_i|(1-\upsilon_i^2/24)$.
If $D_*$ bounds the doubled displacement and $\epsilon$ bounds
$|k_i/w_i-1|$, the $k_i$-weighted doubled mean differs from
$\arg z_\sigma$ by at most
\[
 D_*+\frac{\epsilon+\max_i \upsilon_i^2/6}{1-\epsilon}
 \sqrt{\sum_{i\in I_\sigma} w_i \upsilon_i^2/M_\sigma}
 < 0.0296,\ 0.069 ,
\]
by the sine identity and Cauchy--Schwarz. Using the image of
$\arg z_\sigma$ as a trial center gives
$4L_*\le(1+\epsilon)(1+\Delta)(1-\Delta)^{-1}\sum_{i\ne0}w_i \upsilon_i^2$,
which proves the variance bounds with $W_\sigma\ge(1-\epsilon)M_\sigma$.

From $M_+z_++M_-z_-=-wz_0$, put $c_\sigma=-z_0\cdot z_\sigma$.
Squaring gives
\begin{align*}
 2wM_\sigma c_\sigma&=w^2+M_\sigma^2-M_{-\sigma}^2
                   -M_\sigma Q_\sigma+M_{-\sigma}Q_{-\sigma},\\
 M_+M_-|z_++z_-|^2&=w^2-x^2+x(Q_+-Q_-).
\end{align*}
In (i), $2M_\pm c_\pm=w\pm x\pm(N-2w)\xi$, so
$|c_\sigma|/|z_\sigma|\le(0.4+0.6\cdot1.54/12.46)/0.9929<0.478$
since $(w\pm x)/(N-w\pm x)\le1.54/12.46$.
In (iii), writing $n=N-w$ and using $|x|\le0.30$ in the first identity,
\[
 \frac{w}{n-0.30}-\frac{0.30n}{w(n-0.30)}-\frac{0.061}{2w}
 \le c_\sigma\le
 \frac{w}{n+0.30}+\frac{0.30n}{w(n+0.30)}+\frac{0.061}{2w}.
\]
Indeed $\big(w^2+nv+\gamma(n-v)/2\big)/(w(n+v))$ increases
in $v=\pm x$ for $\gamma=0,0.061$, since $n^2-w^2>0.061n$.
Use $\gamma=0$ for the lower estimate, $\gamma=0.061$ for the upper,
and $(n-0.30)/(n+0.30)\le1$. The lower bound increases with $w$ at
fixed $n$ and the upper bound is convex in $w$. For $v=\pm0.30$,
the term $(w^2+nv)/(w(n+v))$ decreases with $n$ since $v^2<w^2$.
Using
$7.96\le n\le10.14$ gives $-0.32<c_\sigma/|z_\sigma|<0.58$.
Thus the two centroid arguments relative to $z_0$ have opposite
signs, say $A_0,-B_0$ in $(-\pi,\pi)$.
Since $M_+|z_+|\sin(A_0+B_0)=-w\sin B_0<0$,
\[
 0<\frac{A_0+B_0-\pi}{2}
 \le\arcsin\frac{|z_++z_-|}{2\min_\sigma |z_\sigma|}<0.088,\ 0.133 ,
\]
by $|z_++z_-|^2\le4(w^2+Q^2/4)/((N-w)^2-x^2)$.
The means therefore differ from $A_0/2,B_0/2$ by at most
$(D_*+0.0296)/2$ in (i) and $(D_*+0.069)/2$ in (iii), using
continuous arguments near each centroid. The displacement of
the singleton cancels in $\delta$, giving the table.
Individual deviations from the means are bounded by
$\sqrt{L_*/\min_i k_i}<0.166,0.156$, so the angles are acute.

In (ii) we have $|w_i-1|<0.153$. The doubled deviations from the
two horizontal poles have magnitudes
$\arcsin|\eta_i|\le1.034|\eta_i|$ since $|\eta_i|\le\sqrt{0.157/0.847}$.
The poles therefore separate the two classes relative to the singleton
since $\arccos(0.75)>0.72$. Horizontal balance and
$1-|\xi_i|\le\eta_i^2$ give $|M_+-M_-|\le wH_0+R_0$,
so each $W_\sigma>0.46N$. Comparing with the images of the poles
as above gives
\[
 L_*\le 1.0044(1.0042\cdot1.034)^2 R_0/4<0.272R_0 .
\]
Each mean differs from the original pole angle relative to the
singleton by at most $0.0042+\sqrt{0.272R_0/(0.46N)}$. Hence both
means are between $\pi/2-D$ and $D$, where
\[
 D=\tfrac12\arccos(-H_0)+0.0042+\sqrt{0.272R_0/(0.46N)}
 <1.078,\ 1.136,\ 1.202,\ 1.240
\]
in the four cases. Adding the two errors by Cauchy--Schwarz
gives $|\delta|<0.0084+\sqrt{2\cdot0.003}<0.086$.
All deviations from the means are below $\sqrt{0.272\cdot0.157/0.84}<0.226$,
so again the angles are acute.

\paragraph{Summing the equations.}
Set $\Theta=\mathsf P+\mathsf D-\pi/2$, $\mathcal T(t)=\sin t\cos^{1+s}t$
on the acute arc and $\mathcal H(t)=\sin t\cos t\,|\sin t|^s$.
The singleton equation yields
$W_+\mathbb E \mathcal T(\mathsf P)=W_-\mathbb E \mathcal T(\mathsf D)$.
Summing the positive equations with weights $k_i$ cancels
the internal terms, so
\[
 \mathbb E \mathcal H(\Theta)
 =\frac{k_0}{W_+}\mathbb E \mathcal T(\mathsf D)
 =\frac{k_0}{\sqrt{W_+W_-}}\sqrt{\mathbb E \mathcal T(\mathsf P)\mathbb E \mathcal T(\mathsf D)}
 \le \frac{k_0}{2\sqrt{W_+W_-}}.
\]
In cases (i), (ii), and (iii), the last quantity is below
$0.092$, $0.041$, and $0.149$, respectively, by the weight bounds and
$4M_+M_-=(N-w)^2-x^2$ in (i) and (iii).
Also $|\Theta-\delta|\le\sqrt{2L_*/\min_i k_i}<0.235,0.320,0.220$,
respectively. We obtain
\[
 \delta<0.103\ \text{in (i)},\quad
 -0.003<\delta<0.044\ \text{in (ii)},\quad
 \delta<0.175\ \text{in (iii)} .
\]
Indeed, with $t_+=\max(t,0)$, $\mathcal H(t)\ge t-\frac23 t_+^3-0.368s$
for $|t|<1$. For $t\le0$ use $\mathcal H(t)\ge t$. For $t>0$
use $\sin(2t)/2\ge t-2t^3/3$, $1-u^s\le-s\log u$ and
$-u\log u\le1/\mathrm e$ at $u=\sin t$.
For $\delta\ge0$ expand the cubic at $\delta$ to get
$\mathbb E\Theta_+^3\le\delta^3+(3\delta+\sup|\Theta-\delta|)v$,
also valid across zero by bounding the cubic remainder
by $\sup|\Theta-\delta|(\Theta-\delta)^2$.
Substitute the preceding bounds, first obtaining $\delta<0.18$
in (iii) and then substituting again. For negative $\delta$ in (ii)
use the same estimate on $-\Theta$ and the oddness of $\mathcal H$.

\paragraph{Testing the extremes.}
If some class occupies several lines, choose it as $I_+$,
reflecting as needed. If both do, also arrange that $\bar d\le\bar P$.
Let $m_*$ and $h$ be the midpoint and half-length of the interval
of positive angles. Put $U=m_*+h$ and $y_*=|m_*-\bar P|$. We will use
\[
\begin{array}{c|cc}
 &h^2+y_*^2 & y_*\\\hline
 \mathrm{(i)} & <0.014&<0.083\ \text{and }<0.071\ (N\le17)\\
 \mathrm{(ii)} &\le 0.272R_0/1.68&\le\sqrt{0.272R_0/0.84}/2\\
 \mathrm{(iii)}&\le0.303Q/1.54&\le
 (1-2\rho)\sqrt{0.303Q/(0.77(1-\rho))}/2
\end{array}
\]
Here $\rho=0.17,0.138$ for $N=9,11$. Indeed, let $\rho$ be
any lower bound for the positive endpoint probabilities,
using $0$ when no refinement is needed. For $N\le17$ in (i)
one can take $0.093$ by $W_+\le1.027(17-0.824+0.5)/2$.
The values in (iii) follow from $W_+\le1.063(N-0.86+0.30)/2$.
If $k_{\min}=\min_i k_i$ and $b_*$ is the larger absolute endpoint
deviation, then
\[
 W_+\operatorname{Var}\mathsf P\ \ge\
 k_{\min}\max\{2(h^2+y_*^2),b_*^2/(1-\rho)\},\qquad
 y_*\le \frac{1-2\rho}{2(1-\rho)} b_* .
\]
For the variance use both endpoints, or Cauchy--Schwarz on all
labels except the farther endpoint. For the midpoint use that
the opposite deviation has size at least $\rho b_* /(1-\rho)$.

Take $t=\tan(m_*-h)$, $u=\tan U$, $\ell=\tan\mathsf D$.
The interval in \eqref{sec:pow} has midpoint $Z_*(\mathsf D)/\cos\mathsf D$
and half-length $J_*(\mathsf D)/\cos\mathsf D$, where
\[
 Z_*(v)=\frac{\cos m_*\sin(m_*+v-\pi/2)+\sin^2 h\cos v}{\cos(2h)},
 \qquad J_*(v)=\tfrac12\tan(2h)\sin v .
\]
For $\eta=m_*+\bar d-\pi/2$, the central value is
\[
 c_*=\frac{Z_*(\bar d)}{\cos\bar d}
 =\frac{\tan\bar d\sin\eta\cos\eta-\sin^2\eta+\sin^2 h}{\cos(2h)} .
\]

\emph{One negative slope.}
The midpoint $c_*$ cannot exceed $0.278$, as we show below.
On the other hand $B<1$. Indeed
\[
 B\le\frac{\tan D\sin E_*\cos E_*+H_*}{1-2H_*}
          +\tfrac12\tan(2\sqrt{H_*})\tan D<0.99 .
\]
Here $(D,E_*,H_*)$ bounds $(\bar d,\eta,h^2)$ componentwise.
We take $(1.16,0.232,0.014)$ in (i) and (iii), and
$(1.24,0.157,0.026)$ in (ii).
We dropped $-\sin^2\eta$ and used $|\eta|<\pi/4$.
As $f_s$ increases on $(-1,0]$ and is
positive on $(0,1)$, the inequality $f_s(B)\le f_s(A)$ forces $A>0$.
Thus $\tan(m_*-h)\tan\bar d>1$, so $\Theta>0$ and $\eta>0$.
Concavity of the $s$th power in \eqref{sec:pow} now gives $c_*>0.278$.

For $\bar d\le0.94$ use $\eta<0.232$, $h^2<0.014$ in (i) and (iii),
or $\eta<0.157$, $h^2<0.026$ in (ii). Substituting the upper bounds
in $c_*$ works since $\tan\bar d\le\tan(0.94)$ and the resulting
numerator increases with $\eta$ up to $0.94/2$.
For $\bar d>0.94$ we use an additional cancellation.
Let $d_0$ be the acute angle of the negative line relative to
the singleton before applying $C^{1/2}$. The sum of squared
components of the rows of $Z$ perpendicular to this line is $m$.
All these components are multiplied by the same factor when
computed perpendicular to the image line, since the two linear
functionals have the same kernel. Consequently
\[
 \frac{k_0\sin^2\bar d}{W_+}
 \le
 \left(\frac{r_0}{\min_i r_i}\right)^{s/2}
 \frac{w\sin^2 d_0}{m-w\sin^2 d_0}
 =:\mathcal R.
\]
Indeed the transformed positive rows contribute at most
$\sum_{i\in I_+}r_i$ to the perpendicular sum.
Dividing the summed equation by $\cos^s\bar d$ now gives
\[
 \delta\le\mathcal R\cot\bar d+\varepsilon,\qquad
 \varepsilon=0.0066,\ 0.0016,\ 0.0165
 \quad\text{in (i), (ii), (iii), respectively}.
\]
For this, $\mathcal H(t)/\cos^s\bar d\ge
t-\frac23t^3-0.368s\cos\bar d$ on $0<t<1$ by applying the same
logarithm bound to $\sin t/\cos\bar d$ when this ratio is below one.
Use the cubic estimate above with the individual deviation bounds
$0.166,0.226,0.156$ and $\cos\bar d<\cos(0.94)$.

In (i) and (iii), put $\tau=M_--M_+$.
The negative class also occupies one line before applying the
invertible map $C^{1/2}$, so $Q_-=0$. The centroid identity gives
\[
 -\cos(2d_0)=\frac{w^2+(N-w)\tau+M_+Q}{w(N-w+\tau)},\qquad
 \frac{w\sin^2d_0}{m-w\sin^2d_0}
 =\frac{w+\tau+M_+Q/N}{N-2w-M_+Q/N}.
\]
Here $M_+/N\le1/2$ since $|\tau|<w$. The prefactor in $\mathcal R$ is below
$1.003$ in (i) and $1.009$ in (iii) by
$r_0/\min_i r_i\le1.04(1+\Delta)/((1-\sqrt V)(1-\Delta))$.
Thus in (i) $\mathcal R<0.146$ for $N\le17$ and $<0.095$ for
$N\ge19$. In (ii) use $0.847<w_i<1.153$ and
$m\ge15.5$. The prefactor is below $1.001$.
Since the negative class occupies one line, its original doubled
angle differs from its pole by at most
$\arcsin\sqrt{R_0/(0.46N)}$, as its mass is above $0.46N$.
Thus $d_0\le\arccos(-H_0)/2+\tfrac12\arcsin\sqrt{R_0/(0.46N)}$.
This gives $\mathcal R<0.072$, improved to $0.065$ when $H_0=0.56$.

To finish, let $D,R_*,Y_*,B_*$ bound
$\bar d,\mathcal R,y_*,h^2+y_*^2$ from above. With
$u_*=R_*\cot D+\varepsilon+Y_*$ we claim
\[
 (c_*-0.278)\cos(2h)\le
 \tan D\sin u_*\cos u_*-\sin^2 u_*+1.556(B_*-Y_*^2)-0.278 .
\]
Indeed after clearing the denominator, use
$\sin^2 h\le B_*-y_*^2$ and $\eta\le R_*\cot\bar d+\varepsilon+y_*<0.30$.
The bound increases with $y_*$ up to $Y_*$, since
$\tan(0.94)\cos(0.60)-\sin(0.60)>3.112\cdot0.113$.
It also increases with $\bar d$ because the first term becomes
$(R_*+(\varepsilon+Y_*)\tan\bar d)\sin(2\eta)/(2\eta)$
and the substituted $\eta$ decreases.
In (i) take $D=1.062$, $B_*=0.014$ and the stated bounds for
$R_*,Y_*$. In (ii) take the four upper bounds for $D$ above,
$R_*=0.072$ (or $0.065$ when $H_0=0.56$), $B_*=0.272R_0/1.68$ and $Y_*=\sqrt{B_*/2}$.
Substitution gives a negative right side in each case.

For (iii) let $z,Q_0$ denote the respective upper endpoints for
$|x|$ and the $N=9$ bound on $Q$ in the hypothesis. We may take
$R_*$ by rounding up $1.009(1.04+z+Q_0/2)/(6.92-Q_0/2)$.
The upper bound $D$ follows from $\bar d\le d_0+0.058$ and the
display for $-\cos(2d_0)$, taking $\tau=z$, $Q=Q_0$, $N=9$
and the worse of $w=0.86,1.04$. Indeed the quotient increases
in $\tau$, decreases in $N$ for $\tau=z$ (differentiate),
and clearing the denominator against a positive upper bound
leaves a convex quadratic in $w$. The bounds $Y_*,B_*$ follow
from the endpoint estimates with the respective $Q$ bounds.
\[
\begin{array}{c|rrrrrr}
 z&0.05&0.10&0.15&0.20&0.25&0.30\\\hline
 D&0.948&0.971&0.999&1.027&1.053&1.079\\
 R_*&0.1642&0.1712&0.1782&0.1851&0.1915&0.1978\\
 Y_*&0.0562&0.0548&0.0529&0.0504&0.0451&0.0374\\
 B_*&0.0121&0.0115&0.0107&0.0097&0.0078&0.0054\\\hline
 \text{upper bound on the right side}&-0.040&-0.030&-0.019&-0.008&-0.003&-0.003
\end{array}
\]
This rules out a single negative slope.

\emph{Several negative slopes.}
Now $\bar d\le(\pi/2+0.175)/2<0.873$.
Reweight the law of $\mathsf D$ by $L(v)=\sin v\sin(U+v)$,
normalizing to obtain a probability $\nu$.
The negative-label weights in \eqref{sec:pow} are proportional
to $k_j L(\mathsf D_j)\cos^s\mathsf D_j$. Thus with $\omega$
independent and uniform on $[-1,1]$,
\[
 \mathbb E_{\nu,\omega}|Z_*(\mathsf D)+\omega J_*(\mathsf D)|^s
 >0.278^s\mathbb E_\nu\cos^s\mathsf D .
\]
Using the quadratic mean on the left and the geometric mean on
the right gives
\[
 \mathbb E_\nu(Z_*^2+J_*^2/3)
 >0.278^2\exp(2\mathbb E_\nu\log\cos\mathsf D).
\]

Write $e=\mathsf D-\bar d$ and
$v_L=\operatorname{Var}\mathsf D/\mathbb E L(\mathsf D)$.
We claim that the last inequality forces
\[
 0.278^2<c_*^2+2.66 v_L+0.67h^2 .
\]
We first finish the proof assuming this claim. For (i),(ii) use, respectively,
\[
\begin{array}{c|ccc|c}
 &\eta&\bar d&h^2& |c_*|\\\hline
 \mathrm{(i)}&(-0.113,0.186)&<0.837&<0.014&<0.19\\
 \mathrm{(ii)}&(-0.116,0.157)&<0.808&<0.026&<0.175 .
\end{array}
\]
The last column follows by using the endpoint values of $\eta$
with the upper bound for $\bar d$ in the formula for $c_*$,
since $0<\bar d-2\eta<\pi$ at that bound.
As $|L''|\le2$,
\[
 \mathbb E L(\mathsf D)\ge
 \sin\bar d\cos(U+\bar d-\pi/2)-\operatorname{Var}\mathsf D
 > 0.44,\ 0.30,\ 0.49
\]
in the three cases by $|U+\bar d-\pi/2|<0.269,0.270,0.331$,
respectively. Thus $v_L<0.0092,0.010$ in (i),(ii), respectively. Both
$0.19^2+2.66\cdot0.0092+0.67\cdot0.014$ and
$0.175^2+2.66\cdot0.010+0.67\cdot0.026$ are below $0.278^2$,
contradicting the claim.

In (iii) we have $Q>0$, since $L_*>0$. Put
$f=W_-\operatorname{Var}\mathsf D/(0.303Q)$,
so $0\le f\le1$. The endpoint estimates use only the positive
variance, hence
\[
 v_L\le0.0107 f,\qquad y_*\le0.057\sqrt{1-f},\qquad
 h^2\le0.0121(1-f).
\]
Using $-0.126<\eta<0.175+0.057\sqrt{1-f}$ and $\bar d<0.873$
gives $|c_*|<0.233$ throughout and $|c_*|<0.213$ for $f\ge1/2$.
Thus the claimed right side is at most
\[
 \max\{0.233^2+(2.66\cdot0.0107+0.67\cdot0.0121)/2,\
       0.213^2+2.66\cdot0.0107\}<0.278^2.
\]

Finally, to prove the claim, $|L'|\le1$ implies
$|\mathbb E_\nu e|\le v_L$ by centering before reweighting.
Also $\mathsf D<1.041$ by adding the individual deviation bounds to the respective upper bounds $0.837,0.808,0.873$ on $\bar d$,
so $\mathbb E_\nu e^2\le v_L\sin(1.041)$.
Since $m_*\ge (\pi/2+\delta)/2-y_*>0.648$
in all three cases, $|Z_*'|\le\cos(0.648)/(1-0.052)<0.86$.
Here the two differentiated terms have opposite signs, since
$|m_*+\mathsf D-\pi/2|<\pi/2$.
Also $Z_*''=-Z_*$, so $(Z_*^2)''/2\le0.86^2$. Finally,
$J_*(\mathsf D)^2\le1.08h^2\sin^2(1.041)$ since $\tan(2h)/(2h)$
increases for $0<h\le\sqrt{0.026}$. Taylor's theorem at $\bar d$
gives, writing $b=\sin(1.041)$ and using $\cos\bar d>0.64$,
\begin{align*}
 \frac{\mathbb E_\nu(Z_*^2+J_*^2/3)}{\cos^2\bar d}
 &\le c_*^2+
 \left(\frac{2\cdot0.233\cdot0.86}{0.64}
 +\frac{0.86^2 b}{0.64^2}\right)v_L
 +\frac{1.08 b^2}{3\cdot0.64^2}h^2,\\
 \mathbb E_\nu\log\cos\mathsf D-\log\cos\bar d
 &\ge-v_L\left(\tan(0.873)+\frac{b}{2\cos^2(1.041)}\right).
\end{align*}
Combining these inequalities with $\exp t\ge1+t$ proves the claim.
Both classes therefore occupy single lines, distinct by acuteness
and the opposite signs of their angles. All trigonometric bounds
above may be checked by the Taylor polynomials of degree $14$ for
sine and cosine with error $|t|^{15}/15!$ for $|t|\le2.2$,
using $\arccos(-u)=\pi-\arccos u$ for $0<u<1$.
\end{proof}

\section{Two estimates for the projection}\label{mid:csec}

Throughout the localization argument $N=2a+1$, $a\ge3$,
$0<\beta=2-p\le 0.73/a^2$, and $X$ minimizes the energy.
Use $m=N/2$, $\lambda=m-1$ and the projection $P$, weights $w_i$,
doubled directions $z_i$ and variance sum $V$ of
Proposition~\ref{th:trans26}, also when $a=3$. Thus
\[
 t_{ij}=\frac{P_{ij}^2}{P_{ii}P_{jj}}
 =\frac{1+z_i\cdot z_j}2,\qquad
 \sum_iw_i=N,\qquad \sum_i w_i z_i=0 .
\]
We first bound the cost of moving the weights away from one and
the cost of moving the directions away from a pair of poles.
For seven labels a cut estimate prevents a nearly orthogonal
splitting outside the mixed orbit. For $N\ge9$ a moment estimate will locate
a single exceptional label.

\paragraph{The two costs.}
Write $E=\mathcal E_p(X)$, $\alpha=\beta/(2-2\beta)$,
$h_\nu(t)=(t-t^{1+\nu})/\nu$ for $0\le t\le1$, $\nu>0$.
For fixed $t$, $h_\nu(t)$ decreases in $\nu$ by convexity of
$\nu\mapsto t^{1+\nu}$. For $0<w<m$ put
\begin{align*}
 D_b(w)&=\lambda\left[\left(\frac{\lambda w}{m-w}\right)^{1-b}-1\right]
 -(1-b)m(w-1),&
 \Lambda_i&=w_i^{-\beta}\left(\frac{\lambda}{m-w_i}\right)^{2-\beta},\\
 w_-&=m/(a+1),\quad w_+=m/a,&
 \mu_b&=(a+1)D_b(w_-)+aD_b(w_+).
\end{align*}
Here $0\le b\le b_{\max}$ with $b_{\max}=0.082,0.046,0.030$ for
$a=3,4,5$ respectively, and $b_{\max}=0.73/a^2$ for $a\ge6$. Lemma~\ref{mix:cut} gives
$w_i>0.4w_-> b_{\max}m$, and $P_{ii}<1$ since $G_{ii}=1$.
Let $H$ be any positive upper bound on $2(\lambda^p E-N\lambda)/\beta$.
Equation~\eqref{mix:yineq} and comparison with the mixed pair give
\begin{equation}\label{mid:both}
 D+\tfrac{\beta}2 F\le\lambda^p E-N\lambda\le
 \min(\mu_\beta,\beta H/2),
\end{equation}
where
\[
 D=\sum_i D_\beta(w_i),\qquad
 F=\sum_{i,j}w_iw_j\Lambda_i h_\alpha(t_{ij}).
\]
Indeed take $u_i=(w_i/m)^{-\beta}(1-w_i/m)^{\beta-1}$,
the maximizing multiplier, increasing for $w_i/m>\beta$.
Multiply \eqref{mix:yineq} by $\lambda^p$ and use symmetry to
replace $(\Lambda_i+\Lambda_j)/2$ by $\Lambda_i$ in the sum.
The linear part in $D_\beta$ sums to zero because $\sum_i w_i=N$.
The mixed energy $S_p$ satisfies $\lambda^p S_p-N\lambda=\mu_\beta$
by substitution. Below we choose $H$ by
comparison with a lifted configuration of energy $A_p(z)$.

The curvature
\[
 D_b''(w)=\frac{2(1-b)m\lambda^2}{(m-w)^3}
         \left(1-\frac{bm}{2w}\right)
         \left(\frac{\lambda w}{m-w}\right)^{-b}
\]
is positive on the stated weight range. Its logarithmic derivatives
in $w$ and $b$ are respectively
\begin{equation}\label{mid:derivs}
 \frac{3-b}{m-w}-\frac b w+\frac{bm}{w(2w-bm)}>0,
 \qquad -\frac1{1-b}-\frac m{2w-bm}+\log\frac{m-w}{\lambda w}<0 .
\end{equation}
Use $3w>bm$ for the first sign and
$\log((m-w)/(\lambda w))\le(m-w)/(\mathrm e\lambda w)<m/(2w)$
for the second.
Since $D_b(1)=D_b'(1)=0$, $D_b\ge0$ and decreases with $b$
on this weight range by integrating the curvature twice.
In particular $\mu_0=(1/(a-1)+1/a)/4$ by substitution,
and $D_b(v)/(v-1)^2$ is increasing by Taylor's integral remainder,
with the ratio extended continuously at one.
Also $D_b(1.5)\ge D_b(0.5)>\mu_0$. Indeed for
$a=3,4,5$ $D_b(0.5)$ exceeds $0.225,0.237,0.241$ respectively at
$b=b_{\max}$. For $a\ge6$, since $\lambda/(2m-1)<1$,
$D_b(0.5)\ge D_0(0.5)-bm/2> 0.25-0.066$. Thus $0.5<w_i<1.5$.
Since $D,F\ge0$, division by the smaller upper bound in
\eqref{mid:both} gives $D/\mu_\beta+F/H\le1$.

\paragraph{Two comparisons used below.}
First we compare the two slopes at the mixed pair. With
$r=1/(2a)$ and $U=1.6$ for $a=3$, $U=1.1$ for $a\ge4$, we have
\begin{equation}\label{mid:sloperatio}
 \frac{D_\beta'(w_+)-D_\beta'(w_-)}{\mu_\beta}
 \le \frac{4}{1-rUe^{rU}/6}
 <\begin{cases}4.26&a=3,\\4.14&a\ge4.\end{cases}
\end{equation}
Indeed, for $f=D_\beta''$ we have $0<f'/f\le U$ on $[1,w_+]$
by \eqref{mid:derivs}, since
$3/(m-w_+)+b_{\max}(m/(2-b_{\max}m)-1)\le U$.
Here the two terms involving $1/w$ are combined before bounding.
Put $t=1/(2a+2)$ and
$I_f=\int_{1-t}^{1+r} f(w)\,dw$. Since $ar=(a+1)t=1/2$,
integrating twice from one gives
\[
 I_f-4\mu_\beta
 =\int_0^1(2u-1)[r f(1+ru)+t f(1-tu)]\,du
 \le r^2 Ue^{rU} f(1)/6 .
\]
Integrate by parts with $u(1-u)$ and drop the nonpositive
term. Now $I_f\ge r f(1)$ gives \eqref{mid:sloperatio}.

Second, for any fixed squared height $z$ let
$E_z(b)=\lambda^{2-b}A_{2-b}(z)$. Omitting zero terms gives a sum of exponentials
of affine functions, hence convex, with $E_z(0)\ge N\lambda$ by
the trace bound. For $0\le b_0\le\beta\le b_1$ we may therefore use
\begin{equation}\label{mid:chord}
 H=2\frac{E_z(b_1)-E_z(0)}{b_1}+2\frac{E_z(0)-N\lambda}{b_0}
\end{equation}
in \eqref{mid:both}. When $b_0=0$ take $z=1/(2a\lambda)$,
for which $E_z(0)=N\lambda$ by substitution, and omit the last term.

\begin{lemma}\label{mid:connect}
Let $a=3$ and exclude the mixed pair. The graph on seven labels
with edges $t_{ij}>0.005$ is connected, as is the graph with edges
$|R_{ij}|/\sqrt{R_{ii}R_{jj}}>0.015$, for the stress $R$
of Lemma~\ref{str:rows}. In \eqref{mid:both} we may take $H=6.387$.
\end{lemma}

\begin{proof}
Take $b_0=0,b_1=0.082$ in \eqref{mid:chord} to obtain $H<6.387$.
Set $c=0.005$. Across any cut with $t_{ij}\le c$ the two total weights would be
close to $m$. Moving one total away from $m$ saves a first-order
amount in the diagonal cost. We show that the angular cost exceeds
this saving, using contributions both across the cut and within the
heavier side.

Assume throughout that the list is outside the mixed orbit.
Write $mP=ZZ^\top$, $Z^\top Z=m\mathrm{Id}_2$, with rows $\sqrt{w_i}\,q_i^\top$
for unit vectors $q_i\in\mathbb R^2$. Suppose that $t_{ij}\le c$
across a cut with nonempty sides $I,J$. Put
$B_I=\sum_{i\in I} w_i q_i q_i^\top$, $W=\operatorname{tr} B_I$.
Then $B_I+B_J=m\mathrm{Id}_2$ and
\[
 W(m-W)\le\operatorname{tr}(B_I B_J)\le cW(2m-W).
\]
Exchanging sides gives $|m-W|\le mc/(1-c)<0.5$.
Every set of $a$ labels has weight less than $m$ by
Lemma~\ref{mix:light}, since its complement would otherwise
have projection trace at most one. Both sides
must contain at least $a$ labels, since otherwise one could enlarge
the smaller side to $a$ labels by adding weights greater than $0.5$.
Take $|I|=a$, $W=m-\delta$, $\delta>0$. Tangents at $w_+,w_-$ give
\[
 D\ge \mu_\beta-\delta\big(D_\beta'(w_+)-D_\beta'(w_-)\big).
\]
Within $J$ all $t_{ij}\ge(1-2c)^2$ by comparison with a perpendicular
to any one line in $I$. We have
$\sum_{i,j\in J}w_iw_j(1-t_{ij})\ge2m\delta$ since $B_J$ has
trace $m+\delta$ and eigenvalues at most $m$.
Also $\Lambda_i\ge2^\beta(\lambda/a)^{2-\beta}\ge(\lambda/a)^2$ by
evaluation at $w_i=0.5$, since the logarithmic derivative
$(2w_i-\beta m)/(w_i(m-w_i))$ is positive.
Furthermore $\sum_{i\in I,j\in J}w_iw_jt_{ij}
=\operatorname{tr}(B_I B_J)\ge (m-\delta)\delta$.
Using $h_\alpha(t)\ge t(1-t)$ within $J$ by concavity of $t^\alpha$,
and $h_\alpha(t)/t\ge h_\alpha(c)/c$ across the cut, we obtain
\[
 \frac{D_\beta'(w_+)-D_\beta'(w_-)}{\mu_\beta}
 \ge\frac F{\delta H}\ge
 \frac{N(\lambda/a)^2}{H}
 \left(\frac{1-2c}{1-c}\frac{h_\alpha(c)}c+(1-2c)^2\right).
\]

But the left side is less than $4.26$ by \eqref{mid:sloperatio},
whereas the right side exceeds $4.31$ even at $H=6.387$ and
$\alpha=0.082/(2-2\cdot0.082)$.

\paragraph{The stress graph for seven labels.}
Write the rows in $R=YY^\top$ as
$\rho_i e_i^\top$ with $\|e_i\|=1$, $\rho_i>0$. For a putative
cut $I,J$ with $|e_i\cdot e_j|\le\varepsilon=0.015$ across it,
let $R_I=\sum_{i\in I}\rho_i^2$ and likewise for $J$, so
$R_I+R_J=E$. For $B=\operatorname{adj}(Y^\top Y)$ the planar
adjugate formula gives
\[
 e_i^\top B e_j
   =\sum_k\rho_k^2\det(e_i,e_k)\det(e_j,e_k).
\]
Two directions on the same side have determinant of modulus at most
$2\varepsilon$ by resolving both along one opposite direction
and its perpendicular. Thus for $i\in I,j\in J$ the last display has
modulus at most $2\varepsilon E$, while $e_i^\top Be_i\ge
(1-\varepsilon^2)R_J$, and similarly on interchanging the sides.
Using $P=Y(Y^\top Y)^{-1}Y^\top$ gives
\[
 t_{ij}\le \frac{4\varepsilon^2}{(1-\varepsilon^2)^2(R_I/E)(R_J/E)} .
\]
The mixed pair gives $E\le L_2(p)+L_3(p)<3.06$, and
$\rho_i^2=\sum_{j\ne i}|G_{ij}|^p\ge P_{ii}/(1-P_{ii})>1/6$
by Cauchy--Schwarz in $(GP)_{ii}=0$. Each fraction is therefore
above $1/(6\cdot3.06)$. As they sum to one, this gives
$t_{ij}<0.020$. Applying the preceding trace estimate with
$c=0.020$ gives $\sum_{i\in I}P_{ii}>0.97$ on each side.
Now both fractions exceed $0.31$, so their product exceeds
$0.31\cdot0.69$. This yields $t_{ij}<0.005$, contradicting the
projection connectivity just proved.
\end{proof}

\paragraph{A moment bound.}
Suppose $N\ge9$. Diagonalize the second moment
$\sum_i w_i z_i z_i^\top$ of the planar vectors in an orthonormal
basis. Write $z_i=(X_i,Y_i)$ or equivalently $X_i+\mathrm i Y_i$,
with the smaller eigenvalue on the vertical axis. Thus
$\sum_i w_iX_iY_i=0$ and $\sigma=\sum_i w_iY_i^2\le N/2$. For
$\beta/(2-2\beta)\le\nu\le0.024$ put
\[
 J_i=\sum_j w_j h_\nu(t_{ij}),\qquad J=\sum_i w_iJ_i,\qquad
 U=\sum_iw_i X_i^2Y_i^2,\qquad T=\frac{(N-2\sigma)^2}N U.
\]
We will use the estimate
\begin{equation}\label{nine:mom}
 J\ge \sum_{j=0}^{25}d_j T^j[\sigma(N-\sigma)]^{1-j}
       +0.63\left|\sum w_i z_iY_i^2\right|^2,
\end{equation}
where the sum over $j$ is zero by convention if $\sigma=0$
(then $T=0$). Here
$d_0=2h_\nu(1/2)$ and
$d_j=d_{j-1}-2^{-\nu}(1+\nu)
\prod_{u=1}^{2j-2}(1-\nu/u)/(2j(2j-1))$ for $j\ge1$.
In fact, twice the even part of $h_\nu((1+v)/2)$ equals
$(1-v^2)\sum_{j\ge0}d_jv^{2j}$ by the binomial expansion as in
Lemma~\ref{mix:young}. All nonconstant coefficients in the even
part are negative, and the series sums to zero at one by continuity
and monotone convergence of the negative terms. Hence each $d_j>0$.
For $v=z_i\cdot z_j$ the weights $w_iw_j(1-v^2)/2$ sum to
$\sigma(N-\sigma)$ and their moment in $v^2$ is
$(N^2-|\sum w_i z_i^4|^2)/16\ge T$. For the identity use
$v^2(1-v^2)/2=(1-\cos(4\gamma))/16$ for
$\gamma=\arg z_i-\arg z_j$.
For the inequality use
\[
 \sum w_i z_i^4=N-8U-8\mathrm i\sum w_iX_iY_i^3,\qquad
 (\sum w_i X_iY_i^3)^2\le U(\sigma-U-\sigma^2/N)
\]
by centering $Y_i^2$ at $\sigma/N$. Apply Jensen termwise,
with zero contribution for $\sigma=0$.
In the odd part the linear term sums to zero and higher powers
have positive coefficients. Their cosine expansions have nonnegative
coefficients by expanding $(e^{\mathrm i\gamma}+e^{-\mathrm i\gamma})^k/2^k$
for each power $k$. The weighted sum of the harmonic of order
$n$ equals $|\sum_i w_i z_i^n|^2$. Keeping the harmonic of order
three in degrees $3$ through $49$ and using
$\sum w_i z_i^3=-4\sum w_i z_iY_i^2$ gives the factor
\[
 8\sum_{j=1}^{24}
 \frac{2^{-\nu}(1+\nu)\binom{2j+1}{j-1}}
 {4^j\,2j(2j+1)}\prod_{u=1}^{2j-1}(1-\nu/u)>0.63.
\]
For this rational comparison replace $\nu$ by $0.024$ (combine
$1+\nu$ with $1-\nu$) and $2^{-0.024}$ by $1-0.024\cdot 0.694$.

\section{Analytic localization for at least thirty-one columns}

\begin{theorem}\label{th:young61}
If $N=2a+1\ge31$ and $0<2-p\le 0.73/a^2$, every minimizer has
at most three row directions.
\end{theorem}

\begin{proof}
Exclude the mixed pair, which has two row directions. In the principal
coordinates of \eqref{nine:mom} remove a label $0$ with smallest
$h=|X_0|=\min_i|X_i|$. Write $t=h^2$, $y=1-t$, $w=w_0$ and
$\rho=\sigma-wy$. We will prove that
\[
 (h,\rho)\le(0.45,0.157),\quad(0.56,0.122),\quad(0.68,0.075)
 \quad\text{or}\quad(0.75,0.035)
\]
componentwise. The key is to estimate the pairs containing $0$
separately. Their angles can be far from those of the other pairs,
so a single tangent in Jensen's inequality loses too much.

\paragraph{The energy bound.}
Use $\nu=0.001628>\beta/(2-2\beta)$ in \eqref{nine:mom}. We use
$H=0.791N$, justified below. Put $\gamma=(2-\beta)/\lambda-\beta$
and $e_i=\gamma J_i/H$. We claim
\begin{equation}\label{eq:y61budget}
 \begin{gathered}
 D/\mu_\beta\ge (N-1)V,\qquad |w_i-1|<0.184,\\
 D/\mu_\beta+1.264 J/N+\sum_i e_i(w_i-1)\le1,\qquad
 D/\mu_\beta+0.974\cdot1.264 J/N\le1,\\
 0\le e_i<0.065,\qquad \sum_i e_i<0.174 .
 \end{gathered}
\end{equation}
In fact $D_\beta(0.5)\ge N/(4(N-1))-\beta m/2>0.233$
(the lower bound is at least $1/4+(1-2.92N/(N-1))/(4(N-1))$).
Thus $0.932V\le\mu_0\le(1/14+1/15)/4$ and $|w_i-1|<0.20$.
On $[0.80,1.20]$ the first expression in \eqref{mid:derivs} is at most
\[
 \frac3{m-1.20}+\frac{\beta m}{0.8(1.60-\beta m)}<\frac8N ,
\]
since after inserting $\beta=0.73/a^2$ and multiplying by $N$ both
terms decrease. Thus for $|r|\le0.20$,
\[
 e^{-8|r|/(3N)}
 \le \frac{D_\beta(1+r)}{Cr^2}
 \le e^{8|r|/N},\qquad C=D_\beta''(1)/2,
\]
by integrating the curvature against $2(1-u)\,du$ at $1+ur$
on $[0,1]$ and using Jensen for the lower bound (the ratio at
zero is one). At $w_\pm$ we have $|r|\le1/30$ and the sum of
the squared deviations with multiplicities is $N/(N^2-1)$. Hence
\[
 D/\mu_\beta\ge e^{-0.8/N}(N^2-1)V/N\ge(N-1)V ,
\]
which implies the weight bound. By \eqref{mid:sloperatio} with
$r\le1/30$ and $U=1.1$, the difference of slopes divided by
$2\mu_\beta$ is below $2.024$.
To justify $H$ take the trial $z=1/(2a\lambda)$ as in
\eqref{mid:chord}. With $u_1=\log(2(N-1)/(N-2))$ and $u_2=\log(N-1)$,
\[
 \frac{2}{N\beta}\left[(N-2)(e^{\beta u_1/2}-1)
       +\tfrac12(e^{\beta u_2}-1)\right]
 \le\frac{(N-2)u_1+u_2}N+\frac{\beta e^{\beta u_2}}4(u_1^2+2u_2^2/N)<0.791 .
\]
The first term decreases since $2u_1<u_2$. Taylor's remainder gives
the second, maximal at $N=31$, $\beta=0.73/15^2$ since $u_1,u_2^2/N$
and $u_2/(N-1)^2$ decrease. The terms are below $0.78986,0.00105$.
In \eqref{mid:both} use $\Lambda_i\ge1+\gamma(w_i-1)\ge0.974$ by convexity of $\log\Lambda_i$
and $0<\gamma<0.138$. Since $h_\alpha\ge h_\nu$,
division by the smaller upper bound as before gives both energy
bounds, using $1/0.791>1.264$ and discarding the squares in
$w_i(w_i-1)$. Finally $J_i\le N/\mathrm e$ and
$\sum J_i\le J/0.816$ give the last bounds.

\paragraph{A first use of the moments.}
Let $M$ be the polynomial whose coefficients in ascending order are
\[
 (8756,2433,1381,961,736,597,501,432,380,339,305,278)/10000.
\]
They are lower bounds for $1.264d_j$ by the recurrence in
\eqref{nine:mom}, using $d_0\ge 0.693147-0.241\nu$ and
$2^{-\nu}(1+\nu)<1.0005$.
Completing the squares in the weight deviations gives
$1.264J/N\le1+\sum e_i^2/(4(N-1))<1+0.0001$.
The constant term gives $\sigma<1.20$ since
$M(0)\,1.20(1-1.20/31)>1.0001$. As $U\ge t\sigma$,
\begin{equation}\label{eq:y61ang}
 1.264 J/N\ge A(t)\sigma,\qquad A(t)=(1-1.20/31)M(0.885t),
\end{equation}
using $(1-2\sigma/N)^2/(1-\sigma/N)>0.885$.

Assign either sign at zero. By horizontal balance the sign imbalance
is at most $\sqrt{NV}+\sum_iw_i(1-|X_i|)\le\sqrt{31/30}+\sigma<3$,
so the counts are $a,a+1$. If $h\ge0.868$, write the mass of the larger
class as $m+\delta$. Then $0<2\delta\le\sigma/(1+h)$ by
Lemma~\ref{mix:light} and horizontal balance. Summing the tangents
of $D_\beta$ at $w_-$ on the larger class and $w_+$ on the smaller
one gives
\[
 D\ge\mu_\beta-\delta\big(D_\beta'(w_+)-D_\beta'(w_-)\big)
 \ge\mu_\beta\big(1-2.024\sigma/(1+h)\big).
\]
This contradicts \eqref{eq:y61budget} and \eqref{eq:y61ang}, since
$\sigma>0$ and $0.974\cdot1.868A(0.868^2)>2.024$. Thus $h<0.868$.
Also $wh<1$. Indeed $yA(t)$ decreases by its coefficients
and $(N-1)V\ge N(w-1)^2$ since the deviations sum to zero.
If $w\ge1/0.868$, then
$31(1/0.868-1)^2+0.974(1-0.868^2)A(0.868^2)/0.868>1$
contradicts \eqref{eq:y61budget} and \eqref{eq:y61ang}.

After deletion the count difference is even, at distance at least
$wh$ from either $wh$ or $-wh$. For any nonnegative lower bound $d_*$ on
$|X_i|$ for $i\ne0$, the residual horizontal deficit is at most
$\rho/(1+d_*)$, since $1-|X_i|=Y_i^2/(1+|X_i|)$. Thus
the signed sum of the remaining weight deviations has modulus
at least $wh-\rho/(1+d_*)$. Put $\tau=31/N$. We get
\begin{equation}\label{eq:newhor}
 \begin{aligned}
 &(N-1)V+\sum_i e_i(w_i-1)\\
 &\quad\ge (N-1)(w-1)^2+e_0(w-1)+w^2t
 -2wh\rho/(1+d_*)-\tau(0.0058wh+0.0001).
 \end{aligned}
\end{equation}
To see this, complete the squares at the remaining labels by adding
$e_i/(2(N-1))$ to each deviation. By Cauchy's inequality, $N-1$ times
the sum of the shifted squares is at least
$\left(wh-\rho/(1+d_*)-0.174/(2(N-1))\right)_+^2$, where $x_+=\max(x,0)$.
Use $(a-b)_+^2\ge a^2-2ab$ for $a,b\ge0$,
$1/(N-1)\le\tau/30$ and $\sum e_i^2\le 0.065\cdot0.174$.

For $K=A,M$ put
\[
 \Phi_K(t)=1-t-yK(t)+(2t+yK(t)+0.065)^2/119+0.0001 .
\]
Both functions are convex since $yK(t)$ is concave by its
coefficients and $2t+yK(t)<4$ (differentiate twice).
Combining \eqref{eq:y61ang} and \eqref{eq:newhor} at $d_*=h$
and completing the square in $w-1$ gives
\[
 \rho\big(A(t)-2h/(1+h)\big)\le \Phi_A(t)+0.0058h .
\]
Indeed the linear coefficient has modulus at most $2t+yA(t)+0.065$,
since $2h\rho/(1+h)+0.0058h\le1.206<2\cdot0.841$ and $2t+yA(t)\ge0.841$.

We record the resulting bounds $\rho<0.40$ everywhere and
$\rho<0.25$ for $h\ge0.70$. Here are details of the arithmetic.
On the four intervals with endpoints $0,0.45,0.60,0.70,0.868$ bound
$\Phi_A$ above by its chord in $t$. Use
$A(t)\ge0.8417+0.2069t+0.1039t^2$, replacing $t^2$ and $-2h/(1+h)$
by their tangents at $t=g^2$ and $h=g$, with $g=0.43,0.50,0.62,0.70$
respectively. The resulting coefficient of $\rho$ is positive.
Multiplying by $0.40,0.40,0.40,0.25$ and subtracting the chord and $0.0058h$ gives
quadratics in $h$ with minima above $0.001$ on the intervals,
by taking the vertex if inside and the nearer endpoint otherwise.

\paragraph{Two tangents.}
Set $c=0.816$, $d_*=\sqrt{1-\rho/c}$,
valid since $w_iY_i^2\le \rho$ off label $0$. For $u\in\{0.42,0.75,0.8,0.9\}$ put
\[
 b=M'(u),\quad \ell=M(u)+(1-u)b,\quad
 C_u(\rho)=\ell-b\rho/c-
 \frac{2.47+\ell+(1.1+2b)\sqrt{\rho/c}+(\ell+3b)\rho}{31}.
\]
We claim that
\begin{equation}\label{eq:twotangents}
 \rho\left(C_u(\rho)-\frac{2h}{1+d_*}\right)\le
 (1-\tau)y(1-M(t))+\tau\big(\Phi_M(t)+0.373/31+0.0058h\big).
\end{equation}

First we finish the proof. The left side is concave in $\rho$ for
fixed $h$ since $\rho/(1+d_*)=c(1-d_*)$. The right side increases
in $\tau$, so take $\tau=1$. In each row the reverse strict
inequality holds at both endpoints of the indicated $\rho$ interval.
The last two columns give lower bounds for $C_u$ at these endpoints.
\[
\begin{array}{c|c|c|cc}
 h & \rho & u & \text{left} & \text{right}\\\hline
 {[0,0.70]}&[0.25,0.40]&0.42&0.957&0.853\\
 {[0,0.868]}&[0.157,0.25]&0.75&1.101&0.953\\
 {[0.45,0.868]}&[0.122,0.157]&0.8&1.164&1.096\\
 {[0.56,0.868]}&[0.075,0.122]&0.9&1.271&1.132\\
 {[0.68,0.868]}&[0.035,0.075]&0.9&1.393&1.271
\end{array}
\]
For the endpoint checks we use the following lower bounds for $d_*$.
\[
\begin{array}{c|rrrrrr}
 \rho & 0.035 & 0.075 & 0.122 & 0.157 & 0.25 & 0.40\\\hline
 d_*\text{ lower bound} & 0.978 & 0.952 & 0.922 & 0.898 & 0.832 & 0.714
\end{array}
\]
To check $C_u$, round $\sqrt{\rho/c}$ up to the next multiple of $0.00001$.
In each row split the $h$ interval at any interior members of
$\{0.45,0.56,0.68\}$. As before use the chord of $\Phi_M$ in $t$
on each piece. Substitution gives quadratics in $h$ for the left
side minus the right side, each with minimum above $0.0003$ by the
same vertex test. Thus each row excludes its whole rectangle.
If $h\ge0.75$ then $\rho<0.035$, $M(t)>1$, and at $u=0.9$ the
left side is at least $0.51\rho$. But $\rho\ge w^2y/N$ by
vertical balance and Cauchy's inequality, so $0.51\rho>0.0026\tau$.
The right side is below $0.0025\tau$ by using $h\le0.868$ in the
linear term and checking $\Phi_M$ at $h=0.75,0.868$.
This proves the announced bounds.

By \eqref{eq:y61budget} and \eqref{eq:y61ang} and monotonicity of $yA(t)$,
$NV\le(31/30)(1-0.974\cdot0.816(1-0.75^2)A(0.75^2))<0.72$.
The remaining count difference is even and at most
$\sqrt{0.72}+1.184\cdot0.75+0.157<2$ by horizontal balance, so the
counts agree. All remaining $X_i$ are nonzero since $d_*>0$.
The energy bound follows from \eqref{mid:both} and $\mu_0<0.11$.
Proposition~\ref{th:trans26}(ii) now puts the two classes on
distinct stress lines. Only label $0$ can add a third direction.

\paragraph{Proof of \eqref{eq:twotangents}.}
Reflect the axes to put $z_0=(h,\sqrt y)$. Before applying Jensen
in \eqref{nine:mom}, the even part of $1.264J$ dominates the sum of
$M(v^2)$ with weights $w_iw_j(1-v^2)/2$, $v=z_i\cdot z_j$.
Use the tangent at $t$ for pairs containing $0$ and the tangent at
$u$ for the others. The odd part contributes at least
$0.796(w^2y^2-2wy\rho)$ by the triangle inequality in \eqref{nine:mom}.

For the first set of pairs let $S_0,T_0$ be the total weight and
the weighted sum of $v^2$. Write $U_0=\sum_{i\ne0}w_i X_i^2Y_i^2$
and $B=\sum_{i\ne0}w_i X_iY_i^3$, so $U_0\le \rho$ and
$|B|\le \rho\sqrt{\rho/c}$. The tangent gives
$S_0 M(t)+(T_0-tS_0)M'(t)$, where
\begin{align*}
 S_0&=w(Ny-(y-t)\sigma),\\
 T_0-tS_0&=w\big[-2wty^2+t(y-t)\rho+(1-8ty)U_0-4\sqrt{ty}(y-t)B\big].
\end{align*}
Indeed $1-v^2=(\sqrt yX_i-hY_i)^2$ for a pair $0,i$.
For $T_0$ square
$\sqrt{ty}(X_i^2-Y_i^2)+(y-t)X_iY_i$ and use
$\sum_{i\ne0}w_i X_iY_i=-w\sqrt{ty}$.

For the other pairs the tangent gives $\ell S_1-bT_1$,
where $S_1$ is the total weight and $T_1$ the weighted sum of
$1-v^2$. Put $B_4=\sum_{i\ne0}w_iY_i^4\le \rho^2/c$. Then
\begin{align*}
 S_1&=(N-w-\rho)\rho-w^2ty,\\
 T_1&=(N-w-2\rho+B_4)B_4+3(\rho-B_4)^2+4(w\sqrt{ty}+B)B\\
 &\le N\rho^2/c+3\rho^2+2w\rho\sqrt{\rho/c}.
\end{align*}
These identities follow by summing the second and fourth powers
of $X_iY_j-Y_iX_j$. Use $B^2\le(\rho-B_4)B_4$ by Cauchy's inequality
and $2\sqrt{ty}\le1$ for the bound.

To combine these estimates use $\ell<1.66$, $b<1.98$ and, for
$0\le t\le0.868^2$,
\begin{align*}
 y(y-t)M(t)+2ty^2 M'(t)+1.66ty-0.796y^2&\le0.373,\\
 (y-t)M(t)+\big((8ty-1)_+-t(y-t)\big)M'(t)+1.592y&\le2.47.
\end{align*}
For the first bound expansion gives at most
$0.08+1.356t-1.57t^2<0.373$ by grouping the last two terms
$t^{12}(-0.6356+0.6672t)\le0$ and replacing $t^{j-2}$ by $0.754^{j-2}$
in degrees $3\le j\le11$. For the second expand with $0$ and
$8ty-1$ in place of the positive part. The constant terms are
$2.4676,2.2243$, and after removing them and dividing by $t$ the
remainders are negative by replacing positive powers with positive
coefficients by their values at $0.754$ and dropping those with
negative coefficients. Finally $4\sqrt{ty}|y-t|\le1$ and
$M'(t)\le M'(0.754)<1.1$. We obtain
\[
 \frac{1.264J}N\ge wyM(t)-0.373w^2/N
 +\rho\left(\ell-\frac{b\rho}c-\frac{(\ell+3b)\rho}{31}\right)
 -\frac{w\rho}{31}\left(2.47+\ell+(1.1+2b)\sqrt{\rho/c}\right).
\]
Insert this and \eqref{eq:newhor} in \eqref{eq:y61budget} and
complete the square in $w-1$. The quadratic coefficient is at least
$119/(4\tau)$ since $N-1-0.373/N\ge119N/124$.
The linear coefficient is $2t+yM(t)+e_0$ diminished by
\[
 2\cdot0.373/N+0.0058\tau h+\rho\left(2h/(1+d_*)
 +\big(2.47+\ell+(1.1+2b)\sqrt{\rho/c}\big)/31\right)<0.55
\]
as $\rho\le0.40$, $d_*>0.714$. Since $2t+yM(t)\ge0.875$,
the loss is at most $\tau(2t+yM(t)+0.065)^2/119$.
This proves \eqref{eq:twotangents}.
\end{proof}

\section{Locating the groups for nine to twenty-nine columns}\label{mid:sec}

\begin{proposition}\label{th:middle}
If $9\le N=2a+1\le29$ and $0<\beta=2-p\le 0.73/a^2$, every
minimizer has at most three row directions.
\end{proposition}

\begin{proof}
We may exclude the mixed pair, which has two row directions.
Keep the notation of Section~\ref{mid:csec}. In the coordinates
of \eqref{nine:mom} we remove the label closest to the vertical
axis and group the others by horizontal sign.
We prove two claims by interval subdivision.
First, each class has $a$ labels and the centroids satisfy
\eqref{nine:coarse} below. Second, the weights and dispersions
then satisfy Proposition~\ref{th:trans26}(iii) for $N=9,11$ and
(i) otherwise. This gives two lines for the two classes and
at most one additional direction for the removed row.

\paragraph{An inequality for both checks.}
Divide $[0,0.73/a^2]$ into $32,16,4,2$ equal intervals for
$N=9$, $N=11$, $13\le N\le19$, $N\ge21$, respectively.
For $\beta\in[b_0,b_1]$ in this subdivision take $\nu=b_1/(2-2b_1)$
in \eqref{nine:mom}. For $t\ge0$ write $L(t)=(1-t^\nu)/\nu$,
$f(t)=tL(t)$. Put $\widehat D=D_{b_1}$ and
\[
 \mathcal D=\sum_i\widehat D(w_i),\quad
 \mathcal F=\sum_i w_iJ_i[1+\gamma_\beta(w_i-1)],\qquad
 \gamma_b=(2-b)/\lambda-b.
\]
In \eqref{mid:both} bound $\Lambda_i$ below by its tangent at one, since its logarithm is
convex. This tangent is positive since $0<\gamma_\beta<1$.
Using $h_\alpha\ge h_\nu=f$ and $D_\beta\ge\widehat D$ gives
\begin{equation}\label{nine:main}
 \begin{gathered}
 \mathcal D+\beta\mathcal F/2\le\lambda^p E-N\lambda
 \le\min(\mu_*,\beta H/2),\qquad
 k\mathcal D+\mathcal F\le H,\\
 \mu_*=\min(\mu_{b_0},b_1H/2),\qquad k=H/\mu_* .
 \end{gathered}
\end{equation}
For the second inequality divide the first by
$\min(\mu_*,\beta H/2)$ and multiply by $H$. If $b_0>0$, take the
least of $2\mu_{b_0}/b_0$ and the values in \eqref{mid:chord}
for $z=(1-j/160)/(2a\lambda)$, $j=0,\ldots,25$, as $H$.
If $b_0=0$ use \eqref{mid:chord} with $j=0$ alone.
The energy hypothesis of Proposition~\ref{th:trans26} holds since
$\mu_\beta\le\mu_0<0.15$ for $N=9,11$ and $\mu_0<0.11$ otherwise.

\paragraph{The first check.}
We begin with $|w_i-1|\le r_*=0.5$. Whenever this bound holds, the
increasing ratio $\widehat D(t)/(t-1)^2$ gives
$\mathcal D\ge cV$, $c=\widehat D(1-r_*)/r_*^2$.
Thus replace $r_*$ by $\sqrt{\mu_*/c}$ seven times, recomputing $c$
after each step. Set $\ell=1-r_*$. We have $V\le r_*^2$ and the scalar
checks below give $\ell>0.64$.

Let $\gamma=\gamma_{b_0}$ and $\delta=0.184\gamma\sqrt N(N-\ell)$.
Then $\mathcal F\ge J-\min(\gamma r_*J,\delta\sqrt V)$.
Indeed $w_i-1\ge-r_*$ gives the first bound. For the second discard
the squares in $w_i(w_i-1)$, center $J_i$ at the midpoint of
$[0,0.368(N-\ell)]$ and use Cauchy's inequality. Here
$f(t)\le-t\log t\le1/\mathrm e<0.368$ on $[0,1]$.
Thus for $A\le\mathcal D$ and $B\le J$ we must have
\begin{equation}\label{nine:test}
 kA+B-H\le\min\left\{\gamma r_* B,\
  \begin{cases}\delta\sqrt{A/c}&kA>v_*,\\
  v_*+kA&kA\le v_*,\end{cases}\right\}
 \qquad v_*=\delta^2/(4kc).
\end{equation}
The cases result from minimizing $kt-\delta\sqrt{t/c}$ over
$t\ge\max(A,0)$. Completing the square also gives
$\sqrt V\le R(B):=\delta/(2kc)+\sqrt{(H+v_*-B)/(kc)}$.

\paragraph{The two counts.}
Let $S$ be the smaller root of $d_0S(N-S)=H+v_*$, with $d_0$
from \eqref{nine:mom}. The scalar checks give $S<1.53$ and
$\sqrt N r_*+S<3$. Since $J\le H+v_*$ and $\sigma\le N/2$,
\eqref{nine:mom} gives $\sigma\le S$.
Assign signs $\epsilon_i$ to $X_i$, allowing either sign at zero.
The absolute difference between the counts is odd and at most
$\sqrt N r_*+\sum_i w_i(1-|X_i|)\le\sqrt N r_*+S<3$ by horizontal
balance and Cauchy's inequality. Thus the counts are $a,a+1$.
Write $h=\min_i|X_i|$. The following test remains effective as $h\to1$.
\begin{equation}\label{nine:normalized}
 (1-\gamma r_*)(1+h)(N-\sigma)
 \sum_{j=0}^{25}d_j\left(\frac{h^2(N-2\sigma)^2}{N(N-\sigma)}\right)^j
 \le 2.07H .
\end{equation}
Indeed the side of size $a$ has mass $m-\delta_0<m$ by
Lemma~\ref{mix:light}. Horizontal balance gives
$0<2\delta_0\le\sum_iw_i(1-|X_i|)\le\sigma/(1+h)$.
Tangents to $D_\beta$ at $w_\pm$ yield
$D\ge\mu_\beta-\delta_0[D_\beta'(w_+)-D_\beta'(w_-)]$.
The bracket is at most $4.14\mu_\beta$ by
\eqref{mid:sloperatio}. Thus $(1-\gamma r_*)J/H\le\mathcal F/H\le1-D/\mu_\beta
\le2.07\sigma/(1+h)$ by the argument of \eqref{nine:main}
with $D$ and $\mu_\beta$ retained. Use $U\ge h^2\sigma$ in
\eqref{nine:mom} and cancel $\sigma>0$.

\paragraph{Deleting one label.}
Choose label $0$ attaining $h$. Reflect the axes so that
$z_0=(h,\sqrt{1-h^2})$ and take $\epsilon_0=1$.
Number the residual negative and positive classes $1,2$ respectively.
Let $M_j$ be their masses, $\bar z_j$ their weighted centroids, and
write
\[
 \begin{gathered}
 w=w_0,\quad x=M_1-M_2,\quad n_0=N-w,\quad n_1=N-2w,\\
 Q_j=M_j(1-|\bar z_j|^2),\quad Q=Q_1+Q_2,\qquad
 \xi=\frac{x-(n_0(Q_1-Q_2)+xQ)/(2n_1)}w .
 \end{gathered}
\]
The first subdivision gives equal residual counts and the bounds
\begin{equation}\label{nine:coarse}
 Q<0.82,\qquad |\xi|<0.975,\qquad Q+1.5|\xi|<1.80 .
\end{equation}

To prove these assertions put $y=1-h^2$, $R_\perp=\sigma-wy$
and let $\ell_0$ bound the residual weights from below. With
$d_*=\max(h,\sqrt{(1-R_\perp/\ell_0)_+})$, $\Gamma=R_\perp/(1+d_*)$
and $t_+=\max(t,0)$, we have
\[
 |X_i|\ge d_*\ (i\ne0),\qquad
 |x-wh|\le D_{\rm hor}:=\sum_{i\ne0}w_i(1-|X_i|)\le\Gamma,\qquad
 Q\le2\Gamma-(w^2y+\Gamma^2)/n_0 .
\]
Indeed $Y_i^2\le R_\perp/\ell_0$ for $i\ne0$, and horizontal balance
gives the middle bound. The sum of squared distances from the
respective poles is $2D_{\rm hor}$ with weights $w_i$. Centering each
class at its centroid reduces it to $Q$, saving at least
$(w^2y+D_{\rm hor}^2)/n_0$ by Cauchy's inequality applied
separately to the two coordinates. The total ordinate is
$-w\sqrt y$ and the sum of horizontal deficits is $D_{\rm hor}$.
Use that $2u-u^2/n_0$ increases up to $n_0>\Gamma$.

Dotting $M_1\bar z_1+M_2\bar z_2=-wz_0$ with $M_1\bar z_1-M_2\bar z_2$
gives $z_0\cdot(M_2\bar z_2-M_1\bar z_1)=x+n_1\xi$.
The left side differs from $h(n_0-D_{\rm hor})-why$ by at most
$yD_{\rm hor}$ since $|Y_i|\le\sqrt y$ and replacing $\epsilon_i$ by $X_i$
in $\sum_{i\ne0} w_i\epsilon_iY_i$ gives $-wh\sqrt y$.
Using $|x-wh|\le D_{\rm hor}$ and $n_1-wy-D_{\rm hor}\ge N-3w-S>0$, we obtain
\[
 -\frac{2\Gamma}{n_1}
 \le\xi\le h+\frac{(1-h+y)\Gamma-why}{n_1}.
\]

To apply \eqref{nine:test}, first let $B_0$ be the even bound
in \eqref{nine:mom} with $U$ replaced by $h^2\sigma$.
For $B\le J$ put $b(B)=\sqrt{(R(B)^2-(w-1)^2)_+}$,
so $\sum_{i\ne0}(w_i-1)^2\le b(B)^2$.
Use $\ell_0=\max(\ell,1-b(B_0))$ and improve $B_0$ to $B$ by taking
$U\ge wyh^2+d_*^2R_\perp$ and including the ordinate contribution
$0.63(wy^{3/2}-R_\perp c_Y)_+^2$, where
$c_Y=\min(\sqrt y,\sqrt{R_\perp/\ell_0})$ bounds each remaining $|Y_i|$.

Unequal residual counts would be $a+1,a-1$ in some order. Put
$\bar x=\min(wh+\Gamma,2n_0/(N-1))$. Jensen gives
\[
 \mathcal D\ge \widehat D(w)+(a+1)\widehat D((n_0+\bar x)/(N+1))
                 +(a-1)\widehat D((n_0-\bar x)/(N-3)).
\]
Indeed the larger class by count has mass at most
$(n_0+wh+\Gamma)/2$. The Jensen bound decreases with this mass
until the class means agree at mass difference $2n_0/(N-1)$.

For equal counts use the larger of
\begin{align*}
 &(a+1)\widehat D(1-z/(N+1))+a\widehat D(1+z/(N-1)),\quad z=(1-\sigma/(1+h))_+,\\
 &\widehat D(w)+a\widehat D((n_0+t)/(N-1))+a\widehat D((n_0-t)/(N-1)),\qquad t=(wh-\Gamma)_+ .
\end{align*}
These apply Jensen before and after deletion, since the original
mass difference has modulus at most $\sigma/(1+h)$ and $|x|\ge t$.
Also add to $B$ the horizontal contribution
\[
 0.63\left[wyh+(1+j_0)\max(-\Gamma,wh-\sqrt{N-1}\,b(B))
                 -(1-j_0)\Gamma\right]_+^2,\qquad j_0=d_*(1+d_*)/2 .
\]
Indeed the positive minus negative horizontal deficit is $wh-x$
with $|x|\le\sqrt{N-1}\,b(B)$ by Cauchy's inequality. The identity
$|X_i|Y_i^2=(1-|X_i|)|X_i|(1+|X_i|)$ gives
$\sum_{i\ne0}w_iX_iY_i^2\ge(1+j_0)(wh-x)-(1-j_0)D_{\rm hor}$
since $2j_0\le |X_i|(1+|X_i|)\le2$.

\paragraph{The second check.}
Reorder the classes so that $x\ge0$. This preserves \eqref{nine:coarse}
and $x<w$ since $M_1<m$ by Lemma~\ref{mix:light}.
Let $v\ge0$ be the square root of the sum of squared residual
weight deviations from their class means. With
$c_v=(1-b_1)m\lambda^2(1-b_1m/(2\ell))/(m-\ell)^3$,
\[
 V=v^2+\frac{N(w-1)^2+x^2}{N-1},\qquad
 \mathcal D\ge W+c_vv^2,\qquad W=\widehat D(w)+a\sum_{j=1}^2\widehat D(M_j/a),
\]
by expanding the squares and using $\widehat D''\ge\widehat D''(\ell)\ge2c_v$.
Set $\ell'=\max(\ell,M_2/a-\sqrt{1-1/a}\,v)$, a lower bound on
the residual weights by centering within each class.

For $e(t)=\min_{b\in\{b_0,b_1\}}(1+\gamma_b(t-1))$, put
$e_0=e(w)$ and $e_j=e(M_j/a)$ for $j=1,2$.
Let $\widetilde{\mathcal F}$ denote $\mathcal F$ with the bracket
in each row replaced by the corresponding class factor $e_j$,
including the singleton. We use the necessary inequality
\[
 kW+kc_vv^2-Kv\sqrt Q+\widetilde{\mathcal F}\le H,\qquad
 K=0.55\gamma(M_1/a)(N-2\ell')/\sqrt{\ell'} .
\]
By \eqref{nine:main} it suffices to show that the cost of this
replacement is at most $Kv\sqrt Q$.

In class $j$ write $b_i'=w_i-M_j/a$. Since the deviations sum to
zero, the change from individual weights to their mean in the
bracket, before multiplying by $\gamma_\beta$, is governed by
\[
 \sum_i b_i'w_iJ_i=\sum_i(b_i')^2J_i+
 (M_j/a^2)\sum_{i<r}(b_i'-b_r')(J_i-J_r).
\]
Here the sums are over the class. The mutual terms in the last sum
are $-(M_j/a^2)(b_i'-b_r')^2 f(t_{ir})$ after scaling, absorbed
by the squares since $M_j/a^2<m/a^2\le \ell/2$
and $(b_i'-b_r')^2\le 2[(b_i')^2+(b_r')^2]$.
Each other unweighted difference costs at most $0.55|z_i-z_r|$.
In fact the angular derivative has magnitude
$\sqrt{t(1-t)}|f'(t)|\le0.5$ by $f'\ge-1$ and
\[
 \sqrt t f'(t)\le\sqrt t((1+\nu)\log(1/t)-1)
 \le2(1+\nu)\exp(-1-1/(2+2\nu))<0.48 .
\]
For chords up to $0.8$ the arc is at most $1.04$ times the chord
by the increasing ratio $\arcsin u/u$, and otherwise use $f\le 0.368$.
The remaining weights sum to at most $N-2\ell'$ for each pair.
Now $\sum_{i<r}(b_i'-b_r')^2=a\sum_i(b_i')^2$ and
$\sum_{i<r}|z_i-z_r|^2\le aQ_j/\ell'$ by centering.
Cauchy's inequality within and then across classes proves the claim.

\paragraph{Pairs containing the singleton.}
We bound the three parts of $\widetilde{\mathcal F}$, counting both
orders. In class $j$ draw $z_i$ with probability $w_i/M_j$. Write
$\zeta_j=z_i-\bar z_j$, $s_j=\mathbb E|\zeta_j|^2=Q_j/M_j$
and $\pi_j=\ell'/M_j$. The mean of $t=t_{0i}$ is
\[
 \tau_j=\tfrac12(1+z_0\cdot\bar z_j)
 =\tfrac12-\frac{w^2\pm[n_0x-(n_0(Q_1-Q_2)+xQ)/2]}{4wM_j}
\]
by the centroid identity, using plus for $j=1$.
The contribution is $w\sum_{j=1}^2(e_0+e_j)M_j\mathbb E f(t_{0i})$,
with each expectation taken in class $j$. If $\tau_j=0$ the
expectation vanishes. Otherwise use the larger bound
\begin{align*}
 \mathbb E f(t)&\ge \tau_jL(\min(1,\tau_j/\pi_j)),\\
 \mathbb E f(t)&\ge f(\tau_j)-
 \frac{(1+\nu)s_j}{4\tau_j}\left(\frac12+\frac{u_j}6+\frac{u_j^2}3\right),
 \quad u_j=\min\left(1,\frac{\sqrt{Q_j(1/\ell'-1/M_j)}}{2\tau_j}\right).
\end{align*}
For the first, every atom has probability at least $\pi_j$, so
$t\le\tau_j/\pi_j$. For the second, centering and Cauchy's
inequality on the other atoms give
$|\zeta_j|^2\le s_j(1/\pi_j-1)$.
Thus $t/\tau_j\ge1-u_j$ and $\operatorname{Var}(t)\le s_j/4$
since $t-\tau_j=z_0\cdot\zeta_j/2$.
As $-f''(t)=(1+\nu)t^{\nu-1}\le(1+\nu)/t$, Taylor's remainder
at $\tau_j$ is bounded in magnitude by
\[
 \frac{(1+\nu)(t-\tau_j)^2}{\tau_j}
 \int_0^1\frac{1-r}{1-ru_j}\,dr .
\]
This holds at zero by continuity. The geometric series and termwise
integration give coefficients $1/((n+1)(n+2))$ at $u_j^n$,
$n\ge0$, whose sum is one.
Replacing all powers of degree at least two by $u_j^2$ and
averaging proves the bound.

\paragraph{Pairs in one class.}
Set $\kappa_j=1/(\pi_j(1-\pi_j))-3$. We need
$\mathbb E|\zeta_j|^4\le\kappa_js_j^2$.
For a centered scalar of unit variance on these atoms, maximizing
the fourth moment on the compact constraint set gives the multiplier
equation $u^3-c'u=c''$ at every scalar value $u$. Multiplying by
$u$ and averaging shows that $c'$ is this fourth moment.
For two values the moment is $1/(t(1-t))-3$ with smaller mass
$t\ge\pi_j$. For three, the roots sum to zero, so $c'$ is half
the sum of their squares, at most $1/(2\pi_j)\le\kappa_j$
as $\pi_j\le1/a\le1/4$. Apply the scalar result to each coordinate
and Cauchy's inequality to the product of their squares.

The contribution within class $j$ is at least
\[
 \frac{e_jQ_j}2\left(M_j-c_j(\kappa_j+3)Q_j/4\right),
 \qquad c_j=0.512+0.31Q_j/(2\ell').
\]
Indeed for two independent draws, $u=1-t_{ir}=|z_i-z_r|^2/4
\le Q_j/(2\ell')<0.7$ by centering. Expansion and independence give
$\mathbb E u=s_j/2$ and $16\mathbb E u^2\le(2\kappa_j+6)s_j^2$
using $(v_1\cdot v_2)^2\le |v_1|^2|v_2|^2$ for the two centered draws.
The series of $(u-f(1-u))/u^2$ has nonnegative coefficients by the
binomial theorem. Its endpoint values at $0,0.7$ are at most
$0.512,0.72$ respectively by $\nu<0.024$. Use the chord
to get $f(1-u)\ge u-c_ju^2$, and multiply the expectation by $e_jM_j^2$.

\paragraph{Pairs in opposite classes.}
For independent draws put $\zeta=(\zeta_1+\zeta_2)/2$,
$z_*=(\bar z_1+\bar z_2)/2$ and
\begin{align*}
 t&=|z_*+\zeta|^2,\quad T_0=|z_*|^2=\frac{w^2-x^2+x(Q_1-Q_2)}{4M_1M_2},
 \qquad A_0=\mathbb E|\zeta|^2=(s_1+s_2)/4,\\
 B_4&=(\kappa_1s_1^2+\kappa_2s_2^2+6s_1s_2)/16,\qquad
 B_3=\tfrac18\sum_{j=1}^2\sqrt{(\kappa_j-1)s_j^3}.
\end{align*}
The expression for $T_0$ follows by squaring the centroid identity.
As above, $\mathbb E|\zeta|^4\le B_4$. Also
$|\mathbb E(\zeta|\zeta|^2)|\le B_3$ by independence and Cauchy's
inequality on $\mathbb E[\zeta_j(|\zeta_j|^2-s_j)]$.
When $A_0>0$ set $b_4=B_4/A_0$, $b_3=\min(B_3/A_0,\sqrt{b_4})$,
using Cauchy's inequality, and set both to zero otherwise.
In particular $b_4\le\max(3,\kappa_1,\kappa_2)A_0$.

The contribution is $(e_1+e_2)M_1M_2\,\mathbb E f(t)$.
Use the larger of
\begin{align*}
 \mathbb E f(t)&\ge (T_0+A_0)L\left(T_0+
  \frac{(b_4+4\sqrt{T_0}b_3+5T_0)A_0}{T_0+A_0}\right),\\
 \mathbb E f(t)&\ge f(T_0)+A_0\big[(1+\nu)(1+2\nu)L(\rho)-3-2\nu\big],
 \qquad \rho=T_0+\tfrac23\sqrt{T_0}b_3+b_4/6 .
\end{align*}
The first is Jensen for the decreasing convex function $L$ with
weights proportional to $t$, interpreted as zero if $\mathbb Et=0$.
Indeed $\mathbb Et=T_0+A_0$ and expanding gives
$\mathbb Et^2\le T_0^2+(6T_0+4\sqrt{T_0}b_3+b_4)A_0$.
For the second, half the least Hessian eigenvalue of $u\mapsto f(|u|^2)$
is $f'(t)+2tf''(t)=(1+\nu)(1+2\nu)L(t)-3-2\nu$ at $t=|u|^2$,
with its continuous value at zero. Average the integral Taylor
remainder from $z_*$ to $z_*+\zeta$ with density
$2(1-r)|\zeta|^2/A_0$ relative to the draws and $dr$ on $[0,1]$.
The resulting mean of $|z_*+r\zeta|^2$ is at most $\rho$, since
the first two moments of $r$ are $1/3,1/6$. Jensen gives the bound
since $\mathbb E\zeta=0$, with equality when $A_0=0$.

\paragraph{Finite verification.}
The source contains \texttt{middle.cpp}. The counts below
include all parent boxes.
\[
\begin{array}{c|rr}
 N&\text{first check}&\text{second check}\\ \hline
 9&448\,972&15\,063\,498\\
 11&31\,392&2\,071\,646\\
 13\text{ through }29&25\,768&2\,395\,742
\end{array}
\]
For each exponent interval the initialization checks the scalar
bounds above, including $\ell>0.64$, $S<1.53$ and $\sqrt{\mu_*/c_v}<0.5$.
In \eqref{nine:main} one may choose upper enclosures for $H$ and
then $\mu_*$, forming $k$ from those same two numbers. The initial
value $10^8$ in the first interval is immaterial since the $j=0$
secant is smaller by substitution. The iteration rounds $r_*$ up.

First subdivide $(h,R_\perp,w)$ in $[0,1]\times[0,S]\times[\ell,2-\ell]$.
Use $\sigma=wy+R_\perp\le\min(S,Ny)$ and
\eqref{nine:normalized} when the lower endpoint of $h$ exceeds $0.9$.
Apply \eqref{nine:test} with $\widehat D(w),B_0$ and then with
the unequal and equal count bounds. To accept a box it suffices
to rule out unequal counts and either rule out equal counts too
or verify the first claim. In computing the even part of
\eqref{nine:mom} use a lower bound on $\sigma(N-\sigma)$ for the
constant term and an upper bound for the denominator of $T/(\sigma(N-\sigma))$ in
the remaining terms, which all have positive coefficients.

Next subdivide $(x,w,Q,(Q_1-Q_2)/Q)$ with $0\le x\le2-\ell$,
$\ell\le w\le2-\ell$, $0\le Q\le 0.82$ and ratio in $[-1,1]$, arbitrary
at zero. Enforce \eqref{nine:coarse} and
$(1-2\tau_j)^2+s_j\le1$ since $|z_0\cdot\bar z_j|\le|\bar z_j|$.
It suffices to exclude those $v$ with $W+c_vv^2\le\mu_*$ that could
violate Proposition~\ref{th:trans26}. For $N=11$ the code imposes
the stronger targets $NV\le0.25$ and $w\ge0.87$, and for $N\ge13$
it also requires $w\ge0.88$. If all targets except that on $NV$
hold, the displayed formula for $V$ gives a lower bound on $v$
for a violation. On each remaining interval for $v$ the code takes
a common lower bound for $\ell'$ and minimizes $kc_vv^2-Kv\sqrt Q$
as a quadratic using an upper bound for $K$.
The class factors are increasing in the corresponding mean weights.
Their lower endpoints suffice throughout, since the within-class
brackets are nonnegative by $Q_j/(2\ell')<0.7$ and $\pi_j\le1/4$.
The cuts in $v$ are $0,0.03,0.05,0.07,0.10,0.15,0.20,0.5$.
An unresolved box is bisected on a longest side after scaling
by $(1,1,3)$ and $(1,3,1,0.45\sup Q)$, respectively.

Compile as C++20 with IEEE binary64 round-to-nearest, assertions
enabled and contraction disabled. For example, with GCC use
\begin{center}
\verb|g++ -std=c++20 -O3 -ffp-contract=off -fno-math-errno middle.cpp|
\end{center}
and run the resulting executable. The code rounds interval operations
outwards by one adjacent number (using $10^{-290}$ at zero).
In \texttt{wt} the subtraction of one from a lower endpoint in
$[1/2,2]$ is exact in binary, since below one the difference
is a multiple of $2^{-53}$ of magnitude at most $1/2$, and
above one it is a multiple of $2^{-52}$ of magnitude at most one.
The test that discards a lower weight
bound strictly above the rounded upper class mean is safe since the
next larger binary number already exceeds the exact quotient.
The code bounds $\widehat D$ below at the point nearest one and $f$ at
the less costly endpoint. The arguments of $L$ in the pair bounds may be capped at
one since the squared radii being averaged are at most one.
To bound $L$ below increase its argument to at least the binary
constant for $10^{-14}$ and truncate the alternating exponential
series after degree four. All branches terminate successfully.

The scalar routines use the following error bounds.
After power-of-two reduction to $1\le x<2$, the odd series for
$2\operatorname{arctanh}((x-1)/(x+1))$ through degree $27$
has tail at most $2(1/3)^{29}/(29(1-1/9))$. The Horner evaluation
has fewer than $150$ rounding factors per expanded term, counting
the errors in the repeated argument each time it occurs.
By positivity, with unit roundoff $\varepsilon=2^{-53}$ the
rounding error is below $((1+\varepsilon)^{150}-1)\log2$.
Restoring at most $60$ multiples of $\log 2$ with the indicated
rounded constant is covered by the total allowance $2\cdot10^{-13}$.
For $\exp x$, $|x|<0.2$, the degree-$12$ tail is at most
$e^{0.2}(0.2)^{13}/13!$ and the Horner error is at most
$e^{0.2}((1+\varepsilon)^{36}-1)$, together below $5\cdot10^{-15}$.
For $|x|<10^{-20}$ each Horner step returns one directly.
\end{proof}

\section{Five and seven vectors}

\begin{lemma}\label{sm:main}
Suppose either $N=5$ and $29/16<p<2$, or $N=7$ and
$0<2-p\le 0.73/9$. Every minimizing list has at most three
stress directions.
\end{lemma}

\begin{proof}[Proof assuming the exclusions below]
Suppose a minimizer has at least four stress directions. In
particular it is outside the mixed orbit, whose two simplex
relations give only two row directions. For $N=5$ and exactly
four directions, the repeated pair reduces the problem to a
plane. With a perpendicular pair of stress directions we eliminate
one variable and obtain a function with strictly concave derivative.
In the other case we vary the coefficients of a cubic. Both
arguments contradict minimality.

For $N=5$ with five distinct directions and for $N=7$ with
at least four, the angles and the exponent determine a system
of linear inequalities for the weights. We show by interval
subdivision that these inequalities, the second variation and
the energy bound cannot all hold. These cases exhaust the possibilities.
\end{proof}

\subsection{The equations and the weight bounds}
Here $q=p/(p-1)$, $s=q-2=\beta/(1-\beta)$, $\beta=2-p$, and $g=s/q$.
Use the weights $\omega_i=\rho_i^q$ of Section~\ref{str:sec}.
With $d_{ij}=\vartheta_j-\vartheta_i$, $\kappa_{ij}=\cos d_{ij}$,
equations \eqref{eq:rig-k} become
\begin{equation}\label{sm:eq}
 \sum_{j\ne i}\omega_j|\kappa_{ij}|^q=\omega_i^{-g},\qquad
 \sum_j \omega_jT(d_{ij})=0,\qquad T(u)=\sin u\cos u\,|\cos u|^s .
\end{equation}
With at least three directions all nonzero cyclic gaps modulo
$\pi$ are acute, by the extreme-angle argument of Lemma~\ref{str:three}.

For $E=\mathcal E_p(X)=\sum_i\rho_i^2$ and $P$ the projection onto
$\ker G$, we need the bounds
\begin{equation}\label{sm:wt}
\begin{array}{c|c|c|c}
 N&\rho_i^2&\omega_i&\sum_i\omega_i\\\hline
 5&(1/4,13/12]&(0.21,1.1)&(3.15,3.78)\\
 7&(1/6,1)&(0.15,1)&(2.68,3.06).
\end{array}
\end{equation}
Indeed $(GP)_{ii}=0$ gives $\rho_i^2\ge P_{ii}/(1-P_{ii})$ by
Cauchy's inequality and $|G_{ij}|^p\ge G_{ij}^2$. Here $\sum_{j\ne i}P_{ij}^2=P_{ii}(1-P_{ii})$.
For seven vectors $1/7<P_{ii}<3/7$ by the weight bounds following \eqref{mid:derivs}.
Jensen applied to $t/(1-t)$ on the other six entries gives $\rho_i^2\le S_p-6(2-3/7)/(4+3/7)<1$.

For five vectors suppose the least $P_{ii}$ were at most $1/5$.
Write $H(x)=(x/(1-x))^{p-1}$. In Lemma~\ref{mix:young} use
multipliers $H(x)/x$ with $x=1/5$ on the least entry and $x=9/20$
on the rest. They are ordered since $(H(x)/x)'$ has the sign of
$x-\beta$ and $1/5>\beta$. On the range
$P_{ii}>2/15>g$ of Lemma~\ref{mix:cut} both functions $f_u$ there
are convex, with tangents at their respective $x$ equal to those
of $H$. Since $H''(x)$ has the sign of $2x-\beta$, we have
$H'(1/5)<H'(9/20)$. The tangent sum differs from the sum of
the contact values by
$(H'(1/5)-H'(9/20))(\min_i P_{ii}-1/5)\ge0$. Thus
\[
 E\ge H(1/5)+4H(9/20)>2+6\cdot2^{-p}=S_p .
\]
In fact the last difference equals $1/44$ at $\beta=0$, and its
derivative with respect to $\beta$ is
$(\log 2)(z^2-3z)/2+(36/11)\log(11/9)(11/9)^\beta>-0.09$
for $z=2^\beta\le1.14$. As $0.09(3/16)<1/44$, this proves the
strict comparison, so all five $P_{ii}>1/5$.
Deleting a column leaves four dependent vectors. Applying
\eqref{simp:trace} with $m=1$, $r=4$ and $p>p_2$ gives
$2\rho_i^2\le S_p-4\cdot3^{1-p}\le13/6$.
Indeed the middle expression decreases with $\beta$, since
$6(\log2)2^{-p}<4(\log3)3^{1-p}$.
Finally the trace bound $E\ge 2N/(N-2)$ and Jensen give
\[
 N(2/(N-2))^{q/2}\le\sum_i \omega_i
 \le S_p\max_i(\rho_i^2)^{s/2}.
\]
Substituting $s\le3/13$ or $s<0.089$, respectively, proves
\eqref{sm:wt}.

\subsection{Four stress directions for five vectors. A perpendicular pair}

Place the perpendicular directions on the axes. By \eqref{sm:eq}
the other two have angles $\vartheta,-\phi$, with
$\vartheta,\phi\in(0,\pi/2)$, since their angular contributions
at the first axis must cancel. For either off-axis label at angle
$\theta$ the ratio of the absolute contributions at the second
and first axes is $|\tan\theta|^s$. Thus
$\tan^s\vartheta=\tan^s\phi$ and $\vartheta=\phi$.
The two reflected groups therefore have equal total weight, and the
radial sums including the self terms give equal values of
$\rho^q+\rho^{-s}$. By Lemma~\ref{str:rows} lengths agree within
each group. A shorter length would have larger multiplicity and
therefore $\rho^{2q-2}\ge s/q$, from which threshold the displayed
function strictly increases. Thus both lengths and multiplicities agree.

The repeated pair must therefore be axial. Sign its columns
so the two stress rows agree. The stress formula gives a negative
inner product for the pair and identical products with every other
column. The sum of the pair is nonzero by the off-axis products.
Its direction $e_1$, the direction $e_2$ of the difference, and the
other axial column $e_3$ form an orthonormal basis. By reflection,
the two off-axis columns have equal absolute products with $e_1$
and with $e_3$. Choose signs so that their $e_1$ components are
positive. Their $e_3$ components then have opposite signs by the
stress formula. Hence the two pairs are
\[
 \sqrt{z/2}\,e_1\pm\sqrt{1-z/2}\,e_2,\qquad
 \sqrt{(1+x)/2}\,e_1\pm\sqrt{(1-x)/2}\,e_3
\]
with $0<z<1$, $|x|<1$ since the off-axis products with both
axes are nonzero. These parameters can be varied independently.
For $c=(1+x)/2$ and $r=1-c$, the ordered energy is
\[
 E_\perp(z,x)=2(1-z)^p+8(zc/2)^{p/2}+4r^{p/2}+2|x|^p .
\]
For $\beta\le b=0.13182$ we show that every interior local
minimum with $x>0$, $z<1/2$ costs more than the lift at
$y=1/6-0.159\beta-0.300\beta^2$. The key is that eliminating $z$
leaves a function with strictly concave derivative, so a single
test point suffices. A comparison at $\beta=b$ will then exclude
the remaining range.

\paragraph{Reduction to one variable.}
At an interior minimum the two derivatives give
\[
 c=(1-z)^{1-g}(z/2)^g,\qquad
 2\operatorname{sgn}(x)|x|^{1-\beta}
       +z(zc/2)^{-\beta/2}=r^{-\beta/2},\qquad g=\beta/p.
\]
We must have $z>g$, since $\partial_z E_\perp$ has the sign of the difference between $c$ and
the first right side, which peaks at $g$. A solution on the
increasing branch would be a maximum in $z$, and at the peak
the derivative would be positive on both sides.
In fact $0.1<x<0.5$ and $z<0.5$. For $x\le-1/3$ the energy at $p=2$
is at least four, exceeding $S_p$, since its minimum in $z$ is $10/3+3(x-1/3)^2/2$. For
$-1/3<x\le0$ the first equation gives $z<3/4$ by substitution
at $3/4$, and the second left side is at most
$(3/4)^{29/32}6^{3/32}<1$. For $x>0$ the same argument at $1/2$
gives $z<1/2$. Also $c\le(1-g)^{1-g}(g/2)^g<1-g$, hence
$x<1-g$. On this interval $2x^{1-\beta}r^{\beta/2}$ increases
through one at $1/2$. The second equation now excludes $x\ge1/2$
and $x\le0.1$, since $2(0.1)^{13/16}+0.5(1/8)^{-3/32}<1$.

It suffices to work with $0<\beta\le b$ and to check $E_\perp\ge S_p$
on $[0,0.5]^2$ at $b$. Indeed for $\beta>b$ at the fixed putative
minimum $z>g>0.07$. As the exponent parameter increases from $b$
to $\beta$, the derivative of $E_\perp/2$ is bounded below by
\[
 f_b(0.93)+4 f_b(\sqrt{0.07}/2)+2 f_b(1/\sqrt2)+f_b(0.1)
 >0.63>3(\log 2)2^{-29/16},
 \qquad f_b(t)=-t^{2-b}\log t ,
\]
by taking endpoint minima of $f_b$, which first increases and
then decreases. The four ranges are $[0.5,0.93]$,
$[\sqrt{0.07}/2,\sqrt{3/16}]$, $[0.5,1/\sqrt2]$, and $[0.1,0.5]$. The last bound dominates the derivative of
$S_p/2$. At $\beta=b$, $z=0$ gives $E_\perp\ge S_p$ by applying Lemma~\ref{simp:projection}
to a unit relation among the remaining three vectors, as in
\eqref{simp:trace}. For $z>0$,
$\partial_x E_\perp$ is negative at $x=0$ and positive at $x=0.5$, while $\partial_z E_\perp>0$
at $z=0.5$. Thus only interior minima need to be tested.
The lift comparison will suffice even here, since substitution gives
$A_{2-b}(y)-S_{2-b}>4\cdot10^{-7}$ at $\beta=b$.

Use the first equation on $g<z<0.5$ to express $z$ in terms of $c$.
On the interval where $0<x=2c-1<1$, put $F_\perp(c)=E_\perp/2$. Then
\[
 F_\perp=(1-z)^{1-\beta}(1+z)+2r^{p/2}+x^p,\qquad
 F_\perp'/p=D_\perp-r^{-\beta/2}+2x^{1-\beta},\qquad
 D_\perp=z(1-z)^{1-\beta}/c .
\]
Writing $v=z-g$, we have $dz/dc=-z(1-z)/(cv)$ and
\[
 D_\perp'=-\frac{(1-\beta)D_\perp}{c}(v^{-1}-1),\qquad
 D_\perp''=-\frac{(1-\beta)D_\perp}{c^2 v^3}
       \big[\beta v(1-v)^2+g(1-2z+g)\big]<0 .
\]
Since the other two terms in $F_\perp'/p$ also have negative second
derivatives, $F_\perp'''<0$. At $t=\beta/b$ test the point $c_0$ corresponding
to $z=1/3-\beta(0.8+0.05t)$. Here $g<z<0.5$ and $0.5<c_0<1$ since
$z>0.22$ and $c_0\ge(2/3)(0.11)^{0.071}>0.5$. We verify below that
at this point
\[
 \mathfrak g=F_\perp'>0,\qquad \mathfrak h=M F_\perp''>0,\qquad
 \mathfrak j=2\mathfrak h(F_\perp-A_p(y)/2)-M \mathfrak g^2>0,\qquad M=c^2rv .
\]
Every local minimum lies to the left of $c_0$, since the strictly
concave function $F_\perp'$ is positive at $c_0$ and can only cross
downwards to its right. To the left,
$F_\perp''\ge F_\perp''(c_0)$, so completing the square gives
$F_\perp\ge F_\perp(c_0)-\mathfrak g^2/(2F_\perp''(c_0))>A_p(y)/2$ as required.

\paragraph{Three Taylor bounds.}
Here are details for verifying the signs on the single interval
$0\le t\le1$. Keep degree twelve in $t$ and bound the remainder
by $\epsilon t^{13}$. In the formulas below take $z$ at the test point.
Use $g=\sum_{j=1}^{12}(\beta/2)^j$ with error coefficient
$(b/2)^{13}/(1-b/2)$. For compactness set
\begin{gather*}
 \ell_z=g(\log(z/2)-\log(1-z)),\qquad c=(1-z)\exp(\ell_z),\\
 (U,V,W,U_y,V_y)=((1-z)^{-\beta},x^{-\beta},r^{-\beta/2},
                    (1-2y)^{-\beta},y^{-\beta/2}).
\end{gather*}
Compute the powers by exponentiating their logarithms. Substitution
gives the following expressions for the Taylor calculation
\begin{align*}
 \mathfrak g&=p\big[z\exp(-\beta\log(1-z)-\ell_z)-W+2xV\big],\\
 \mathfrak h&=p\big[(4(1-\beta)c^2rV-\tfrac\beta2 c^2W)v
             -z(1-z)U(1-\beta)r(1-v)\big],\\
 F_\perp-A_p(y)/2&=(1-z^2)U+2rW+x^2V
          -2(1-2y)^2U_y-4y^2V_y^2-4yV_y.
\end{align*}
At $t=0$ we have $z=x=r=1/3$ and $y=1/6$.
The constant terms of $\mathfrak g$ and $F_\perp-A_p(y)/2$ and the linear term
of the latter vanish by substitution, using
$\log 6=\log2+\log3$. For the degree-twelve
polynomial $\mathcal P$ in each row the bounds are
\[
\begin{array}{c|r|r|r}
 & j & \epsilon\ \text{at most}&
 \text{least Bernstein coefficient of }\mathcal P/t^j\ \text{exceeds}\\\hline
 \mathfrak g&1&0.00002&0.0052\\
 \mathfrak h&0&0.00001&0.077\\
 \mathfrak j&2&0.000004&0.0000069
\end{array}
\]
Indeed for $\mathcal P/t^j=\sum_i a_it^i$ the coefficients are
$\sum_{i=0}^k a_i\binom{k}{i}/\binom{12-j}{i}$, $0\le k\le12-j$,
by expanding $t^i(t+(1-t))^{12-j-i}$. They bound the polynomial
from below by their minimum. In each row that minimum exceeds $\epsilon$,
so the stated strict signs follow for $0<t\le1$.

For reproducibility, here are the arithmetic rules for the table.
Write $\|Q\|$ for the sum of the absolute coefficients of a polynomial.
In products expand squares as repeated factors and multiply
from left to right within each set of parentheses. For factors
$(Q,d),(T,f)$ add the errors for addition, and for
multiplication use $d\|T\|+f\|Q\|+df$ plus the norm of the
discarded terms of $QT$. For a logarithm or exponential of $(Q,d)$
obtain the Taylor polynomial $\mathcal P$ by using the corresponding value at $Q(0)$ and
matching degrees zero through eleven in $Q\mathcal P'=Q'$ or $\mathcal P'=Q'\mathcal P$.
The respective error bounds are
\[
 \frac{d+\|Q\mathcal P'-Q'\|/13}{Q(0)-\|Q-Q(0)\|-d},
 \qquad
 \frac{d+\|\mathcal P'-Q'\mathcal P\|/13}{1-\|Q\|-d}.
\]
These follow by integrating the derivative residual, with integrating
factor $\exp(-Q)$ in the second case, and applying the mean value
theorem to the input error. Indeed
$|Q(t)-Q(v)|\le\|Q\|$ for $0\le v\le t\le1$, and
$e^u\le1/(1-u)$ for $0\le u<1$. All denominators are positive. Only
$\log 2$ and $\log 3$ are needed for the coefficients, and the bounds
in Section~\ref{lift:sec} suffice.

\subsection{Four stress directions for five vectors. No perpendicular pair}

Suppose no two stress directions are perpendicular. We first
reduce to four weighted lines in a plane. Three of the weights
are equal, so we can describe the corresponding lines by the
roots of a cubic. We will vary its coefficients along a curve
on which the energy is strictly concave.

Sign the repeated pair as before. Its inner product is $-u$,
where $u=\rho_i^{2q-2}\ge\beta/p$ for either repeated label $i$
by Lemma~\ref{str:rows}. No two columns are dependent, since then
the other three stress rows would be parallel. Thus $u<1$.
The remaining three columns span the plane normal to the
difference of the pair, by equality of their products with the pair.
Write the pair as
\[
 \sqrt{(1-u)/2}\,v\pm\sqrt{(1+u)/2}\,n
\]
with $v$ a unit vector in the plane and $n$ a unit normal.
The line of $v$ differs from all three others, since a dependence
of the pair with a third column would force the last two stress
rows to be parallel. All six planar products are nonzero by the
stress formula. We may vary the four planar lines independently.

Put $\tau=p/2$ and $h=2((1-u)/2)^\tau$. Then $h<1$ since
$\log h\le(\beta\log 2-pu)/2<0$.
Identify the plane with $\mathbb C$, take $v=1$, and denote the
squares of the three other unit complex numbers by $z_1,z_2,z_3$.
Write
\[
 w=z_1+z_2+z_3,\quad \zeta=z_1z_2z_3,\quad
 r_j=(1+\Re z_j)/2,\quad
 r_{jk}=(1+\Re(z_j\overline z_k))/2 .
\]
The unordered energy is
\[
 u^p+hE_v+E_3,\qquad E_v=\sum_j r_j^\tau,\qquad
 E_3=\sum_{j<k}r_{jk}^\tau .
\]
We need two simple bounds, $|w|<1$ and $x:=\Re w<0.1$.

If $|w|\ge1$, using $b^\tau>b$ for $0<b<1$ gives
\[
 u^p+hE_v+E_3>u^p+h(3-|w|)/2+(3+|w|^2)/4
 \ge u^p+h+1\ge S_p/2 .
\]
Indeed the quadratic increases beyond one. Also $u^p+h$ has only
one interior local minimum, at $1/2$. Its derivative has the sign
of $2u^{p-1}((1-u)/2)^{1-\tau}-1$, whose positive term first
increases and then decreases, crossing one upwards at $1/2$.
Both endpoint values exceed $3\cdot2^{-p}$. This proves $|w|<1$.
Next choose $j$ with $\Re(z_j\bar w)\ge0$ by summing over $j$.
Turning $v$ perpendicular to line $j$ makes one squared product
zero and the other two sum to $(3-\Re(z_j\bar w))/2$.
By optimality and concavity,
\[
 (3+x)/2\le E_v\le 2(3/4)^\tau<1.55 ,
\]
as required.

\paragraph{The concave variation.}
We claim that, after reflection if needed, $\Im\zeta>0$ and
the real numbers $\mu,\nu$ determined by $w=-\mu-\nu\zeta$ satisfy
\[
 \nu\ge0,\qquad |\mu|<1-\nu .
\]
We use the claim before proving it. Every pair $(w,\zeta)$ with
$|w|<1$ and $|\zeta|=1$ gives an admissible triple, namely the roots of
$Z^3-wZ^2+\zeta\bar w Z-\zeta$. Indeed, setting $\zeta=e^{\mathrm i\psi}$
and $Z=e^{\mathrm i\theta}$ reduces this equation to
\[
 \sin((3\theta-\psi)/2)=\Im\big(w e^{\mathrm i(\theta-\psi)/2}\big).
\]
At four successive extrema of the sine the difference alternates in
sign since $|w|<1$. The three intervening intervals together span
$2\pi$, giving three distinct roots on the circle. Thus we may
keep $\mu,\nu$ fixed and vary $\xi=\Re\zeta$.

To see why this works, for $t>0$ form the two products
\[
 \Pi(t)=\prod_j(t+r_j),\qquad
 \Upsilon(t)=\prod_{j<k}(t+r_{jk}) .
\]
By the substitution $t=br$, for $b>0$ we have
\[
 b^\tau=c_\tau\int_0^\infty t^{\tau-1}\log(1+b/t)\,dt ,
\]
where $c_\tau$ is the reciprocal of the integral at $b=1$,
finite since $0<\tau<1$. Hence it suffices to show that
$\log\Pi(t)$ and $\log\Upsilon(t)$ are concave in $\xi$,
with strictness for one on an interval of $t$.

Writing $\chi=|w|^2$ and using $4r_{jk}=|w-z_l|^2$
for the remaining index $l$, expansion gives
\begin{align*}
 \Pi(t)&=t^3+\tfrac{3+x}2t^2
 +\tfrac{9+8x+\chi+2\Re(\zeta\bar w)}{16}t
 +\tfrac{1+2x+\chi+\Re(\zeta(1+\bar w)^2)}{32},\\
 \Upsilon(t)&=t^3+\tfrac{3+\chi}4t^2
 +\tfrac{3-\chi+2\Re(\zeta\bar w^3)}{16}t+\tfrac{(1-\chi)^2}{64}.
\end{align*}
For the linear terms use $\sum_j z_j^2=w^2-2\zeta\bar w$.
For the constants use $\prod_j(1+z_j)=1+w+\zeta(1+\bar w)$
and $\prod_{j<k}(z_j+z_k)=\zeta(\chi-1)$.

Now $\Pi(t)$ is affine in $\xi$ with constant term in $t$
equal to $(1+\xi)(1-\mu-\nu)^2/32$. Thus its logarithm
is concave, strictly so for small $t$. Substitution of
$\chi=\mu^2+\nu^2+2\mu\nu\xi$ and
\[
 \Re(\zeta\bar w^3)=-\mu^3\xi-3\mu^2\nu-3\mu\nu^2\xi-\nu^3(2\xi^2-1)
\]
gives the discriminant in $\xi$ of the quadratic $64\Upsilon(t)$ as
\[
 64t(\nu^2+\nu+4\nu t-\mu^2)^2
 \big[(\mu^2+4\nu)t+\nu((1-\nu)^2-\mu^2)\big]\ge0 .
\]
Thus $\log\Upsilon(t)$ is concave too, by factoring into
real linear factors and taking absolute values. This includes
the cases of degree at most one. The energy is strictly concave,
contradicting minimality.

\paragraph{Proof of the claim.}
After reflection and reordering, the three ordinary angles
relative to $v$ are $\gamma,\delta,-\eta$ with
$0<\gamma<\delta<\pi/2$ and $0<\eta<\pi/2$. Indeed stationarity
at $v$ requires both signs and gives
\[
 \varphi(\eta)=\varphi(\gamma)+\varphi(\delta),\qquad
 \varphi(\theta)=\sin\theta\cos^{1-\beta}\theta .
\]
Since $\chi-1=8\cos(\delta-\gamma)\cos(\gamma+\eta)
\cos(\delta+\eta)<0$, we have $\gamma+\eta<\pi/2<\delta+\eta$.
Thus $\gamma<\eta$ by comparing $\varphi(\gamma)$ and
$\varphi(\eta)$ as products of $\sin(2\theta)/2$ and $\cos^{-\beta}\theta$.

We also have $\eta<\delta$. Otherwise $\eta>\delta$ and
$\varphi(\eta)>\varphi(\delta)$ places $\delta$ before the
unique maximum, at $\tan^2\theta=1/(1-\beta)$. Hence
$\sin(2\gamma)\le2\varphi(\gamma)<\varphi(\eta)\le2^{\beta-1}$,
so $\cos(2\gamma)>0.8$ since $\gamma<\pi/4$.
Writing $\varphi(\theta)=(\sin(2\theta)/2)^{1-\beta}\sin^\beta\theta$
and using $1-b^{-s}\le s(b-1)$ for $b\ge1$ gives
\begin{align*}
 -2\cos(\eta+\delta)\sin(\eta-\delta)
 &=\sin(2\delta)-\sin(2\eta)\\
 &<\sin(2\delta)\big[1-(\sin\delta/\sin\eta)^s\big]
 \le 2s\sin(\eta-\delta).
\end{align*}
Here $\sin\eta-\sin\delta\le\sin(\eta-\delta)$.
It follows that $x=\cos(2\gamma)+2\cos(\eta+\delta)\cos(\eta-\delta)
>0.8-2s>0.1$, a contradiction.

Thus $0<\sigma=\gamma+\delta-\eta<\pi/2$ and $\zeta=e^{2\mathrm i\sigma}$.
Factoring $\prod_j(1\pm z_j)$ gives
\[
 1-\mu-\nu=\frac{4\cos\gamma\cos\delta\cos\eta}{\cos\sigma},
 \qquad
 1+\mu-\nu=\frac{4\sin\gamma\sin\delta\sin\eta}{\sin\sigma}.
\]
Both quantities are positive, proving $|\mu|<1-\nu$.

Suppose finally that $\nu<0$. Rotate the three $z_j$ together
by $e^{\mathrm i\theta}$, so $w$ and $\zeta$ acquire factors
$e^{\mathrm i\theta}$ and $e^{3\mathrm i\theta}$ respectively. Then $E_3$
is constant and the formula for $\Pi$ gives at $\theta=0$
\[
 \frac{-32}{\Im\zeta}\frac{d\Pi(t)}{d\theta}
 =-16\nu t^2-8(2\nu+\mu)t+(1-\mu-\nu)(3-\mu+\nu).
\]
The constant is positive since
$1+\mu-\nu=4\sin\gamma\sin\delta\sin\eta/\sin\sigma<4$ by
$\gamma<\sigma<\pi/2$. If $2\nu+\mu<0$, a sufficiently small
positive rotation therefore decreases all three coefficients below
the leading term, strictly decreasing $E_v$ by the integral formula.

Otherwise $y:=\Im w=-\nu\Im\zeta>0$ and
$-x=\mu+\nu\Re\zeta\ge-\nu\ge y$. In this case replace
$\zeta$ by $\bar\zeta$ at fixed $w$, which is possible by the
cubic argument. Since
\[
 \Im w=y>0,\qquad \Im((1+w)^2)=2(1+x)y>0,\qquad
 \Im(w^3)=(3x^2-y^2)y>0 ,
\]
this decreases both $\Pi(t)$ and $\Upsilon(t)$ for every $t>0$.
Again the energy strictly decreases, proving the claim.

\subsection{The remaining angular configurations}

For five vectors the two preceding arguments leave only the case
of five distinct directions. For seven vectors we
consider four through seven directions. In both cases use the
$N$ successive gaps, divided by $\pi$, in $[0,1/2]$ with sum one.
Start with a largest gap and reflect so the second gap is at least
the last. Prescribe which gaps vanish. In the program bit $i$ of
\texttt{mask} marks a zero gap after label $i$, with labels numbered
from zero. The largest gap is at least $1/N$. Cover $s$ by $[0,0.231]$
or $[0,0.089]$, respectively, using $s=0$ only as an interval
endpoint. The tests below apply throughout each box of parameters.
Their main feature is that the unknown weights can be retained
in linear inequalities.

For $0<y\le1$ put $\psi_b(y)=(1-y^b)/b$ for $b>0$,
$\psi_0(y)=-\log y$. Extend $\psi_b$ to zero for $b>0$
and $y\psi_b(y)$ to zero for all $b\ge0$ by continuity.
The integral $\psi_b(y)=\int_y^1 t^{b-1}\,dt$ shows that it
decreases in both arguments.

\paragraph{Radial differences.}
For $s\in[s_0,s_1]$, $g_r=s_r/(2+s_r)$ ($r=0,1$), bound
$\omega_i^{-g}$ below by $1+g_0-g_1\omega_i$ and above by the line through
$(\omega_-,\omega_-^{-g_1})$ and $(\omega_+,\omega_+^{-g_0})$, with $\omega_-,\omega_+$ the endpoints
in \eqref{sm:wt}. Indeed $\omega_-<1\le \omega_+$, so these values at the
endpoints bound the convex function from above. Its tangent at one
gives the lower bound.
For $\kappa_{ij}\ne0$ and some $\zeta$ between $\omega_i,\omega_j$ we have
\begin{equation}\label{sm:lin4}
 (|\kappa_{ij}|^s-g\zeta^{-1-g})(\omega_i-\omega_j)=
 s\sum_{k\ne i,j}\frac{\kappa_{ik}\kappa_{jk}}{\kappa_{ij}}
 [\psi_s(|\kappa_{jk}|)-\psi_s(|\kappa_{ik}|)]\omega_k .
\end{equation}
Indeed for $u_i=(\cos\vartheta_i,\sin\vartheta_i)^\top$, \eqref{sm:eq}
gives $\sum_k \omega_k \kappa_{ik}|\kappa_{ik}|^s u_k=(\omega_i+\omega_i^{-g})u_i$.
Dot with $u_j$, subtract the result with $i,j$ exchanged, and
apply the mean value theorem. Moving $k=i,j$ to the left gives
\eqref{sm:lin4}.

For a lower bound $r$ on $\min \omega_i/\max \omega_i$, divide
\eqref{sm:lin4} by $\max \omega_i$ and use normalized weights in $[r,1]$.
If $\omega_{\rm lo}\le1$ is a current positive lower weight bound, then
$g\zeta^{-1-g}\le g_1 \omega_{\rm lo}^{-1-g_1}$.
Whenever the left coefficient is positive this bounds
$|\omega_i-\omega_j|/\max \omega_i$. Tighten by shortest paths using the triangle
inequality. One minus the largest resulting distance improves $r$
if larger. Start with $r=\omega_-/\omega_+$ or any smaller bound, and use
$\min \omega_i\ge r\sum \omega_i/N$, $\max \omega_i\le\sum \omega_i/(1+(N-1)r)$.

\paragraph{Linear equations at fixed angles.}
Let $C_{ij}=\cos 2d_{ij}$, $S_{ij}=\sin 2d_{ij}$, and put
\[
 \Phi(u)=\sin u\cos u\,\psi_s(|\cos u|),\qquad \Phi_i=\sum_k \omega_k \Phi(d_{ik}).
\]
By \eqref{sm:eq} and addition,
\begin{equation}\label{sm:harm}
 \begin{aligned}
 \mathcal X_i&:=\frac1{2s}\sum_k \omega_k C_{ik},&
 \Phi_i&=\frac1{2s}\sum_k \omega_k S_{ik},\\
 \Phi_j&=C_{ij}\Phi_i-S_{ij}\mathcal X_i,& \mathcal X_j&=C_{ij}\mathcal X_i+S_{ij}\Phi_i .
 \end{aligned}
\end{equation}
For the first identity for $\Phi_i$, use
$2s\Phi(u)=\sin(2u)-2T(u)$ and the angular equation.
Thus any $S_{ij}\ne0$ gives $\mathcal X_i=(C_{ij}\Phi_i-\Phi_j)/S_{ij}$
and elimination gives $S_{jk}\Phi_i+S_{ki}\Phi_j+S_{ij}\Phi_k=0$.
\paragraph{Coalescing directions.}
For adjacent indices $i,j$ with positive gap $\delta<0.16\pi$, subtract
the angular equations and divide by $\delta$. For $T$ the resulting
weighted sum of divided differences is zero, with
$d_{jk}=d_{ik}-\delta$ modulo $\pi$. For $\Phi$ it is
\begin{equation}\label{sm:lin5}
 \frac{\Phi_i-\Phi_j}{\delta}=2\frac{\sin(2\delta)}{2\delta}\mathcal X_i+
                       2\frac{\sin^2\delta}{\delta}\Phi_i .
\end{equation}
Here $\mathcal X_i$ is reconstructed by \eqref{sm:harm}, and $\sin^2(\delta)/\delta\in[0,\delta]$.
The coefficients at $k=i,j$ are exactly $T(\delta)/\delta,\Phi(\delta)/\delta$.
For the others, the derivative bounds follow from
\[
 T'(u)=(\cos 2u-s\sin^2u)|\cos u|^s,\qquad
 \mathcal J_0(u):=\Phi'(u)=\cos 2u\,\psi_s(|\cos u|)+\sin^2u|\cos u|^s.
\]
If the segment of length $\delta$ crosses an extremum of $\cos 2u$,
one endpoint is within $\delta/2$ of that extremum. This explains the
tests against $\pm\cos \delta$ in the certificate.

We sharpen the $\Phi$ bound when the segment avoids a zero of the cosine.
Let its midpoint be $u$, put $a_1=|\cos(u+\delta/2)|$, $a_2=|\cos(u-\delta/2)|$,
and $z=|\tan u|\tan(\delta/2)<1$. Then $|\cos u|=(a_1+a_2)/(2\cos(\delta/2))$ and
\begin{align*}
 \frac{\Phi(u+\delta/2)-\Phi(u-\delta/2)}{\delta}
 &=\cos 2u\,\frac{\sin \delta}{\delta}\frac{\psi_s(a_1)+\psi_s(a_2)}2\\
 &\quad+\sin^2u\,\cos \delta\,\frac{\tan(\delta/2)}{\delta/2}
       \left(\frac{a_1+a_2}{2}\right)^s
       \frac{(1+z)^s-(1-z)^s}{2sz}.
\end{align*}
This follows by expanding the difference of the products
$\sin(2u)\psi_s(|\cos u|)/2$ at the two endpoints.
The last factor lies between $1$ and $1+z^2/(3(1-z^2))$.
Indeed, in its binomial expansion the coefficient of $z^{2m}$ is
$\prod_{\ell=1}^{2m}(1-s/\ell)/(2m+1)$.
The code uses this refinement only for an upper bound $z^2<0.9$.
The bounds $1\le\tan(\delta/2)/(\delta/2)\le1/\cos(\delta/2)$
follow from $\sin x\le x\le\tan x$ for $0\le x<\pi/2$.
On this range $\sin x/x$ decreases by differentiation.
We use limiting values of the quotients when $\delta$ or $z$
approaches zero.

At a forced zero gap the angular variation at a repeated
direction gives $\sum_j \omega_jT'(d_{ij})\ge0$ by
Lemma~\ref{str:index}. Equivalently $\sum_j \omega_j \mathcal J_0(d_{ij})-2\mathcal X_i\le0$
by $T'=\cos(2u)-s\mathcal J_0$. Thus keep just these one-sided versions
of the two divided difference constraints for such a gap.

\paragraph{Angular second variation.}
Normalize $\max \omega_i=1$ for this homogeneous test only, and put
$v_i=\omega_i\sum_k \omega_k\sin^2d_{ik}|\kappa_{ik}|^s$. For each cyclically
consecutive triple $i,j,k$, use the vector $h$ supported on it with
$h_i=S_{jk}/v_i$, $h_j=S_{ki}/v_j$, $h_k=S_{ij}/v_k$.
Thus $\sum h_i v_i\exp(2\mathrm i\vartheta_i)=0$. Lemma~\ref{str:index} gives
\begin{equation}\label{sm:lin6}
 0\ge \frac{Q(h)}{qs}\ge
 -2\sum_i \omega_i \mathcal X_i h_i^2+
 \sum_{i<j} \omega_i\omega_j \mathcal J_0(d_{ij})(h_i-h_j)^2 .
\end{equation}
To verify the estimate, write $f(u)=|\cos u|^q$.
Then $f''/q=-\cos(2u)+s\mathcal J_0(u)$. The omitted term is
\[
                 \left|\sum_i \omega_i h_i\exp(2\mathrm i\vartheta_i)\right|^2/s .
\]

\paragraph{Rejection by linear inequalities.}
For interval coefficients and nonnegative unknowns the lower
coefficient endpoints give a necessary inequality of type $\le$.
Apply this to both signs of equalities. For a system $\mathcal A \omega\le b_*$
a nonnegative multiplier $\Lambda$ excludes the box if
\[
 \sum_j\min\{\omega_-(\Lambda^\top\mathcal A)_j,\omega_+(\Lambda^\top\mathcal A)_j\}
 >\Lambda^\top b_* ,
\]
by \eqref{sm:wt}. Only the final inequality needs verification.
For $s>0$, differentiation shows that the maximum of $y\psi_s(y)$
on $[0,1]$ is $(1+s)^{-1-1/s}$. For $s=0$ the continuous extension
of $-y\log y$ has maximum $\mathrm e^{-1}$ at $y=\mathrm e^{-1}$.
At $s=y=0$ use zero for the product and discard any bound
requiring $\psi_0(0)$ itself.

\paragraph{Seven vectors and two large gaps.}
Take $N=7$, so $0<s<0.089$. We claim that if one stress direction is
vertical and the others have slopes in $[-0.60,0.60]$, then at most
three distinct slopes occur.
Let $P_*$ denote the weight on the vertical and write $r_j$ for the
other slopes, $b_j=\omega_j(1+r_j^2)^{-q/2}$. The equation at the vertical
is $\sum b_j r_j|r_j|^s=0$. The other slopes are zeros of
\[
 \mathfrak F(u)=\sum_j b_j(r_j-u)(1+ur_j)^{1+s}+P_* u|u|^s .
\]
Indeed $\mathfrak F(u)=(1+u^2)^{q/2}K'(\arctan u)/q$
by the subtraction formulas for sine and cosine.
Unless all slopes vanish, both signs occur. On either side of zero
we have $\mathfrak F'''(u)<0$ for $|u|\le 0.60$. Indeed the third derivative
of a summand without its weight is
\[
 (1+s)s\,r_j^2(1+ur_j)^{s-2}
 \big[-3-(1-s)r_j^2-(2+s)ur_j\big]\le0 ,
\]
and the last term has strictly negative third derivative.

Let $u>0$ be the largest slope, $A=u^2$, and put $t=r_j/u$
within each summand. Using $\mathfrak F(u)=0$,
\[
 \frac{u\mathfrak F''(u)}{s(1+s)}
 =\sum_j b_j\left[
 (1-t)(1+At)^{s-1}(1+2At)-\frac{2At}{s}(1+At)^s\right].
\]
In the last power we may subtract $(|t|(1+A))^s$ by the equation
at the vertical. For $0<t\le1$, concavity gives
\[
 (1+At)^s-(t(1+A))^s\le s(t(1+A))^{s-1}(1-t).
\]
The adjusted summand is nonnegative since
$(1+At)^{s-1}\ge(1+A)^{s-1}$ and $2At^s\le 0.72$.
At $t=0$ it is one.
For $t=-b<0$ the same concavity inequality at $1-Ab$ gives the
lower bound
\[
 (1-Ab)^{s-1}\big[1+b-4A(1+A)b^2\big].
\]
The bracket is concave on $[0,0.60/u]$, positive at zero, and at the
right endpoint at least $2-4(0.36)(1.36)>0$.
Consequently $\mathfrak F''(u)>0$. Reflection gives $\mathfrak F''<0$ at the smallest
negative slope. Since $\mathfrak F'''<0$ on each side, $\mathfrak F'$ decreases on
the negative side and increases on the positive side between the
extreme slopes. It is continuous at zero and has at most two zeros.
Rolle's theorem gives the claim. With three distinct slopes the
derivative is positive at both extremes, since its two zeros are
strictly between them. Differentiating the identity relating $\mathfrak F$ to $K'$ at a root
$u$ gives $\mathfrak F'(u)=(1+u^2)^{q/2-1}K''(\arctan u)/q$. Hence neither extreme can
be repeated by Lemma~\ref{str:index}.

For $0<\theta_*<1/2$, two gaps larger than $\theta_*\pi$ split
the labels into two groups. Each cross separation is in
$[\theta_*\pi,(1-\theta_*)\pi]$ modulo $\pi$, so its cosine has
modulus at most $\cos(\theta_*\pi)$. In units of $\pi$
two gaps cannot both exceed $0.4953$,
since then all cross cosines have modulus below $0.015$,
contrary to Lemma~\ref{mid:connect}. With at least five directions
two gaps cannot even both exceed $0.47$.
Otherwise the remaining two groups have widths $a_0,b$ in radians
with $a_0+b<0.06\pi$, and all cross cosines have magnitude less
than $0.095$. For either group $I$ of size $k$ and total weight $M_I$, summing the radial
equations in \eqref{sm:eq} and using $\omega_i^{-g}\ge1$
gives $(k-1)M_I\ge k(1-3.06(0.095)^2)$. This excludes $k=1$ or
the split $2+5$ by \eqref{sm:wt}, since the latter would require
$M_I+M_J\ge(2+5/4)(1-3.06(0.095)^2)>3.06$ for the two weights $M_I,M_J$. Thus we may call the groups $I,J$ in order of sizes three and
four, with weights $M_I,M_J$ and widths $b,a_0$ respectively.
If $I$ is not a single direction, subtract the angular equations
at its endpoints and divide by their separation. The derivative
$T'(v)=(1-q\sin^2 v)|\cos v|^s$ is at least
$(1-q\sin^2 b)\cos^s b$ within $I$ and at least
$-(1+s)(0.095)^s$ for cross separations, including those from
every point between the endpoints. Hence
\[
 M_I(1-q\sin^2 b)\cos^s b\le M_J(1+s)(0.095)^s .
\]
The radial equations in $J$ give $3M_J\cos^q a_0\le4(0.15)^{-g}$.
Since $\log(1+s)\le s$ and $g\le s/2$, we have
$(1+s)(0.095)^s(0.15)^{-g}\le1$. It follows that
\[
 4/3\ge M_I(1-q\sin^2 b)\cos^s b\cos^q a_0 .
\]
But the product of the three trigonometric factors exceeds $0.923$.
Indeed the logarithm is concave in $b$ for fixed $a_0+b$ on this short
interval, since $\sin^2 b$ is convex there and $\log\cos b$ is
concave. Both endpoint products decrease with the total width
and with $s$, and exceed $0.923$ at $a_0+b=0.06\pi$, $s=0.089$. Together with $M_I\ge1.5(1-3.06(0.095)^2)$ this contradicts
the last inequality. If $I$ is a single direction, make it vertical.
Each remaining line is within $0.03\pi$ of horizontal, so the
slope claim applies. The same claim applies whenever
three coincident labels have a gap exceeding $0.33\pi$ on each side,
since $\tan(0.17\pi)<0.60$. In either case there are at most four directions. With exactly
four and a triple flanked by two such gaps, the other four labels
must have multiplicities $1,2,1$ in order, by the extreme-slope test.

\paragraph{An energy bound for boxes of angles.}
Still with $N=7$, for the energy test let $W=\sum_i \omega_i$ and use normalized weights $\nu_i=7\omega_i/W=1+\delta_i$,
$\sum_i \delta_i=0$, $V_\nu=\sum \delta_i^2$ and $Z_\nu=\sum \nu_i e^{2\mathrm i\vartheta_i}$.
Let $r_0=2/q=1-g$, $H_*=\sum \nu_i^{r_0}$ and
\[
 B_t(y)=y^2(1-y^t)/t,\qquad B_{ij}=B_t(|\kappa_{ij}|),
\]
where $t$ is the upper endpoint of the current interval for $s$.
These functions are extended continuously at zero.
A useful consequence of \eqref{sm:eq} is
\begin{equation}\label{sm:ang3}
 \frac{0.60}{s}V_\nu+\sum_{ij}B_{ij}+2\sum_i \delta_i\sum_j B_{ij}
      -\frac{|Z_\nu|^2}{2s}\ \le\ 3.16.
\end{equation}
Here is the derivation. Multiply the radial equations by $\omega_i$ and
sum. Use $E=(W/7)^{r_0}H_*$, divide by $(W/7)^2$, and expand
$\cos^2 d_{ij}=(1+C_{ij})/2$. Since $\sum_i\nu_i^2=7+V_\nu$
and $B_s\ge B_t$, this gives
\[
\begin{aligned}
 E^{1-q}H_*^q
 &=17.5+\tfrac12|Z_\nu|^2-V_\nu-s\sum_{ij}B_s(|\kappa_{ij}|)\nu_i\nu_j\\
 &\le17.5+\tfrac12|Z_\nu|^2-V_\nu-s\sum_{ij}B_{ij}\nu_i\nu_j .
\end{aligned}
\]
By \eqref{sm:wt}, $\nu_i>0.34$. Taylor's formula at one gives $H_*\ge7-0.05V_\nu$.
Indeed the second derivative in absolute value of $z^{r_0}$ is at
most $0.067$ on $z\ge 0.67$ and $0.135$ on $z\ge 0.34$. Splitting the
integral remainder at the midpoint gives a coefficient of at most
$3(0.067)/8+0.135/8<0.05$. Using the tangent of $z^q$ at seven and $7/E\le 5/2$ by the
trace bound,
\[
 E^{1-q}H_*^q \ge 7(7/E)^{1+s}-0.05 q(2.5)^{1+s}V_\nu.
\]
Since $0\le B_{ij}\le1/(2\mathrm e)<0.184$,
$|\sum B_{ij}\delta_i \delta_j|\le 0.644V_\nu$ by subtracting $0.092$ from
all entries. The coefficient $1-0.05q(2.5)^{1+s}-0.644s$ exceeds
$0.60$. Here we used $y^2\psi_s(y)\le-y^2\log y\le1/(2\mathrm e)$
and $(\sum_i|\delta_i|)^2\le7V_\nu$.

To bound the remaining scalar term, use the lifted competitor at
$z=1/15$ with ordered energy
\[
 A=A_p(1/15)=12(0.4)^p+18(1/15)^p+12(1/15)^{p/2}.
\]
Put $\beta=s/(1+s)<0.082$, $a_1=\log6$, $b=\frac12\log(2.4)$,
$M=(a_1+10b)/35$, $D_*=(\exp(a_1\beta)-1+10(\exp(b\beta)-1))/35$.
Thus $A=(14/5)(5/2)^\beta(1+D_*)$, and
\[
 17.5-7(7/E)^{1+s}\le17.5-7(7/A)^{1+s}
 =17.5[1-(1+D_*)^{-1-s}]<3.16s .
\]
For details, $0.17625<M<0.17627$ and
$M\beta\le D_*\le M\beta+0.08151\beta^2$ by Taylor's formula for
the exponential with the second derivatives bounded at $0.082$.
The second-order coefficient is at most
$(a_1^2\exp(0.082a_1)+10b^2\exp(0.082b))/70<0.08151$.
Since $(1+D_*)^{-1-s}\ge1-(1+s)D_*/(1+D_*)$ by convexity,
the quotient by $s$ is at most
$17.5(0.17627+0.08151\beta)/(1+0.17625\beta)<3.16$
by substitution at $\beta=0.082$. This proves \eqref{sm:ang3}.

To use \eqref{sm:ang3} at fixed angles, write $B_i=\sum_j B_{ij}$ and
recall $\psi_s(y)=(1-y^s)/s$. Define
\[
 \mathcal T_{ij}=\sin d_{ij}\cos d_{ij}\big(\psi_s(|\kappa_{ij}|)-1/2\big),
 \quad U_i=\sum_j \mathcal T_{ij}^2,\qquad V_i=\left(\sum_j \mathcal T_{ij}\right)^2.
\]
In particular $\mathcal T_{ij}^2\le 0.06$. Set $y=|\kappa_{ij}|$.
At $y=0$ the product is zero. For $y>0$ and $\psi_s(y)\ge1/2$,
use $|\mathcal T_{ij}|\le y(-\log y-1/2)\le \exp(-3/2)$.
If $\psi_s(y)<1/2$, use $\psi_s(y)\ge1-y$ to get
$|\mathcal T_{ij}|\le 0.4/2$ for $y\le0.9$ and use
$|\mathcal T_{ij}|\le\sqrt{1-0.9^2}/2$ for $y>0.9$.
The angular equations give
$(1-s/2)\operatorname{Im}(e^{-2\mathrm i\vartheta_i}Z_\nu)
 =2s\sum_j \nu_j \mathcal T_{ij}$.
For any two indices $i,k$ with $c=|\cos(2d_{ik})|<1$,
\[
 \frac{|Z_\nu|^2}{2s}
 \le a_* \left(\sqrt{V_i+V_k}+\sqrt{(U_i+U_k)V_\nu}\right)^2,
 \qquad a_*=\frac{2t}{(1-t/2)^2(1-c)} .
\]
Indeed the two imaginary parts are projections onto lines
normal to the doubled angles. The sum of the two projection
matrices has trace two and determinant $1-c^2$, hence least
eigenvalue $1-c$. On the right use the triangle inequality in
$\mathbb R^2$, followed by Cauchy's inequality on the terms
involving $\delta_j$. For any real $\bar B$ let
$J_0=\sum_i(B_i-\bar B)^2$. Then
$\sum_i\delta_i B_i=\sum_i\delta_i(B_i-\bar B)\ge-\sqrt{V_\nu J_0}$.
Insert both bounds into \eqref{sm:ang3}, use $s\le t$ and minimize
the resulting quadratic in $\sqrt{V_\nu}$.
For $b_{\rm en} = 0.60-a_*t(U_i+U_k)>0$ it follows that
\begin{equation}\label{sm:ang4}
 \sum_i B_i\le3.16+a_*(V_i+V_k)
 +\frac{t}{b_{\rm en}}\left(\sqrt{J_0}
         +a_*\sqrt{(U_i+U_k)(V_i+V_k)}\right)^2 .
\end{equation}
This comparison involves only angles and the exponent interval.
The function $B_t$ has its sole maximum at
$(2/(2+t))^{1/t}\in[0.60,0.63]$ by differentiation, justifying
the endpoint comparisons away from that interval.

\paragraph{The additional comparison for four directions.}
We need one further test when the successive multiplicities are
$(m_0,m_1,m_2,m_3)=(3,1,2,1)$, where
group zero precedes a largest gap. In this test indices refer to
groups, so $d_{ij}$ and $\kappa_{ij}$ use their common angles. By
Lemma~\ref{str:rows} write $\omega_i$ for the common weight per label
in group $i$, and $\omega=(\omega_i)_{i=0}^3$.
Put $C_{ij}^*=m_j|\kappa_{ij}|^q-\mathbf1_{\{i=j\}}$,
where the indicator is one for equal indices and zero otherwise.
For any real $4$-by-$4$ matrix $B_*$, the radial equations give
\[
 \omega=B_* (\omega_i^{-g})_{i=0}^3+
                  (\mathrm{Id}_4-B_* C^*)\omega .
\]
Intersecting the current weight intervals with the right side
preserves every solution. We take an approximate inverse of the
midpoint matrix for $B_*$ and repeat this step seven times.
The inverse need only be approximate because the identity holds
for every $B_*$. We also check the four angular equations with
the reduced weight intervals.

We can now compare energies directly. Write $\alpha_i=(\vartheta_i-\vartheta_0)/\pi$
using lifts in cyclic order, so $0=\alpha_0<\alpha_1<\alpha_2<\alpha_3<1$.
For a fixed competitor with ordered off-diagonal absolute products $c_r>0$
(omitting zeros), put
\[
 \mathcal L=q\sum_i m_i\omega_i^{2/q}
   -\sum_{i,j}m_i\omega_i C_{ij}^*\omega_j
   -(q-1)\sum_r c_r^p .
\]
At a solution of \eqref{sm:eq}, the double sum equals
$\sum_i m_i\omega_i^{1-g}=E$. Thus $\mathcal L\le0$ by minimality.
The benefit of this formula is that the weight and angle
derivatives vanish at a solution. In fact, direct differentiation
gives
\begin{align*}
 \mathcal L_{\omega_i}&=2m_i\big(\omega_i^{-g}-\sum_j C_{ij}^*\omega_j\big),\\
 \mathcal L_{\alpha_i}&=-2\pi q m_i\omega_i\sum_j m_j\omega_jT(d_{ij}),\\
 \mathcal L_s&=\sum_i m_i\omega_i^{2/q}(1-(2/q)\log\omega_i)
       -\sum_r c_r^p(1-\log(c_r)/(q-1))\\
 &\quad-\sum_{i,j}m_im_j\omega_i\omega_j
               |\kappa_{ij}|^q\log|\kappa_{ij}|.
\end{align*}
Here $dq/ds=1$ and $dp/ds=-1/(q-1)^2$. The angles and weights
are independent variables for this differentiation. At zero use the continuous extension of $y^q\log y$, with
$-y\le y^q\log y\le0$ on $[0,1]$ since $-y\log y\le 1$ and $q\ge2$.
Evaluate $\mathcal L$ at a point in the box (rounded midpoints) and add the interval bounds on
its partial derivatives multiplied by the corresponding displacements
from that point. The mean value theorem gives an enclosure for $\mathcal L$.
Reject if its lower bound is positive for either the mixed pair
or the lift at squared height $1/15-7\bar s/64$, where $\bar s$ is the
rounded midpoint of the interval for $s$. In this comparison the trial
height stays fixed as the exponent varies.

\paragraph{Verification of the finite comparisons.}
At each node
we intersect each gap with one minus the sum of the others and
enforce the ordering of the gaps specified above. Here the first gap starts in $[3/16,1/2]$ for five
vectors and in $[1/8,1/2]$ for seven, wide enough since the
largest gap is at least $1/N$. The gap endpoints
are multiples of $2^{-45}$, as checked at each call, so these
sums and differences are exact. Failed tests lead to subdivision,
with the midpoint included in both children. Only empty boxes or
strict contradictions terminate a branch. Pivoting merely proposes
a nonnegative multiplier. The final inequality is evaluated anew
by interval arithmetic. A row may be dropped or its coefficients
decreased since all weights are positive.
In the radial inequalities \texttt{row} uses the secant for the
upper constraint and the tangent for the lower one. In these
two rows the diagonal slots hold the slopes for separate
inequalities and need not form an ordered interval.

In \texttt{small.cpp} each basic operation on endpoints is
rounded to nearest and enlarged to the next binary64 value in
the required direction. At zero we enlarge by $10^{-290}$.
For powers with a nonnegative exponent and a base interval reaching
$10^{-25}$ or below, use zero as the lower bound and raise the
larger of $10^{-25}$ and the upper endpoint to the exponent for
an upper bound. In both programs, unrounded
subtractions of one from weights in $[1/2,2]$ are exact in binary.
Roundoff in choosing a multiplier or a subdivision point has no
effect on coverage. Comparisons that use a rounded decimal to
choose whether to try a test can only omit that test or add a
valid one.
For the logarithm we use the degree-$27$ calculation of
Section~\ref{mid:sec}, with at most $100$ multiples of $\log 2$
and absolute error allowance $4\cdot10^{-13}$. To exponentiate
$|x|\le64$ use the Taylor polynomial of degree $19$ at $x/64$ and
square six times. With $u=2^{-53}$, the relative error before
squaring is bounded by
$e^2(1/20!+(1+u)^{57}-1)<5\cdot10^{-14}$, since the Horner
evaluation uses at most $57$ rounding factors per term. After
squaring the error is at most
$(1+5\cdot10^{-14})^{64}(1+u)^{63}-1<10^{-11}$.
For $\sin(\pi x)$ subtract the nearest integer from $x$ and account
for its parity. The odd Taylor polynomial of degree $23$ has error
at most $(\pi/2)^{25}/25!$. Including the reduced argument and
the rounded value of $\pi$, each expanded Horner term involves
at most $120$ rounding factors. Thus the added error is at most
$\sinh(\pi/2)((1+u)^{120}-1)$, giving a total below $5\cdot10^{-14}$.
The subtraction of the nearest integer is exact, as either it is
zero or the magnitudes are within a factor of two. For intervals
we also include extrema at half-integers. For either Taylor
evaluation a reduced argument smaller in modulus than $2^{-500}$
may be treated separately. The exponential recurrence then gives
one, and both the true sine and its approximation have modulus
below $2^{-497}$. Otherwise even squaring the reduced argument
causes no underflow.
The constants for $\pi$ and $\log 2$ can be enclosed using
$\pi/4=4\arctan(1/5)-\arctan(1/239)$ and
$\log 2=2\operatorname{arctanh}(1/3)$, with twenty terms in each
series. The first identity follows by the tangent addition formula.

The routines \texttt{divided}, \texttt{curvature} and \texttt{extra7}
use \eqref{sm:lin5}, \eqref{sm:lin6} and \eqref{sm:ang4}, respectively.
Skip any division whose denominator interval contains zero.

Where $s$ and $y=|\cos u|$ can both vanish, no finite lower
bound on $\mathcal J_0(u)$ is used. For its upper bound, the factor
$\cos(2u)\psi_s(y)$ uses the smallest possible $\psi_s(y)$ if
$\cos(2u)$ is negative throughout. Otherwise it is bounded above
using the positive part of $\cos(2u)$ and $y\ge 0.7$ whenever this
part is nonzero. The value $-10^8$ in \texttt{slope} marks the
unbounded side. The curvature test is skipped in its presence and
\texttt{row} drops any inequality with a coefficient below $-100$. Indeed $|\Phi(u)|\le1/\mathrm e$, and reconstruction
in the divided difference test uses $|S_{ij}|>0.05$, so the
correction to that sentinel has magnitude less than $100$.

The two programs for $p<2$ follow the bibliography in the source.
Save the lines between each pair of program markers under the
indicated filename, stripping the leading percent sign.
Compile \texttt{small.cpp} as in Section~\ref{mid:sec} and run without
arguments. For seven directions split the largest gap interval
$[1/8,1/2]$ into sixteen equal parts. For multiplicities $(3,1,2,1)$
use $32$ equal parts in that gap and eight in $s$. Adjacent parts
share endpoints. The counts include parent boxes.

\[
 \begin{array}{c|rrrr}
 &\multicolumn{4}{c}{\text{number of directions}}\\
 N&4&5&6&7\\ \hline
 5&\text{analytic}&567\,935& &\\
 7&2\,605\,497&110\,017&466\,150&1\,387\,648
 \end{array}
\]

All branches end in exclusion, proving Lemma~\ref{sm:main} and hence Theorem~\ref{main}.

\section{A planar system for every exponent above two}\label{plus:plane}

Throughout the remaining sections let $p>2$ and $q=p/(p-1)$.
The change from $p$ to $q$ replaces an energy minimization by
a problem about a second eigenvalue. The rank constraint then
becomes two scalar equations per label, one for each coordinate
in the plane of relations.

For a real $N$-by-two matrix $Y$ with rows $y_i^\top$ put
\[
 F(Y)=\sum_{i\ne j}|y_i^\top y_j|^q,\qquad
 B(Y)_{ij}=
 \begin{cases}
 \operatorname{sgn}(y_i^\top y_j)|y_i^\top y_j|^{q-1}&i\ne j,\\
 0&i=j .
 \end{cases}
\]
Here $\operatorname{sgn}$ is the sign function, zero at zero.

\begin{theorem}\label{plus:critical}
Let $\mathcal V$ consist of the positive real numbers $f$ for which
the following planar system has a solution.
\begin{equation}\label{plus:system}
 \operatorname{rank}Y=2,\qquad
 \sum_i\|y_i\|^2=N,\qquad B(Y)Y=(f/N)Y .
\end{equation}
The set $\mathcal V$ is finite and nonempty. For $f_*=\max\mathcal V$,
\begin{equation}\label{plus:reconstruct}
 M_p(d)=N^p f_*^{\,1-p},\qquad
 G=\mathrm{Id}_N-\frac N{f_*} B(Y).
\end{equation}
As $Y$ runs through the solutions for $f_*$, the second formula
gives exactly the minimizing Gram matrices. No test of positive
semidefiniteness is required. In finding $f_*$ one may discard
solutions with a zero row, with more than two unordered orthogonal
pairs of distinct rows, or with two such pairs sharing a label.
\end{theorem}

For rational $p$ this is also a finite algebraic procedure.
If $q-1=h/k$ with positive integers $h,k$, each signed power $b$
of an argument $t$ is specified by $|b|^k=|t|^h$ and $bt\ge0$.
Splitting at zero gives polynomial conditions. Eliminate the entries
of $Y$ and the auxiliary variables by real quantifier elimination
\cite[Theorem~2.1]{wil}. This leaves a univariate sign test with
finitely many admissible values. For general real $p$ the finiteness
statement concerns the scalar $f$. The system can have infinitely
many solutions, even by rotations alone.

\begin{proof}
We prove the formulas and finiteness first. We then establish
the restrictions on zero rows and orthogonal pairs.

For a real symmetric matrix $K$ write $\lambda_j(K)$ for the $j$th
largest eigenvalue with multiplicity. Consider
\[
 L=\max\{\lambda_2(K): K=K^\top,\ K_{ii}=0,\
                       \|K\|_p\le1\},\qquad
 \|K\|_p=\Big(\sum_{i,j}|K_{ij}|^p\Big)^{1/p}.
\]
The maximum exists by compactness and continuity of the ordered
eigenvalues. Every Gram matrix in the
problem gives a competitor $(\mathrm{Id}_N-G)/\E_p(X)^{1/p}$
with two top eigenvalues $\E_p(X)^{-1/p}$. Thus $L>0$ and
$M_p(d)\ge L^{-p}$. We will show that every maximizing $K$
has $\lambda_1(K)=L$ and is $B(Y)/F(Y)^{1/p}$ for a solution of
\eqref{plus:system} with $F(Y)=(NL)^q$.

Here is why this proves the formulas. First,
$\mathrm{Id}_N-K/L$ is then positive semidefinite of rank at most
$N-2$, with diagonal one and energy $L^{-p}$. Conversely, taking
the trace after multiplying \eqref{plus:system} by $Y^\top$ on
the left gives $F(Y)=f$. Hence $B(Y)/f^{1/p}$ has norm one
and an eigenvalue $f^{1/q}/N$ of multiplicity at least two.
Thus $f\le(NL)^q$, with equality only for a maximizing matrix.
This also proves both directions of the reconstruction, since each
minimizing Gram matrix gives a maximizing $K$.

\paragraph{The two top eigenvectors.}
Take a maximizing $K$ and let $U$ have as columns two orthonormal
top eigenvectors. For every admissible matrix $K'$ the smaller
eigenvalue of $U^\top K'U$ is at most $L$, since this plane
contains a unit vector orthogonal to a first eigenvector of $K'$.
Among symmetric positive semidefinite two-by-two matrices $C$ of
trace two, choose one minimizing $F(Y)$ with
\[
 Z=\sqrt{N/2}\,U,\qquad Y=Z C^{1/2},\qquad H=YY^\top.
\]
Such a choice exists by compactness. Put $f=F(Y)$. We have
\[
 NL\le\tr(KH)\le f^{1/q}
\]
by the choice of plane and H\"older's inequality. In particular
$f>0$. For any unit vector $v$ in the plane, $Nvv^\top$ is
an allowed alternative to $H$. Differentiating the sum of
off-diagonal $q$th powers along the segment to this alternative gives
$Nv^\top B(Y)v\ge\tr(B(Y)H)=f$. Consequently the compression of
$B(Y)/f^{1/p}$ has smaller eigenvalue at least $f^{1/q}/N$.
This proves equality throughout. Equality in H\"older gives
$K=B(Y)/f^{1/p}$.

The matrix $C$ has rank two. Otherwise $H=aa^\top$ for some
column $a$, so $B(Y)=bb^\top-\operatorname{diag}(b_i^2)$ with
$b_i=\operatorname{sgn}(a_i)|a_i|^{q-1}$. This has at most one
positive eigenvalue, contrary to $\lambda_2(K)=L>0$.
Thus $\tr(KH)=NL$ forces both eigenvalues on the plane to
equal $L$, proving the claim and \eqref{plus:system}.

\paragraph{Why there are finitely many values.}
The only general finiteness fact needed here is Wilkie's theorem
on the real exponential field and its differentiability consequence
\cite[Theorem~5.2 and Section~4.3]{wil}. A subset of the real
line described by real arithmetic, inequalities, exponentiation
and quantifiers over the reals is a finite union of points and
intervals. A function defined in this way on an open interval is
continuously differentiable on some open subinterval. Real parameters
are allowed, so these statements apply to positive real powers by
writing $t^a=\exp(a\log t)$ for $t>0$.

If $\mathcal V$ contained an open interval, choose a solution for
each $f$ in it by first maximizing $\det(Y^\top Y)$ on the compact
set defined by the last two equations in \eqref{plus:system},
without imposing the rank condition. Among the determinant
maximizers, successively maximize the entries in a fixed order.
The determinant maximum is positive because a rank-two solution exists. These choices are expressible
by quantifiers, so on a common open subinterval the chosen $Y(f)$
is differentiable. But there
\[
 1=\frac{d}{df}F(Y(f))
 =2q\tr\big(Y'(f)^\top B(Y)Y\big)
 =\frac{qf}N\frac{d}{df}\sum_i\|y_i\|^2=0 .
\]
Thus there is no interval, proving finiteness.
\end{proof}

\paragraph{The restrictions in Theorem~\ref{plus:critical}.}
Fix a solution for $f_*$ and its Gram matrix \eqref{plus:reconstruct}.
Since $X$ spans $\R^d$, the kernel of $G$ has dimension two.
The identity $GY=0$ and the rank of $Y$ show that its columns
form a basis of this kernel.
No row vanishes. Otherwise the corresponding original vector
would be orthogonal to all others. Rotating a column with a nonzero
correlation through a small angle $t$ towards this isolated vector
multiplies its previous incident energy by $|\cos t|^p$ and adds
only $2|\sin t|^p$, a strict improvement for small nonzero $t$.
The same argument excludes a partition into two mutually orthogonal
nonempty lists, by rotating towards any column on the opposite side.

Write $y_i=r_i(\cos\theta_i,\sin\theta_i)^\top$, $r_i>0$.
Resolving \eqref{plus:system} along and normal to $y_i$ gives
\begin{equation}\label{plus:row}
 \begin{aligned}
 (f_*/N)r_i^{2-q}+r_i^q
   &=\sum_j r_j^q|\cos(\theta_i-\theta_j)|^q,\\
 0&=\sum_j r_j^q K_q(\theta_i-\theta_j),\qquad
 K_q(t)=\sin t\,\operatorname{sgn}(\cos t)|\cos t|^{q-1}.
 \end{aligned}
\end{equation}
The left side of the first equation increases strictly with $r_i$, so rows on
one line have equal length. If there were just two lines the second
equation would make them perpendicular, giving an orthogonal
partition by \eqref{plus:reconstruct}. At least three lines occur.

\paragraph{Which zero products are possible?}
For a maximizing solution there are at most two unordered pairs
$\{i,j\}$ with $i\ne j$ and $G_{ij}=0$. If there are two, they
are disjoint. This gives the same restriction on orthogonal pairs
of rows in \eqref{plus:system} by \eqref{plus:reconstruct}.

To prove it, suppose $W$ is symmetric with diagonal zero, supported
on zero products, and $Y^\top W Y=0$. We claim that $WY=0$.
For a single pair the contribution to $Y^\top W Y$ is a multiple
of $y_i y_j^\top+y_j y_i^\top$, a traceless symmetric two-by-two
matrix. These matrices lie in a space of dimension two. Thus three
disjoint pairs would give a nontrivial linear dependence, hence
such a $W$ with $WY\ne0$, as seen at an endpoint of a nonzero
edge. Two pairs sharing a label also give a dependence, since their
other two rows are perpendicular to the same nonzero row and
therefore parallel. Again an unshared endpoint contradicts the claim.

For the claim take the orthogonal projection $P$ onto $\ker G$
and put $V=(XX^\top)^{-1}XW(\mathrm{Id}_N+P)/2$.
Since $X^\top(XX^\top)^{-1}X=\mathrm{Id}_N-P$ and $PWP=0$,
we get $X^\top V+V^\top X=W$. Normalize each column of $X+tV$
to length one, obtaining $X(t)$. Write $D_V$ for the diagonal
matrix with the same diagonal as $V^\top V$. The columns of $V$
are tangent to the respective spheres since $W_{ii}=0$. Hence
\[
 X(t)^\top X(t)=G+tW+t^2\big(V^\top V-(D_VG+GD_V)/2\big)+O(t^3).
\]
At nonzero products the first-order increment vanishes. At zero
products the change of the energy term is $O(|t|^p)=o(t^2)$.
Off the diagonal the derivative of $|s|^p$ at $s=G_{ij}$
equals $-p(N/f_*)^{p-1}y_i^\top y_j$ by \eqref{plus:reconstruct}.
Since the second-order matrix has zero diagonal and $GY=0$, the
coefficient of $t^2$ in the energy is
$-p(N/f_*)^{p-1}\tr((VY)^\top VY)$. Minimality forces $VY=0$,
whence $WY=X^\top VY+V^\top XY=0$.

\subsection{Four lines in the plane}

For completeness we give a direct proof of the four-line result
of Chen et al.~\cite[Theorem~3.7(a)]{cg}. We use cyclic gaps as
in their Theorem~3.1 and keep both diagonal pairs in the estimate.
Put $r=p/2$. If $r\ge2$, then
\[
 y^r\ge(r-1)y^2-(r-2)y,\qquad y=1+\cos(2t)=2\cos^2t,
\]
by the tangent to $y^{r-1}$ at one. The right side has positive
coefficients of $\cos(2t)$ and $\cos(4t)$ and no other nonconstant
harmonics. Summing over angle differences, their sums including
the diagonal are squared moduli of the corresponding power sums.
The equally spaced lines make both zero and attain the tangent
on the off-diagonal. Equality forces the first two power sums
of the four doubled phases to vanish. Their first two elementary
symmetric functions therefore vanish, and the third is the product
of the phases times the conjugate of their sum. Thus the phases
are the roots of a polynomial $z^4+\mathrm{constant}$, as required.

For $1<r<2$ write $s=r-1$. Label the cyclic gaps modulo $\pi$
as $a,b,c,d'$ with $a+b,b+c\le\pi/2$. This is possible because
the shorter arcs joining opposite vertices share a gap, also
when ties are broken. Put
\[
 x=\pi/2-a-b,\quad y=\pi/2-b-c,\quad
 u=\sin x,\quad w=\sin y,\quad t=uw,\quad v=\cos(2b+x+y).
\]
The diagonal pairs have squared products $u^2,w^2$. For the four
gaps let $Z$ be the cosine of twice a uniformly chosen gap.
Using $d'=b+x+y$ and the cosine addition formula gives
\[
 \mathbb EZ=-tv,\qquad
 V=\mathbb E Z^2=v^2+(1-2v^2)(u^2+w^2-2u^2w^2).
\]
If $tv\le0$, Jensen gives $\mathbb E(1+Z)^r\ge1$, sufficient
using the four adjacent pairs alone. Equality requires both
diagonal products zero and all four $Z$ values zero, hence four
equal gaps.

Suppose $tv>0$. Then $2b+x+y<\pi/2$, so
$t\le(1-v)/2$ and $u^2+w^2\le\sin^2(x+y)\le1-v^2$.
Thus $V\ge(4/5)v^2$ since for $2v^2>1$ the relative loss is at
most $(1-v^2)(2-1/v^2)\le3-2\sqrt2<1/5$.
On $[-1,1]$ decreasing curvature gives
\[
 (1+Z)^{1+s}\ge1+(1+s)Z+C Z^2,\quad
 C=2^{1+s}-2-s\ge s(3/8+9s/20).
\]
Indeed the quadratic remainder divided by $Z^2$ is smallest
at one by its integral formula. For the last bound expand
$2e^{s\log2}$ through degree two and use $\log2>0.69$.
By the arithmetic-geometric mean inequality for the two diagonal
terms, $2^r\E_p(X)/8$ is at least
$1-(1+s)tv+CV+2^s t^{1+s}$.
For $v\le7/8$ the maximum of $(1+s)tv-2^s t^{1+s}$ over
$t\ge0$ is $s v^{1+1/s}/2<CV$. Indeed
$v^{1/s-1}\le(7/8+1/(8s))^{-1}$ by Bernoulli's inequality
applied to $(8/7)^{1/s}$, and
$(3/5+18s/25)(7/8+1/(8s))>1$ by the arithmetic-geometric mean
inequality. For $v\ge7/8$ we have $t\le1/16$, so
\[
 (1+s)tv-2^s t^{1+s}
 \le st(1-\log(2t))\le s(1+\log8)/16<0.20s<CV .
\]
Thus this case is strict. The assertion for $d=1$ is immediate.

\section{Three directions and the optimal group sizes}\label{plus:three}

\begin{proposition}\label{plus:threeprop}
For $p>2$ the balanced lift is the unique minimizing orbit among
the configurations in \eqref{plus:cost}. If a global minimizer
has just three row directions in its plane of relations, it is
this lift.
\end{proposition}

\begin{proof}
First we explain the geometry. Sign the columns so the rows of
$Y$ agree within each direction, as allowed by \eqref{plus:row}.
By \eqref{plus:reconstruct} inner products are negative and constant
within each group of size at least two, and constant between any
two groups. The three group means have a two-dimensional space
of relations, since both kernel columns are constant on each group
and the whole nullity is two. Thus the means lie on a common axis.
None is zero, since then its row direction would be perpendicular
to the other two. Sign the groups to orient the means alike.
Subtracting the means leaves regular simplexes in mutually
orthogonal spaces normal to the axis. Indeed each column has the
same product with its group mean, necessarily the squared norm
$z_i$ of that mean. This gives precisely \eqref{plus:cost}.

We next minimize \eqref{plus:cost} allowing real $n_i\ge1$ of sum
$N$. We show that at any optimum for fixed sizes, a transfer
from a larger group to a smaller one strictly reduces the energy.
For each variable height use
\[
 w_i=n_i z_i^{p/2},\qquad
 u_i=\frac{1-n_i z_i}{n_i-1}.
\]
A singleton has $w_i=1$. All variable heights are interior.
At $z_i=0$ the within-group term has strictly negative derivative
and the cross terms have derivative zero. Once every height is
positive, at $z_i=1/n_i$ the cross terms have positive derivative
and the within-group derivative vanishes.
Writing $S=\sum_j w_j$, differentiation in $w_i$ gives
\begin{equation}\label{plus:height}
 \frac{S-w_i}{w_i}=(u_i/z_i)^{p-1}.
\end{equation}
Indeed half the derivative of the within-group term is
$-n_i z_i^{1-p/2}u_i^{p-1}$. For a singleton define $u_i>0$
by \eqref{plus:height} as well.

Put $b_i=z_i/u_i$. The identities $n_i(u_i+z_i)=1+u_i$
and \eqref{plus:height} imply
\[
 \frac{w_i}{S}=\frac{b_i^{p-1}}{1+b_i^{p-1}},\qquad
 S=(1+u_i)u_i^{p/2-1}
 \frac{\cosh((p-1)\log b_i/2)}{\cosh(\log b_i/2)} .
\]
For $i\ne j$ we have $w_i+w_j<S$, so $b_i b_j<1$.
If $b_i<b_j$ then $|\log b_i|>|\log b_j|$.
The hyperbolic cosine ratio increases strictly with $|\log b_i|$,
as follows by logarithmic differentiation and the increase of
$\tanh$ on the positive axis. Thus $u_i<u_j$ and
$n_i=(1+1/u_i)/(1+b_i)>n_j$. Equal $b_i$ give equal $u_i$ and
$n_i$. In particular equal sizes have equal heights.

At fixed $w_i$ the derivative of the energy in a size $n_i>1$ is
\[
 \frac{\partial\mathcal A_p}{\partial n_i}
 =-u_i^{p-1}\big[(p-2)+(p-1)u_i\big].
\]
To see this, differentiate
$n_i(n_i-1)^{1-p}(1-n_i^{1-2/p}w_i^{2/p})^p$ and use
$n_i(u_i+z_i)=1+u_i$. The cross terms stay fixed. Thus if
$n_i>n_j>1$, decreasing $n_i$ and increasing $n_j$ by the same
small amount has strictly negative derivative, since $u_i<u_j$.

For precision, the optimized value is continuous in the sizes.
Away from one use the fixed compact intervals $0\le n_i z_i\le1$.
As $n_i\downarrow1$ bounded energy forces $n_i z_i\to1$.
This gives the lower limit by compactness and nonnegativity of the
within-group term. Taking $z_i=1/n_i$ gives the upper limit.
On any closed transfer interval before or up to equality of sizes,
starting with both sizes greater than one, the minimum along the
interval must occur only at its right endpoint. At any earlier
point the optimizing $w_i,w_j$ remain admissible for a short move
to the right and give a strict decrease. Continuity extends strict
decrease to a starting size one by using an intermediate point.
In particular moving one label improves every integer triple
whose largest and smallest sizes differ by at least two.

Finally, at balanced sizes let $\xi=w_3/w_1$. Equal heights for
the first two groups and \eqref{plus:height} give exactly
\eqref{plus:root}, also for singletons. To prove uniqueness put
$\alpha=1/(p-1)\in(0,1)$. The logarithmic derivative of the
right side of the last equation in \eqref{plus:root} with respect
to $\log\xi$ is at most
\[
 \frac{1+\alpha}{2}
 \left(\frac1{1+(\xi/2)^\alpha}
       +\frac{\xi}{1+\xi+(1+\xi)^{1-\alpha}}\right).
\]
This follows by replacing $(b-1)/b$ by one in each derivative
of $\log Z_p$. The second fraction is at most $\xi/(2+\xi)$.
For $\xi\le2$ the first is at most $2/(2+\xi)$. For $\xi>2$
it is at most $2/(2+\xi)+(1-\alpha)/2$ by the chord in
$\alpha$ between zero and one, since $1/(1+e^x)$ is convex for
$x\ge0$. In both cases the bound is strictly below one, using
$(1+\alpha)(3-\alpha)<4$. Existence follows from the minimum
just considered. This proves uniqueness.
\end{proof}

\section{Localization near three directions}\label{plus:loc}

We prove part 1 of Theorem~\ref{plus:main} and the assertion of
part 2 along sequences with $p/N\to0$. The first
step measures how much is lost in the complementary moment bound
of Glazyrin~\cite[Theorems~4 and~8]{gl}. The second step compares
this loss with the cost of rounding $N/3$. The final step uses
the equations, since closeness alone cannot force coincident lines.

\subsection{A quantitative moment bound}

Use a minimizing Gram matrix and the matrices $Z,C,Y$ from the
proof of Theorem~\ref{plus:critical}, so
$Z^\top Z=(N/2)\mathrm{Id}_2$, $\tr C=2$, $Y=Z C^{1/2}$ and
$F(Y)=f_*\le F(Z)$. Write row $i$ of $Z$ as
$\sqrt{w_i}(\cos\phi_i,\sin\phi_i)$ and use $\zeta_i=e^{2\mathrm i\phi_i}$
for the doubled phases throughout this section. Thus $\sum_iw_i=N$, $\sum_iw_i \zeta_i=0$.
All weights are positive. Define
\[
 \begin{gathered}
 A=\frac{1+2^{1-q}}3,\quad D=NA-1,\quad a=q/2,\quad
 T_j=\sum_i w_i^a \zeta_i^j\quad(j=0,1,2,3),\\
 Q=\sum_i(\sqrt{w_i}-1)^2,\qquad R=T_0^2-|T_3|^2 .
 \end{gathered}
\]
We claim, with an absolute constant $c_0>0$, that
\begin{equation}\label{plus:deficit}
 ND-F(Z)\ge c_0(2-q)(NQ+R).
\end{equation}
In particular $M_p(d)\ge ND^{1-p}$. We give the details of the
interpolation, including the remainder needed for uniformity as
$q$ approaches either endpoint.

For $0\le t\le1$ majorize $t^a$ by the quadratic matching its
value and derivative at $1/4$ and its value at one, as in the
planar case of~\cite{gl}. With $s=4^{-a}$ it is
\[
 H(t)=s+4as(t-1/4)+\tfrac{16}9[1-(1+3a)s](t-1/4)^2 .
\]
At $t=(1+\cos v)/2$ it takes the form
$A+B_1\cos v+\chi\cos(2v)$, where
\[
 B_1=\tfrac49+(\tfrac{2a}3-\tfrac49)s>0,\qquad
 \chi=\tfrac29[1-(1+3a)s]<0.
\]
The last sign follows from strict concavity of $t^a$.
Moreover $A-B_1=((10-6a)s-1)/9>0$. By the interpolation
remainder,
\[
 H(t)-t^a\ge
 \tfrac{a(1-a)(2-a)}6(1-t)(t-1/4)^2
 =\tfrac{a(1-a)(2-a)}{192}(1-\cos(3v)).
\]
Indeed subtract a multiple of $(t-1)(t-1/4)^2$ from the
interpolation error to give a fourth zero, counting multiplicity,
and apply Rolle's theorem three times. The third derivative of
$t^a$ is at least $a(1-a)(2-a)$ on $(0,1]$. Use continuity at zero.

Sum with weights $(w_iw_j)^a$ at $v=2(\phi_i-\phi_j)$.
Each harmonic of order $k$ contributes $|T_k|^2$. Dropping the
negative second harmonic and subtracting the diagonal
$\sum_i w_i^q\ge N$ gives
\[
 F(Z)+N\le A T_0^2+B_1|T_1|^2-\tfrac{a(1-a)(2-a)}{192}R.
\]
Subtracting $(T_0/N)\sqrt{w_i}$ from $w_i^{a-1/2}$ in
$T_1=\sum_i\sqrt{w_i} \zeta_i\,w_i^{a-1/2}$ and applying
Cauchy's inequality gives $|T_1|^2\le N\sum_i w_i^{q-1}-T_0^2$.
For $0\le b\le1$ convexity of $\sum_iw_i^b$ and its values at
$0,1/2,1$ give $N-\sum_iw_i^b\ge\min(b,1-b)Q$.
Thus, using $N^2-T_0^2\ge N(N-T_0)$, the coefficient of $NQ$ in the lower bound for $ND-F(Z)$ is at least
\[
 (A-B_1)(1-a)+B_1\min(q-1,2-q).
\]
Divided by $2-q$ this has positive limits at both endpoints and
is positive in between. The same holds for the coefficient of
$R$ after division. We can take $c_0$ to be the smaller minimum
of these two continuous extensions on $[1,2]$. This proves \eqref{plus:deficit}.

To see the integer obstruction, let $\zeta_*$ be the phase of $T_3$
(or one if $T_3=0$), and choose for each $\zeta_i$ a nearest cube
root $e_i$ of $\zeta_*$. Then $|e_i-\zeta_i|\le|\zeta_*-\zeta_i^3|/2$,
since at angular distance $|\delta|\le\pi/3$ the identity
$\sin(3\delta/2)=(1+2\cos\delta)\sin(\delta/2)$ applies.
By $\sum_iw_i \zeta_i=0$,
\begin{equation}\label{plus:roundgap}
 \left|\sum_i e_i\right|
 \le \sum_i|1-w_i|+\sum_iw_i^a|e_i-\zeta_i|
 \le 2\sqrt{NQ}+\sqrt{R/2}.
\end{equation}
For the first inequality insert $w_i^a e_i,w_i^a \zeta_i$ and use
that $w_i^a$ lies between $1$ and $w_i$. For the second use
Cauchy's inequality and $\sum_i w_i^a|\zeta_*-\zeta_i^3|^2=2(T_0-|T_3|)$.
The square on the left is half the sum of the three squared
differences of the root counts. It is at least one for $3\nmid N$.
Thus in these cases $ND-f_*\ge(2c_0/9)(2-q)$, a strict quantitative
improvement on the continuous bound.

When $3\mid N$, the balanced lift at $\xi=1$ has inner products
$-1/D$ within groups and $2^{1-q}/D$ between them. Its energy
is $ND^{1-p}$ by counting. Equality forces $Q=R=0$, hence three
equally frequent directions. Proposition~\ref{plus:threeprop}
gives uniqueness, proving part 1.

\subsection{The cost of rounding}

Consider a sequence with $p>2$ and $p/N\to0$. Then $N\to\infty$.
All constants in the following estimates are absolute.

We first show that
\begin{equation}\label{plus:order}
 0\le ND-f_*=O\big(p(2-q)\big).
\end{equation}
Take balanced sizes and write $\nu_i=n_i/N$ for $i=1,2,3$,
with $\nu=(\nu_1,\nu_2,\nu_3)$.
In \eqref{plus:cost} take trial squared heights $(A/\nu_i-1)/D$,
so the within-group products are all $-1/D$. These heights are
admissible for large $N$ since $\nu_i<A$ and $n_i\ge1$.
For this trial the energy multiplied by $D^p/N^2$ is
$J_p(\nu)-1/N$, where
\[
 J_p(\nu)=\sum_i \nu_i^2+\sum_{i\ne j}\nu_i \nu_j
            \big((A/\nu_i-1)(A/\nu_j-1)\big)^{p/2}.
\]
At $\nu_*=(1/3,1/3,1/3)$ we have $J_p(\nu_*)=A$, using
$(2^{1-q})^p=2^{-q}$. The first variation on $\sum_i \nu_i=1$
vanishes by symmetry. On the segment from $\nu_*$ to $\nu$ the
second derivatives along this plane are $O(p(p-2))$.
For $2\le p\le3$, this follows by differentiating in $p$ on
a fixed compact neighborhood of $\nu_*$ in the plane, since
$J_2(\nu)=\sum_i \nu_i^2+\sum_{i\ne j}(1/2-\nu_i)(1/2-\nu_j)=1/2$ there.
For $p\ge3$ the logarithms of $A/\nu_i-1$ have bounded first and
second derivatives in $\nu_i$. They are bounded above by a constant times $1/N$
because $3A-1\le1$ and $|\nu_i-1/3|\le1/N$. Differentiating
the exponentials twice therefore costs $O(p^2 e^{O(p/N)})$.

Taylor's formula now gives
\[
 1\le\frac{M_p(d)}{ND^{1-p}}=
 \left(\frac{ND}{f_*}\right)^{p-1}
 \le 1+O\big(p(p-2)/N^2\big),
\]
since $A-1/N$ is bounded away from zero. The tangent of
$x^{p-1}$ at one and $2-q=(p-2)/(p-1)$ give \eqref{plus:order}.

\subsection{From the projection to the minimizing plane coordinates}

By \eqref{plus:deficit} and \eqref{plus:order},
$NQ+R=O(p)=o(N)$. Hence $w_i=1+o(1)$ uniformly and $T_0\sim N$.
Also $T_0-|T_3|=o(1)$, so all $|\zeta_i-e_i|=o(1)$ uniformly by the
sum of squares in the proof of \eqref{plus:roundgap}. That inequality
gives all three counts equal to $N/3+o(N)$.
After a rotation and signs, the rows of $Z$ are thus uniformly
close to the three unit vectors at angles $0,\pi/3,2\pi/3$.

We need the same assertion for $Y=Z C^{1/2}$. Write
$W=Z(C-\mathrm{Id}_2)Z^\top$. On $[-4,4]$ the second derivative
of $|t|^q$ is at least $(q-1)/4$ off zero, and its first derivative
is continuous at zero. The corresponding quadratic lower Taylor
bound holds across zero by integration. Both $YY^\top$ and $ZZ^\top$
have entries in that interval for large $N$, since $\tr C=2$
and $w_i\to1$ uniformly. The first variation towards $ZZ^\top$
is nonnegative by the minimizing property of $C$. Hence
\[
 F(Z)-f_*\ge\frac{q-1}8\sum_{i\ne j}W_{ij}^2 .
\]
Writing $\|H\|_{\rm F}^2$ for the sum of the squared entries of a
matrix $H$, we have $\|W\|_{\rm F}^2=(N^2/4)\|C-\mathrm{Id}_2\|_{\rm F}^2$
by $Z^\top Z=(N/2)\mathrm{Id}_2$. The diagonal contributes at most
$\sum_i w_i^2\|C-\mathrm{Id}_2\|_{\rm F}^2$. Thus
$\|C-\mathrm{Id}_2\|_{\rm F}=O(p/N)=o(1)$ by \eqref{plus:order}
and $q-1=1/(p-1)$. This proves the assertion for $Y$.

\subsection{Why each cluster occupies one line}

Pass to a subsequence with $q\to q_0\in[1,2]$. Write
$\alpha_j=j\pi/3$ for $j=0,1,2$. In \eqref{plus:row} the radii
are $1+o(1)$ uniformly. Every $\theta_i$ is a zero of
\[
 g(t)=N^{-1}\sum_i r_i^q K_q(t-\theta_i).
\]
The difficulty at $q_0=2$ is that the limiting function vanishes
identically. To retain its first nonzero variation, put
\[
 H_q(t)=\frac{K_q(t)-K_2(t)}{2-q},\qquad
 H_2(t)=-\sin t\cos t\log|\cos t|.
\]
In neighborhoods of the differences $\alpha_j-\alpha_k$ all
cosines are bounded away from zero. There the functions $H_q$
and their first derivatives extend continuously to $1\le q\le2$
by differentiation in $q$, with the formula for $K_q$ also used
at $q=1$. Near the three centers we have
\[
 \frac{g(t)}{2-q}=a_N\sin(2t)+b_N\cos(2t)
     +N^{-1}\sum_i r_i^q H_q(t-\theta_i),
\]
where the first two terms collect $K_2(t-\theta_i)/(2-q)$ with
the same weights, since $K_2(t)=\sin(2t)/2$.
The last sum and its derivative converge uniformly there to
$h(t)=\frac13\sum_{j=0}^2 H_{q_0}(t-\alpha_j)$ and its derivative.
Oddness and $\pi$-periodicity give $h(\alpha_j)=0$.
Evaluate at a row angle from each of the first two clusters.
The two equations for $a_N,b_N$ have a limiting coefficient
matrix with determinant $-\sin(2\pi/3)\ne0$. Thus both
coefficients tend to zero.

At every center the derivative of $h$ is strictly positive.
Indeed $K_q'(t)=|\cos t|^{q-2}(1-q\sin^2t)$ there and at the
other center differences. With $b=2-q_0$ this gives
\[
 h'(\alpha_j)=\frac{1-2^b(1-3b/2)}{3b},
\]
with limit $(3/2-\log 2)/3$ at zero. For $b>0$ use
$2^{-b}\ge1-b\log2>1-3b/2$.
Consequently $g$ is strictly increasing on a fixed small interval
about each center for all sufficiently large indices. Each cluster
contains only one angle. Proposition~\ref{plus:threeprop} now
gives the balanced lift and uniqueness. A sequence of counterexamples
could not have had such a subsequence.

\section{A comparison valid in every dimension}\label{plus:high}

We prove part 3 of Theorem~\ref{plus:main}. Throughout this section
write $N=3k+r$ with $r=1,2$, $k\ge1$, and put $m=2k+r-1$.
A nonzero relation supported on at most $m$ labels gives
\begin{equation}\label{plus:short}
 \E_p(X)\ge m(m-1)^{1-p}.
\end{equation}
Indeed the Gram matrix on $m$ labels containing the support has
rank at most $m-1$. Its off-diagonal sum of squares is at least
$m/(m-1)$ by the trace bound. Apply Jensen's inequality to the
$m(m-1)$ squared products.

\paragraph{The comparison.}
We will construct a real symmetric matrix $T$ of order $N$ with
diagonal one, entries in $[-1,1]$ and a double top eigenvalue
$\lambda$ satisfying
\begin{equation}\label{large:lambda}
 \lambda>m+b,\qquad b=
 \begin{cases}1/3&r=1,\\ (k+1)/(14k)&r=2.\end{cases}
\end{equation}
Then $(\lambda\mathrm{Id}_N-T)/(\lambda-1)$ is an admissible
Gram matrix. Its energy is at most $N(N-1)(\lambda-1)^{-p}$.
To beat $H$ times the bound in \eqref{plus:short} it suffices that
\begin{equation}\label{large:compare}
 \frac{pb}{m-1+b}>
 \log\frac{N(N-1)}{H m(m-1)},
\end{equation}
since $\log(1+x)>x/(1+x)$ for $x>0$ by integration.

For $r=1$, $p\ge3N$ and $H=1$ this holds since the left side
is $(3k+1)/(2k-2/3)$ or larger. For $k\ge2$ the ratio in the
logarithm is at most four and $\log 4<3/2$. For $k=1$ use $\log6<3$.
For $r=2$ the right side is at most $\log(9/(4H))+1/(2k)$,
by expanding $N(N-1)/(m(m-1))\le(9/4)(1+1/(2k))$.
This proves \eqref{large:compare} both for $p\ge8N$ with $H=1$
and for $p\ge3N$ with $H=32/(3+\sqrt2)^2$. Indeed
\[
 \frac{3(3k+2)(k+1)}{28k^2+k+1}>
 \frac9{28}+\frac1{2k}
\]
by $19k^2+145k-14>0$. Use $\log(9/4)<6/7$ and
$\log(9(3+\sqrt2)^2/128)<9/28$. Both follow from
$e^x>1+x+x^2/2+x^3/6$ for $x>0$ and $\sqrt2<1.415$.

In any three-group lift the two smallest groups have at most $m$
labels and carry a nonzero relation by dimension. For $r=2$ we need
the stronger factor $H$ just given to exclude lifts already at
$3N$. By Proposition~\ref{plus:threeprop} it suffices to treat
sizes $k,k+1,k+1$. Each of the two sets of $m$ labels obtained
by omitting a large group carries a nonzero relation. Let $c_{ij}$ count
how many of these two sets contain both $i$ and $j$. Thus
$\sum_{i\ne j}c_{ij}|G_{ij}|^2\ge2m/(m-1)$. Put $u=2/(p-2)$
and $\beta=k(k-1)/(m(m-1))$. Since the intersection has $k$
labels, $\sum_{i\ne j}c_{ij}^{1+u}=2m(m-1)[1+\beta(2^u-1)]$.
H\"older with exponents $p/2,1+u$ now gives
\[
 \E_p(X)\ge 2m(m-1)^{1-p}[1+\beta(2^u-1)]^{-1/u}.
\]
For $p\ge3N$, $u\le1/2$ and $\beta<1/4$. The power mean of
one and two with weights $1-\beta,\beta$ is at most
$((3+\sqrt2)/4)^2$ by concavity of $x^{2u}$. This gives $H$.

\paragraph{Construction of the trial matrix.}
Let $a=k+r-2$ and choose the unique $s>0$ satisfying
\[
 y:=\sqrt{s(2+s/k)}=r-\frac{k-1}{2k}s .
\]
The left side increases from zero to infinity and the right side
is nonincreasing. In particular $0<y\le2$. Use three groups
of sizes $a,k,k$, with entries one within and minus one between.
Give two further labels mutual entry one and respective entries
$(1,-1,y-1)$ and $(1,y-1,-1)$ to the groups.
The candidate eigenvalue is $\lambda=2k+s$.

Use normalized group indicators and the last two coordinates.
The matrix kills within-group differences. Under simultaneous
interchange of the two equal groups and of the last two labels
the antisymmetric and symmetric blocks are respectively
\[
 \begin{pmatrix}2k&-\sqrt k\,y\\-\sqrt k\,y&0\end{pmatrix},
 \qquad
 \begin{pmatrix}
 a&-\sqrt{2ak}&\sqrt{2a}\\
 -\sqrt{2ak}&0&\sqrt k(y-2)\\
 \sqrt{2a}&\sqrt k(y-2)&2
 \end{pmatrix}.
\]
For $a=0$ the padded zero coordinate is immaterial.
The first block has top eigenvalue $\lambda$ since $ky^2=s\lambda$.
Using this identity in the characteristic polynomial of the second
block at $\lambda$ gives
$2\lambda[(k-1)\lambda-2k(a+1-y)]=0$ by expansion.
Its leading two-by-two block has top eigenvalue at most $2k$,
as $2k(2k-a)\ge2ak$. Thus no second eigenvalue of the symmetric
block can exceed $2k$, by restriction to the first two coordinates.

Finally, for $r=1$ test $s=1/3$ in the defining equation.
The square of the right side exceeds that of the left by
$(1+6/k+1/k^2)/36$. For $r=2$ test $s=1+b$.
Writing the right side as $3/2+(-b+(1+b)/k)/2$ and retaining
only the constant and linear terms in its square gives a difference
of at least $[(1+b)(1/2-b)-1/4]/k>0$ since $b\le1/7$.
This proves \eqref{large:lambda} and completes the comparison.

\section{The transition on the scale of \texorpdfstring{$N$}{N}}\label{scale}

We now prove part 2 of Theorem~\ref{plus:main} in the remaining
range and establish the bound on the number of directions.
We also compute the constant term in the expansion of
$(N/M_p(d))^{1/(p-1)}$ throughout this transition. The three coordinates in the next formula record
how the $N$ rows are distributed among three lines. A row can
contribute to two coordinates, but at most two rows need to do so.

In this section let $N=3k+r$ with fixed $r\in\{1,2\}$.
Let $\mathcal W$ be the triangle of triples $w=(w_1,w_2,w_3)$
with $w_j\ge0$ and $\sum_jw_j=1$. Put $0\log0=0$ and define
\[
 \Psi(w)=\frac23\log(3/2)+
 \frac16\sum_{j=1}^3\big[(1-w_j)\log(1-w_j)+2w_j\log w_j\big].
\]
For $\gamma\ge0$ and $h\in\R^3$ set
\[
 \begin{aligned}
 J_\gamma(h)&=\max_{w\in\mathcal W}\{w\cdot h-\gamma\Psi(w)\},\\
 B_r(\gamma)&=\min_{0\le t,s\le1}
 J_\gamma\big(r-t^2-s^2,\,2t-t^2,\,2s-s^2\big).
 \end{aligned}
\]
The extrema exist by continuity and compactness.

\begin{theorem}\label{scale:limit}
If $N\to\infty$ and $N/(p-1)\to\gamma\in[0,\infty)$, then
\begin{equation}\label{scale:answer}
 \left(\frac{N}{M_p(d)}\right)^{1/(p-1)}
 =2k+r-1-B_r(\gamma)+o(1).
\end{equation}
In particular, if $\mu_N=\min_X\max_{i\ne j}|G_{ij}|$, then
\[
 \mu_{3k+1}^{-1}=2k+5-4\sqrt2+o(1),\qquad
 \mu_{3k+2}^{-1}=2k+7-4\sqrt3+o(1).
\]
\end{theorem}

Bukh and Cox~\cite[Theorems~2 and~3]{bc} give
$\mu_N^{-1}\le2N/3-1$, with equality for $3\mid N$.
The last two formulas give the constant term for the other
residues. They follow from \eqref{scale:answer} and the evaluation
of $B_r(0)$ below. Indeed take $p=N^3$ in
$\mu_N^p\le M_p(d)\le N(N-1)\mu_N^p$. The trace bound gives
$\mu_N^2\ge 2/(d(N-1))$, so the difference between the left
side of \eqref{scale:answer} and $\mu_N^{-1}$ is
$O(N\log N/p)=o(1)$.

\paragraph{Plan of the proof.}
By Theorem~\ref{plus:critical} the left side of \eqref{scale:answer}
is $f_*/N$. For every $Z^\top Z=(N/2)\mathrm{Id}_2$ one has
\begin{equation}\label{scale:maximin}
 \min_{\substack{C\succeq0\\\tr C=2}}F(ZC^{1/2})\le f_* ,
\end{equation}
with equality for every minimizing plane of relations. Here
$C\succeq0$ means real symmetric positive semidefinite.
Indeed the differentiation towards a rank-one matrix in the proof
of Theorem~\ref{plus:critical} works on any plane if the minimum
is positive, and a zero minimum needs no argument.

We first solve an auxiliary problem on a hexagon. We then show
how \eqref{scale:maximin} leads to that problem by expanding the
absolute products near three equally spaced lines. In this step
we keep the error from each individual row. Equality in the
resulting estimate will control even the rows that stay far from
the three lines.

\subsection{How many rows can lie between vertices?}

Let $v_1,v_2,v_3$ be the unit vectors at angles $0,2\pi/3,4\pi/3$,
and let $v_j^\perp$ be $v_j$ rotated through $\pi/2$.
Write $\mathcal H$ for the convex hull of $\{\pm v_1,\pm v_2,\pm v_3\}$.
For $u\in\mathcal H$ define the triple
\[
 \ell_j(u)=1-\tfrac43(u\cdot v_j^\perp)^2,\quad 1\le j\le3 .
\]
Thus $\ell(\pm v_j)$ is the $j$th coordinate vector, denoted by
$e_j$, and all entries are nonnegative by the vertex bounds.
A point on the edge from $v_a$ to $-v_b$, $a\ne b$, gives
\begin{equation}\label{scale:edge}
 \ell((1-t)v_a-tv_b)=(1-t^2)e_a+(2t-t^2)e_b
 \qquad(0\le t\le1).
\end{equation}
This follows by taking the three scalar products. We call such a
contribution with $0<t<1$ a split, including the opposite edge.
Let $\mathbf1=(1,1,1)$.

\begin{lemma}\label{scale:loads}
Among $u_1,\ldots,u_N\in\mathcal H$ the minimum of
$J_\gamma(h)$ for $h=\sum_i\ell(u_i)-k\mathbf1$ is $B_r(\gamma)$.
If $\gamma=0$, all minimizing triples have three equal entries,
given by
\[
 B_1(0)=4\sqrt2-5,\qquad B_2(0)=4\sqrt3-6 .
\]
In this case every minimizer has two splits on different pairs
of coordinates. If $\gamma\ge 6/\log 18$ for $r=1$, or
$\gamma\ge6/\log(27/2)$ for $r=2$, only vertices with balanced
multiplicities minimize.
\end{lemma}

\begin{proof}
Moving any interior point radially to the boundary decreases
at least one coordinate of $\ell$ and increases none. At the
origin choose any ray. With three splits, move their parameters
in a nonzero direction killing the derivatives of the first two
coordinates of $h$. Choose its sign to make the first
variation of $h_3$ nonpositive. Continue to the
first endpoint. All three coordinates are concave quadratics
or affine along the segment, so none increases, and at least one
decreases strictly. Two splits on the same pair are reduced in
the same way by killing one derivative and choosing the sign of
the other. Thus we may retain at most two splits on distinct pairs.

We detail why the integer counts now give just the square in
the definition of $B_r$. After sorting $h$ in decreasing order, we can use pairwise
interchanges to arrange a maximizing $w$ in the same order. Hence decreasing any or all of the three initial
partial sums of the sorted triple, with none increasing, cannot
increase $J_\gamma$, by summation by parts. For $\gamma>0$ a
strict decrease of the total then strictly decreases $J_\gamma$.
Indeed the maximizing $w$ for the new triple has positive entries,
since moving towards $\mathbf1/3$ from a boundary point gives
$\Psi$ right derivative $-\infty$. It is unique by strict convexity
of $\Psi$.

The integer part of $h$ from the vertices, after subtracting
$k\mathbf1$, has sum $r$ minus the number of splits. The full
sum is at least $r$ since each split adds $1+2t(1-t)$.
For $r=1$ a largest entry at least one allows replacement by
$(1,0,0)$, since the largest two sum to at least one.
Otherwise the integer parts are nonpositive. With one split
they are all zero. With two they are $(-1,0,0)$ up to order.
If the position with $-1$ occurs in only one split, replace that
split by a unit at this position. The minimum rises from a
negative value to zero, the maximum does not increase and the
total drops. Thus both splits may be taken from the position
with $-1$ to the other two.

For $r=2$ a smallest entry at most zero allows replacement by
$(1,1,0)$. Otherwise one split requires integer parts $(1,0,0)$
and must join the two zeros. With two splits either the integer
parts vanish or the common position has $-1$ and the others have
$1,0$. Indeed a position occurring once receives less than one.
In the latter case replace the split joining $-1$ to $1$ by a
unit at the former position. This increases that entry to a
number below one and decreases the other to one, lowering the
total without increasing the maximum or decreasing the minimum.

In both cases the remaining triples, up to permutations, have the
form in $B_r$. Conversely use $k+r-2,k,k$ copies of the three
vertices and two edges from the first vertex, allowing endpoints.
This realizes the whole square.

When $\gamma=0$ the objective is the largest entry. For $r=1$
put $u=\sqrt2-1$. The candidate common value is
$1-2u^2=2u-u^2<3/4$. With this cap the integer parts are
nonpositive and a split joining two zeros is impossible, since
one contribution is at least $3/4$. Thus two splits must issue
from the position with $-1$. Their parameters are at most $u$,
and the first entry forces both to equal $u$. For $r=2$ put
$v=2-\sqrt3$. The proposed cap $1-v^2=2(2v-v^2)<1$ forces two
splits and zero integer parts. Orient both towards the common
position. Each parameter is at least $v$, so both equal $v$ by
the cap there. In either case every coordinate saturates the
cap. This excludes any earlier strict coordinate decrease and
proves the equality assertions.

Finally let $\gamma>0$. At the balanced integer triple of zeros
and ones of sum $r$, let $R$ be the ratio of the largest to the
smallest maximizing weight. Symmetry and differentiation give
\[
 \frac6\gamma=\log\left(R^2\frac{1-w_{\min}}{1-w_{\max}}\right),
 \qquad w_{\min}=\frac1{rR+3-r},\quad w_{\max}=Rw_{\min}.
\]
Indeed the derivative of the summand in $6\Psi$ is
$1+2\log w_j-\log(1-w_j)$. The argument of the logarithm
increases with $R$ and at $R=3$ equals $18$ or $27/2$.
Thus $R\le3$ in the stated ranges. Orient each split so
$t\le1/2$ and round it to $e_a$ in \eqref{scale:edge}.
Permute the balanced test weights to put the large weights at
the $r$ largest rounded entries. These entries sum to at least
$r$ by integrality. Undoing a rounding increases the linear test
by
\[
 (2t-t^2)w_b-t^2w_a\ge t^2(3w_{\min}-w_{\max})\ge0 .
\]
Equality with a split requires $R=3$, $t=1/2$ and transfer
from a large to a small weight. In any equality case the sum on
the large weights was exactly $r$ before undoing the rounding.
The same test weights must maximize for the original triple and
for the aligned balanced triple. Their derivative equations force
the two triples to differ by a constant vector. A split would
raise the total while lowering the sum on the large weights,
which is impossible. Without splits the constant is zero.
\end{proof}

\subsection{Expansion around three lines}

We give a common calculation for the upper and lower bounds.
Write $C$ for a symmetric matrix of trace two. There is a unique
real triple $w$ of sum one such that
\begin{equation}\label{scale:coordinates}
 C=C(w)=2\sum_{j=1}^3 w_j v_j^\perp(v_j^\perp)^\top .
\end{equation}
Indeed for distinct $a,b,c$ we have
$v_a^\top C v_b=-3w_c/2$ and $v_a^\top C v_a=3(1-w_a)/2$
by direct calculation, so the map is injective between affine
planes. In particular $w\in\mathcal W$ gives $C\succeq0$, and
$\mathcal W$ describes exactly the forms with nonpositive cross
products. Write $|u|_C^2=u^\top C u$.

Consider any sequence $Z^\top Z=(N/2)\mathrm{Id}_2$ whose rows,
written as transposed vectors $z_i$, have assignments
$a_i\in\{1,2,3\}$ with
\begin{equation}\label{scale:close}
 \eta_i=z_i-v_{a_i},\qquad \sum_i\|\eta_i\|^2=O(1).
\end{equation}
Let $n_j$ be the three counts, $\delta_j=n_j-N/3$,
$S_j=\sum_{a_i=j} z_i=(N/3)v_j+s_j$, and $S=\sum_j S_j$.
Then $\delta_j=O(\sqrt N)$ and $s_j=O(\sqrt N)$.
Indeed expanding $Z^\top Z$ gives
$\sum_j\delta_jv_jv_j^\top=O(\sqrt N)$ by Cauchy--Schwarz
and $\sum_jv_jv_j^\top=(3/2)\mathrm{Id}_2$. The three outer
products are independent by \eqref{scale:coordinates}, or by
rotation through $\pi/2$.

Set $I=\{i:\|\eta_i\|>N^{-1/10}\}$, so $|I|=O(N^{1/5})$.
Allow $u_i\in\mathcal H$ for $i\in I$ and require $u_i=v_{a_i}$
elsewhere. Write $U=(u_i)_{i=1}^N$ for these choices. For
$C=C(w)\succeq0$ put
\[
 \begin{aligned}
 D_N(C)&=\frac{F(ZC^{1/2})}{N}-\frac{2N}3+1,\\
 P_N(C)&=\frac23\left(\max_U\sum_i
 (2u_i^\top C z_i-|z_i|_C^2)-N\right)
 +\frac{2\sum_j|s_j|_C^2-|S|_C^2}{N}.
 \end{aligned}
\]

\begin{lemma}\label{scale:expand}
Suppose $N/(p-1)\to\gamma<\infty$ and \eqref{scale:close} holds.
Along $C_N\succeq0$ of trace two tending to $C(w)$ with
$w\in\mathcal W$,
\[
 D_N(C_N)\ge P_N(C_N)+\gamma\Psi(w)+o(1).
\]
Equality up to $o(1)$ holds when $w$ is interior to $\mathcal W$.
If $C_N$ minimizes $D_N$ over positive semidefinite forms of
trace two, every limit is of the form $C(w)$ with $w\in\mathcal W$.
\end{lemma}

\begin{proof}
First replace the power $q$ by one. Uniformly for bounded $x\ge0$,
\[
 x^q=x+(q-1)x\log x+O((q-1)^2),
\]
since $x^\xi\log^2x$ is bounded for $1\le\xi\le2$ on such intervals.
All rows are bounded. Outside $I$ the convergence to the assigned
vertices is uniform and $n_j/N\to1/3$. Thus for any limit $C$ the
leading term of $F(ZC_N^{1/2})/N^2$ is
$\frac19\sum_{a,b}|v_a^\top C v_b|$. This is at least $2/3$,
with equality exactly for $w\in\mathcal W$, by the diagonal and
cross products in \eqref{scale:coordinates}. Comparison with the
identity proves the assertion about minimizing forms. For a limit
in the triangle the logarithmic term in $D_N$ tends to
$\gamma\Psi(w)$ by the same averaging, since
$\frac19\sum_{a,b}|v_a^\top C v_b|\log|v_a^\top C v_b|=\Psi(w)$.
The remainder in $D_N$ is $O(N(q-1)^2)=o(1)$.

For the first powers abbreviate $C_N$ by $C$ in the computation.
Include the diagonal, whose sum is $N$. Initially take sign plus
within assignments and minus between them. The signed sum is
\[
 2\sum_j|S_j|_C^2-|S|_C^2
 =\frac{2N^2}3+\frac{4N}3\sum_jv_j^\top C s_j
       +2\sum_j|s_j|_C^2-|S|_C^2.
\]
Here $2\sum_jv_j^\top C s_j=\sum_i(2v_{a_i}^\top C z_i-|z_i|_C^2)-N$
by $\sum_i|z_i|_C^2=N$. The signs among indices outside $I$ give
a lower bound, exact eventually for an interior limit. Terms with
both indices in $I$ cost only $O(|I|^2)=o(N)$ to correct.

For $i\in I$, replacing the other rows outside $I$ by $N/3$
copies of each vertex in the correction costs $O(\sqrt N+|I|)$
by the count bounds, $\sum_j\|\eta_j\|=O(\sqrt N)$ and the
Lipschitz inequality for absolute values. This error summed over
$I$ is $o(N)$. Counting both orders, we obtain the following
correction for row $i$ up to this error.
\[
 \frac{2N}3\left(\sum_j|v_j^\top C z_i|-2v_{a_i}^\top C z_i\right)
 =\frac{4N}3\left(\max_{u\in\mathcal H}u^\top C z_i-v_{a_i}^\top C z_i\right).
\]
Indeed three real numbers of sum zero have absolute sum twice
their largest modulus. Dividing by $N$ gives the asserted formula.
\end{proof}

\subsection{Proof of Theorem~\ref{scale:limit}}

We first obtain the lower bound for $f_*/N$. Choose $u_i$ realizing
$B_r(\gamma)$ by the two edges and $N-2$ vertices in
Lemma~\ref{scale:loads}. Replace each endpoint $-v_j$ by $v_j$,
which preserves $\ell(u_i)$ and $u_i u_i^\top$. Put
\[
 z_i=\left(\frac2N\sum_j u_j u_j^\top\right)^{-1/2}u_i .
\]
The multiplier is $\mathrm{Id}_2+O(1/N)$ by the vertex counts
and the spectral theorem. Assign the vertices to themselves,
the two other points arbitrarily if they are not vertices. Then
$s_j=O(1)$ and the chosen $U$ is allowed for large $N$. For all
$C=C(w)$ the identity
\begin{equation}\label{scale:square}
 \frac23\left(\sum_i(2u_i^\top C z_i-|z_i|_C^2)-N\right)
 =\frac r3-w\cdot h-\frac23\sum_i|z_i-u_i|_C^2,
 \qquad h=\sum_i\ell(u_i)-k\mathbf1
\end{equation}
follows by completing squares and using
$|u|_C^2=\tfrac32(1-w\cdot\ell(u))$.
Apply Lemma~\ref{scale:expand} to a minimizing form, taking a
convergent subsequence. The squared errors sum to $O(1/N)$.
By \eqref{scale:maximin} this gives
\begin{equation}\label{scale:lower}
 f_*/N-2N/3+1\ge r/3-B_r(\gamma)+o(1).
\end{equation}

For the opposite bound take $Z$ from the plane of relations
of any minimizer as in Section~\ref{plus:loc}. In that section's notation
$ND-f_*=O(N)$ by \eqref{scale:lower} and $q=1+O(1/N)$.
Thus $Q=O(1)$ and $R=O(N)$ by \eqref{plus:deficit}. This gives
\eqref{scale:close} after signs and rotation. In detail, only
$O(1)$ rows have length below $1/2$, and all lengths are bounded.
The other rows have weights $\|z_i\|^q$ bounded below in the
estimate following \eqref{plus:roundgap}. Since $T_0$ is of
order $N$, we have $T_0-|T_3|=O(1)$, so the sum of squared
distances of the doubled phases to the chosen roots is bounded.
For angular differences at most $\pi/2$ doubling the angle does
not decrease chord length. Together with $Q=O(1)$ this proves
the assertion. Signs preserve the absolute products.
Rotate the rows further to minimize the sum in \eqref{scale:close}
with these assignments fixed. A rotation of $Z$ conjugates the
minimizing form by the corresponding orthogonal matrix and
preserves all absolute products of $Y$.

\paragraph{Removing a common displacement.}
We claim that $\delta_j=O(1)$ and $s_j=S/3+O(1)$.
For a fixed interior $w$, the first term of $P_N(C(w))$ is
$\frac23\sum_j\delta_j|v_j|_{C(w)}^2+O(1)$.
Indeed with $u_i=v_{a_i}$ this follows by completing squares.
Only $O(1)$ rows can improve that choice since $v_{a_i}$ is the
unique maximizing vertex at $z_i=v_{a_i}$ for an interior $w$,
with a fixed positive margin. The last term of $P_N$ is bounded.
By Lemma~\ref{scale:expand} and \eqref{scale:lower},
$-\sum_j w_j\delta_j$ is bounded below for each such $w$.
Testing $w=(\mathbf1+e_j)/4$ and using $\sum_j\delta_j=0$
bounds all three deviations.

Expanding $Z^\top Z$ now shows that the symmetric part of
$\sum_j s_jv_j^\top$ is bounded, using \eqref{scale:close}.
The skew part vanishes by differentiation in the rotation just
chosen. Since $v_3=-v_1-v_2$, both $s_1-s_3$ and $s_2-s_3$ are
bounded. Consequently, uniformly on bounded forms of trace two,
\[
 \frac{2\sum_j|s_j|_C^2-|S|_C^2}{N}
 =-\frac{|S|_C^2}{3N}+O(1/N).
\]

\paragraph{Choosing the points of the hexagon.}
Define a nonnegative triple of errors by
\[
 b_j(U)=\frac43\sum_i\big((z_i-u_i)\cdot v_j^\perp\big)^2
           +\frac{2}{3N}(S\cdot v_j^\perp)^2,\qquad
 h(U)=\sum_i\ell(u_i)-k\mathbf1 .
\]
Equations \eqref{scale:coordinates} and \eqref{scale:square}
give
\[
 P_N(C(w))=\frac r3+\max_U\{-w\cdot(h(U)+b(U))\}+O(1/N).
\]
The expression in braces is affine in $w$ for fixed $U$ and
affine in $U$ for fixed $w$, since the quadratic terms cancel. We use
\begin{equation}\label{scale:minimax}
 \min_{w\in\mathcal W}\left[\gamma\Psi(w)
           +\max_U\{-w\cdot(h(U)+b(U))\}\right]
 =-\min_U J_\gamma(h(U)+b(U)).
\end{equation}
Here is a direct proof. For $\gamma>0$ the minimum on the left
is interior since the maximum is piecewise linear with finitely
many pieces, obtained by vertex choices. At a minimum the convex
hull of the gradients of the active pieces, including the common
term $\gamma\Psi$ and restricted to the plane of the triangle,
contains zero. Otherwise the negative of its nearest point to zero
is a strict descent direction for every active piece, by taking
the derivative of squared distance on line segments in the hull.
The corresponding convex combination of vertex choices gives
one allowed $U$ for which this $w$ minimizes the convex function
and attains the same value. This proves equality, since exchanging
a minimum and a maximum gives the reverse bound by pointwise comparison.
Continuity on compact sets extends the identity to $\gamma=0$.

We may use the left side of \eqref{scale:minimax} to bound
$\min_C D_N(C)$ from above with error $o(1)$, after adding $r/3$.
To justify the boundary, first restrict $w$ to
$(1-\epsilon)\mathcal W+\epsilon\mathbf1/3$ for fixed
$0<\epsilon<1$. Lemma~\ref{scale:expand} is uniform there by
subsequence compactness. The restriction increases the minimum
by $O(\epsilon)$ by convexity. Indeed the expression at
$\mathbf1/3$ is bounded above by using
$\max_{u\in\mathcal H}u\cdot z_i\le\|z_i\|$ in $P_N$ and
$2\|z_i\|-\|z_i\|^2\le1$. A uniform lower bound follows by taking
all $u_i=v_{a_i}$, since then $h$ and $b$ are bounded.
Let $\epsilon$ decrease to zero.

Choose a minimizing $U$ on the right of \eqref{scale:minimax}.
We have shown that
\[
 f_*/N-2N/3+1
 \le r/3-J_\gamma(h(U)+b(U))+o(1)
 \le r/3-B_r(\gamma)+o(1)
\]
by monotonicity and Lemma~\ref{scale:loads}. Together with
\eqref{scale:lower} this proves \eqref{scale:answer}.

\subsection{From the limiting problem to exact directions}

We finish the proof of Theorem~\ref{plus:main}. Along the sequence
just studied, we show that all but at most two rows of $Z$ converge
uniformly, up to signs, to the three vertices $v_j$. We also need
the actual minimizing form to stay in the interior of the triangle.
Both facts follow from the equalities in the last estimate.

\paragraph{Rigidity of the triples.}
Use $U$ chosen after \eqref{scale:minimax} and abbreviate
$h=h(U)$, $b=b(U)$. We have
$J_\gamma(h+b)\to B_r(\gamma)$. The coordinates of $h+b$
are bounded above by testing the three unit weights. They are
also bounded below, since
$\sum_j\ell_j(u)=3-2\|u\|^2\ge1$ gives $\sum_jh_j\ge r$ and
$b\ge0$ coordinatewise. Thus $h$ and $b$ are bounded separately.

No coordinatewise reduction of $h+b$ to another feasible triple
can save a fixed positive amount in even one coordinate along a
subsequence. To see this, first discard $b$ and apply the radial
and split reductions of Lemma~\ref{scale:loads}, stopping when at
most two splits on distinct pairs remain. The resulting triple
is bounded above and below as before. Its integer parts range
over finitely many possibilities. Take limits along a subsequence
of fixed integer parts and converging split parameters, allowing
endpoints. Its limit is feasible for all sufficiently large $k$,
by adding $k$ to the integer parts to recover the vertex counts.
It must minimize $J_\gamma$ by continuity and monotonicity.
For $\gamma>0$ any strict increase in a coordinate raises the
value by testing the positive maximizing weights. For $\gamma=0$
all three limiting entries equal the cap, with the same consequence.
This argument applies also if we start with any one of the
permitted reductions before continuing. In particular
\begin{equation}\label{scale:rigid}
 b=o(1),\qquad \sum_i\|z_i-u_i\|^2=o(1),\qquad S=o(\sqrt N),
\end{equation}
by summing the three entries of $b$.

For clarity, a point a fixed distance inside the hexagon would
save a fixed amount under radial projection, by the formula for
$\sum_j\ell_j$. Thus the largest distance to the boundary tends
to zero. Project radially and suppose three points stay away
from the vertices. The reduction of these three splits, with
parameter velocity of Euclidean norm one, runs a distance bounded
below before its first endpoint. The sum of the coordinates falls
by at least twice the squared distance, from the terms $-2t^2$
in the sum for each split. This is impossible. The same argument
applies to two splits on the same pair. After taking a subsequence
and reordering, there are consequently at most two rows with
nonvertex limits, each in the interior of a different edge up to
sign. All other rows approach the vertices uniformly. Indeed one
may first select the three rows farthest from the vertex set and
pass to limits. If Lemma~\ref{scale:loads} allows only balanced
vertices, no nonvertex limit occurs. Indeed the sum of the entries of $h$ tends to $r$ in
the balanced case, since the reduced triples have this limiting
sum and the total saving tends to zero. This forces
$\sum_i(1-\|u_i\|^2)\to0$.

\paragraph{The limiting form.}
Take a subsequence on which $h$ converges to $h^\circ$ and
the actual minimizing forms tend to $C(w^\circ)$, where
$w^\circ\in\mathcal W$ by Lemma~\ref{scale:expand}.
Using just the chosen $U$ in the lower estimate of that lemma
and \eqref{scale:rigid} gives
\[
 r/3-B_r(\gamma)\ge
 r/3-w^\circ\cdot h^\circ+\gamma\Psi(w^\circ)
 \ge r/3-J_\gamma(h^\circ)=r/3-B_r(\gamma).
\]
Thus $w^\circ$ is maximizing, and improving any single term
$u_i^\top C z_i$ in the maximum defining $P_N$ can give only
$o(1)$. In particular if $u_i\to u$ in an open edge, then
$z_i\to u$, the index belongs to $I$ eventually, and
$u^\top C(w^\circ)u=\max_{v\in\mathcal H}v^\top C(w^\circ)u$.
For $u=\pm((1-t)v_a-tv_b)$, $0<t<1$, the two endpoints must
therefore tie. Equivalently,
\begin{equation}\label{scale:tie}
 v_c^\top C(w^\circ)u=0,\qquad t w_a^\circ=(1-t)w_b^\circ,
 \qquad \{a,b,c\}=\{1,2,3\}.
\end{equation}
The second equality follows by differentiating
$|u|_{C(w^\circ)}^2$ along the edge using \eqref{scale:edge}.

For $\gamma>0$ positivity of the weights was proved in
Lemma~\ref{scale:loads}. For $\gamma=0$ we must check that
both splits of the reduced triple really occur as limits of
individual rows. Round all rows approaching vertices to their
nearest signed vertices, retaining the radial projections of the rows with nonvertex
limits.
This can increase any coordinate of $h$ by only $o(1)$ in total.
Indeed first project radially, which only decreases coordinates.
The remaining small split parameters, measured from the nearer
endpoint at $t=0$, have bounded sum since $2t(1-t)\ge t$ for
$t\le1/2$ and the total excess is bounded. Their squares thus
sum to $o(1)$, and \eqref{scale:edge} gives the assertion.
The rounded triple has bounded integer parts after subtraction
of $k\mathbf1$, so a subsequential limit is feasible and still
attains the cap. Lemma~\ref{scale:loads} requires both splits.
The two pairs connect the three indices, and \eqref{scale:tie}
forces all weights positive also in this case.

\paragraph{Counting directions.}
The three limiting vectors $C(w^\circ)^{1/2}v_j$ are nonzero,
pairwise nonparallel and pairwise nonorthogonal. Each has
$N/3+o(N)$ rows of $Y$ approaching it up to sign, by
\eqref{scale:close} and \eqref{scale:rigid}. Each exceptional
limit is perpendicular to just one of the three by
\eqref{scale:tie}, and two exceptions affect different groups.
Choose disjoint small angular intervals modulo $\pi$ around
the three directions, with no perpendicular to a limiting
direction in their closures except for the indicated exceptions.
For large $N$ each interval thus has at most one point of the
form $\theta_i+\pi/2$ modulo $\pi$, called a pole here.

As in \eqref{plus:row}, row angles are zeros of the continuous
function $g(x)=N^{-1}\sum_i r_i^q K_q(x-\theta_i)$.
At the two endpoints of each interval $g'$ is positive eventually.
Indeed $q\to1$, and away from poles $K_q'(x)\to|\cos x|$
uniformly on compact sets. All radii are bounded, and the three
groups have positive limiting radii. An interval without a pole
has $g'>0$ throughout by the same argument.

An interval with one pole contains at most three zeros. To see this,
$g'$ is strictly concave on either side. For $c=|\cos x|>0$,
differentiating $K_q'=q c^q-(q-1)c^{q-2}$ twice gives
\[
 K_q'''=-q^2 c^q-(q-1)(2-q)c^{q-2}
 +(q-1)(1-c^2)c^{q-4}\big[q^2c^2-(2-q)(3-q)\big]<0
\]
when $1<q<6/5$. Here $q^2<(2-q)(3-q)$ in that range.
As the pole is approached, $g'$ tends to $-\infty$ from both sides.
Thus $g$ increases, decreases through the pole by continuity,
and increases again, proving the count. With $j\le2$ exceptional
rows we obtain at most $3+2j+j\le9$ directions including their own.

In the balanced range of Lemma~\ref{scale:loads} there are no
exceptions, so Proposition~\ref{plus:threeprop} gives the unique
orbit. For a sequence with $p/N\to0$ the same conclusion was
proved in Section~\ref{plus:loc}. Any sequence of counterexamples
with $N\to\infty$ would have a subsequence with fixed residue
and $N/(p-1)$ convergent in $[0,\infty]$. The divisible case was
already settled. This proves the uniform assertions of
Theorem~\ref{plus:main}.

\paragraph{Size of the exact planar system.}
For sufficiently large $N$ one can therefore solve
\eqref{plus:system} with at most nine distinct rows after sign
changes. For each choice of positive integer multiplicities
$m_1,\ldots,m_l$ of sum $N$, $l\le9$, use planar vectors
$y_1,\ldots,y_l$ spanning the plane, with $\sum_jm_j\|y_j\|^2=N$.
The row equations become
\[
 \sum_{j=1}^l m_j\operatorname{sgn}(y_i^\top y_j)
 |y_i^\top y_j|^{q-1}y_j
 =\big(f/N+\|y_i\|^{2q-2}\big)y_i .
\]
Expanding the repetitions and removing the diagonal recovers
\eqref{plus:system}, and the converse follows from equal lengths
on each line. This uses at most eighteen real row coordinates
and $f$, independently of $p$ and $N$. The size threshold for
this reduction is not effective.

\section{Five vectors above the quadratic exponent}\label{pent:sec}

We prove that the pentagon constructed by Riley and
\mbox{Okoudjou}~\cite[Section~III]{ro} is globally optimal and
unique up to equivalence.
We choose the basis of relations so that both the off-diagonal
moment and the balance equation use the same weights. An interpolating
polynomial then reduces the problem to two trigonometric inequalities.
The remaining finite check is independent of the exponent.

\begin{theorem}\label{pent:main}
For $N=5$, $p>2$ and $q=p/(p-1)$, put
$x=(3-\sqrt5)/8$, $y=(3+\sqrt5)/8$ and $T=2(x^{q/2}+y^{q/2})$.
Then $M_p(3)=5T^{1-p}$. There is one minimizing orbit.
One representative, with columns indexed modulo five, has Gram
matrix $G$ with diagonal entries one and off-diagonal entries
\[
 G_{ij}=
 \begin{cases}
 y^{(q-1)/2}/T & i-j\equiv\pm1\pmod5,\\
 -x^{(q-1)/2}/T & i-j\equiv\pm2\pmod5 .
 \end{cases}
\]
\end{theorem}

\begin{proof}
Let $X$ minimize the energy. It spans, by the argument in the
introduction. Choose a matrix $Y$ whose columns form a basis of
$\ker X$ and whose rows are
$w_j^{1/q}e_j^\top$, with $e_j$ planar unit vectors, $w_j\ge0$,
$\sum_j w_j=5$ and $\sum_jw_je_je_j^\top=(5/2)\mathrm{Id}_2$.
This is Lewis's normalization~\cite{pentLewis}. Indeed, starting
with any basis matrix, minimize the sum of the $q$th powers of the
row lengths over right multipliers of determinant one. The minimum
exists since the rows span, so a bound on their transformed lengths
bounds the multiplier. Rescale to make the sum five. Differentiating
under right multiplication by $\exp(tB)$ for any symmetric traceless
matrix $B$ shows that the weighted second moment is scalar. A zero
row contributes nothing and its direction can be chosen arbitrarily.

Identify the plane with $\mathbb C$ and put $z_j=e_j^2$.
Thus $\sum_j w_jz_j=0$. Write $t_{ij}=(1+\Re(z_i\bar z_j))/2=(e_i\cdot e_j)^2$.
Since $GY=0$, taking the trace of $GYY^\top$ gives
\[
 U:=\sum_j w_j^{2/q}
   =-\sum_{i\ne j}G_{ij}(w_iw_j)^{1/q}(e_i\cdot e_j).
\]
H\"older's inequality therefore gives
\[
 \left(\sum_j w_j^{2/q}\right)^q
 \le \E_p(X)^{q/p}\sum_{i\ne j}w_iw_jt_{ij}^{q/2}.
\]
We prove below that
\begin{equation}\label{pent:claim}
 \sum_{i\ne j}w_iw_jt_{ij}^{q/2}
 \le 5T\left(\frac15\sum_j w_j^{2/q}\right)^q
\end{equation}
with equality only at equal weights and a regular pentagon of
doubled directions. As $U>0$, cancellation of $U^q$ gives
$\E_p(X)^{q/p}\ge 5^{q-1}/T$, hence $\E_p(X)\ge5T^{1-p}$.

Suppose this bound is attained. Then equality holds in both steps,
so $w_j=1$ for every $j$ and the $z_j$ form a regular pentagon.
A common rotation of the coordinates in the plane of relations
leaves $YY^\top$ unchanged. Choose this rotation and order the
labels so that $z_j=\exp(8\pi\mathrm i j/5)$ for $0\le j\le4$.
Choosing the signs of the square roots gives
$e_j=\exp(4\pi\mathrm i j/5)$. We apply the same permutation
and sign changes to the columns of $X$ as to the rows of $Y$,
preserving $XY=0$ and the orbit of $X$.

Equality in H\"older forces
$G_{ij}=-c\operatorname{sgn}(e_i\cdot e_j)|e_i\cdot e_j|^{q-1}$
for $i\ne j$ and some $c>0$. The trace identity gives
$5=c\sum_{i\ne j}|e_i\cdot e_j|^q=5cT$, so $c=1/T$.
This determines the displayed Gram matrix, since
$\cos(4\pi/5)=-\sqrt y$ and $\cos(8\pi/5)=\sqrt x$.

Conversely, the displayed matrix is circulant. Its eigenvalue
on the real and imaginary parts of $(e_j)_j$ is
$1-2(y^{q/2}+x^{q/2})/T=0$.
On constants its eigenvalue is $1+2(y^{(q-1)/2}-x^{(q-1)/2})/T>0$,
and on the two first harmonics, the real and imaginary parts of
$(\exp(2\pi\mathrm i j/5))_j$, it is
$1+2(\sqrt x\,y^{(q-1)/2}+\sqrt y\,x^{(q-1)/2})/T>0$
by the angle addition formulas. Hence the matrix is positive
semidefinite of rank three. Denote the eigenvalues on constants
and on the first harmonics by $\lambda_0$ and $\lambda_1$.
Since $\lambda_0+2\lambda_1=5$, the normalized Fourier eigenvectors
give the realization
\[
 x_j=\big(\sqrt{1-t_p^2}\cos(2\pi j/5),\,
           \sqrt{1-t_p^2}\sin(2\pi j/5),\,t_p\big)^\top,
 \qquad t_p=\sqrt{\lambda_0/5}.
\]
There are ten ordered pairs at each cyclic distance. Since
$p(q-1)=q$, their energy is $10(y^{q/2}+x^{q/2})/T^p=5T^{1-p}$.
This proves attainment and uniqueness up to equivalence, subject
to \eqref{pent:claim}.

To identify the height in the notation of Riley and
Okoudjou~\cite[Section~III]{ro}, write $c_1,c_2$ for the inner
products at cyclic distances one and two. The realization gives
\[
 c_1=\sqrt x+(1-\sqrt x)t_p^2,\qquad
 c_2=-\sqrt y+(1+\sqrt y)t_p^2 .
\]
The Gram matrix gives
\[
 \rho_p:=-\frac{c_2}{c_1}
 =\left(\frac{x}{y}\right)^{(q-1)/2}
 =\left(\frac{5-\sqrt5}{5+\sqrt5}\right)^{1/(p-1)} .
\]
Solving $c_2+\rho_p c_1=0$ yields
\[
 t_p^2=\frac{\sqrt y-\rho_p\sqrt x}
                 {1+\sqrt y+\rho_p(1-\sqrt x)}
       =\frac{\sqrt5+1-(\sqrt5-1)\rho_p}
              {5+\sqrt5+(5-\sqrt5)\rho_p}.
\]
With $a(p)=\rho_p$ and $b(p)=(\rho_p+1)/(\rho_p-1)$, this gives
their formula $t_p^2=(\sqrt5-b(p))/(\sqrt5-5b(p))$. As $p$
increases from $2$ to infinity, $\rho_p$ increases strictly from
$\sqrt{x/y}$ to $1$. The first quotient decreases strictly in
$\rho_p$, so $t_p$ decreases from $1/\sqrt3$ to $1/\sqrt5$,
with both endpoints understood as limits.
\end{proof}

\subsection{Reduction to two inequalities independent of the exponent}

For the weights and phases of \eqref{pent:claim} write
$S_k=\sum_j w_jz_j^k$ for integers $k\ge0$, $V=\sum_j(w_j-1)^2$.
Thus $S_0=5$, $S_1=0$. We will need the following inequality for each of two choices
of coefficients.
\begin{equation}\label{pent:finite}
 |S_3|^2\le110V+b|S_2|^2+c|S_4|^2+d_5(25-|S_5|^2)+f|S_6|^2 .
\end{equation}
The following table gives the coefficients. Here $\alpha=q/2$
lies in $(1/2,1)$. The endpoints $1/2$ and $1$ are included
only for the limiting comparisons below.
\[
 \begin{array}{c|rrrr}
 \alpha=q/2& b&c&d_5&f\\\hline
 {[1/2,0.65]}&2.82&0.39&0.13&0.05\\
 {[0.65,1]}&3.14&0.335&0.10&0.037
 \end{array}
\]
We also prove strictness in \eqref{pent:finite} unless the weights
are equal and the phases form a regular pentagon. We first deduce \eqref{pent:claim}.

Interpolate $t^\alpha$ by a polynomial $H$ of degree at most four
matching the values at $x,y,1$ and the derivatives at $x,y$.
For $t=(1+\cos v)/2$ write
\[
 H(t)=\sum_{k=0}^4 A_k\cos(kv),\qquad
 H(t)-t^\alpha=(1-\cos(5v))g(t).
\]
At $t=x,y,1$ we define $g$ by continuity, as justified by the
integral representation below. We show that $g$ is convex and that
\begin{equation}\label{pent:bounds}
\begin{gathered}
 5A_0=1+T,\qquad 0<A_3<0.026,\qquad
 1+T(r-1)(2+r)/4>110A_3,\quad r=1/\alpha,\\
 (-A_2,-A_4-g'(1/2)/4,g(1/2),-g'(1/2)/4)
 \ \ge\ A_3(b,c,d_5,f)
\end{gathered}
\end{equation}
componentwise. Use the tangent to $g$ at $1/2$. Summing with
weights $w_iw_j$ and $v=\arg z_i-\arg z_j$ replaces each cosine
of order $k$ by $|S_k|^2$. In particular the product
$(1-\cos(5v))(t-1/2)$ sums to $-(|S_4|^2+|S_6|^2)/4$.
Subtracting the diagonal $5+V$ shows that the left side of
\eqref{pent:claim} is at most
\[
 5T-V+A_3\big[|S_3|^2-b|S_2|^2-c|S_4|^2
                      -d_5(25-|S_5|^2)-f|S_6|^2\big].
\]
The right side of \eqref{pent:claim} is at least $5T$ by Jensen's
inequality, since $2/q=r>1$ and the mean weight is one.
If $V\ge0.65$, the preceding upper bound is strictly below $5T$
because $A_3<0.026$ and $|S_3|\le5$.
For each $i$, the identity $\sum_j(w_j-1)=0$ and Cauchy's
inequality give $(w_i-1)^2\le4(V-(w_i-1)^2)$.
Thus if $V<0.65$ then $|w_i-1|\le\sqrt{4V/5}<0.75$.
In particular all weights in this case are positive.
Taylor's integral remainder gives
\[
 w_i^r\ge1+r(w_i-1)+\tfrac12r(r-1)(w_i-1)^2(2+r)/4.
\]
Indeed, with density $2(1-u)$ on $[0,1]$ the mean of
$(1+u(w_i-1))^{r-2}$ is at least $1+(r-2)(w_i-1)/3$
by the tangent at one. This lower bound is at least $(2+r)/4$.
Summing and using $(1+s)^q\ge1+qs$ for $s\ge0$ and $qr=2$
shows that the right side of \eqref{pent:claim} is at least
$5T+T(r-1)(2+r)V/4$. By \eqref{pent:finite}, the left side is
at most $5T+(110A_3-1)V$. The comparison in \eqref{pent:bounds}
is strict for the coefficients of $V$, so equality requires $V=0$.
In that case equality also requires equality in \eqref{pent:finite},
which forces a regular pentagon. Conversely, direct substitution
shows equality for that pentagon with unit weights.

\paragraph{Proof of \eqref{pent:bounds}.}
Averaging $H$ over the five equally spaced angles gives $5A_0=1+T$.
For the other assertions use
\[
 t^\alpha=C_\alpha\int_0^\infty s^{\alpha-1}\frac{t}{t+s}\,ds ,
 \quad
 C_\alpha=\left(\int_0^\infty\frac{s^{\alpha-1}}{1+s}\,ds\right)^{-1},
\]
by substitution. Here $1/2<\alpha<1$, so the integral defining
$C_\alpha$ converges at both ends. Interpolation commutes with
integration since the
values and first derivatives at the positive nodes are integrable
against this weight. Put $Q(t)=(t-x)^2(t-y)^2(t-1)$, so
$1-\cos(5v)=-512Q(t)$ by the multiple-angle formula.
For $t/(t+s)$ the interpolant is
\[
 1+\frac{s}{Q(-s)}\frac{Q(t)-Q(-s)}{t+s}.
\]
With $D_s=-s/(128Q(-s))>0$, division and expansion in cosines give
\[
 (A_2,A_3,A_4)_s=D_s(-3-16s-16s^2,\,2+4s,\,-1),
 \qquad g_s(t)=\frac{D_s}{4(t+s)}.
\]
Here the subscript denotes the data for this single integrand.
The formula for $g_s$ follows by subtracting $t/(t+s)$ from
the interpolant and using $1-\cos(5v)=-512Q(t)$.
Integration gives $A_3>0$ and a convex $g$, including its endpoint
values by continuity. The four ratios obtained by dividing the left-hand components in the last line of
\eqref{pent:bounds} by $A_3$ are averages with weight
$s^{\alpha-1}D_s(2+4s)$. The first integrand
$(3+16s+16s^2)/(2+4s)$ increases and the other three decrease.
Thus the first ratio increases with $\alpha$ and the others decrease.
Indeed raising $\alpha$ multiplies this weight by an increasing
power of $s$, whose covariance with any increasing function is
nonnegative by averaging the product of their differences at two
independent draws.

For clarity we give arithmetic details of the scalar comparisons.
Use $u=\sqrt x$, $v_0=-\sqrt y$, $X_\alpha=x^\alpha$,
$Y_\alpha=y^\alpha$. Sampling the cosine series and its angular
derivative at the five angles gives
\[
\begin{aligned}
 A_1+A_4&=0.4+0.8(uY_\alpha+v_0X_\alpha),\\
 A_2+A_3&=0.4+0.8(v_0Y_\alpha+uX_\alpha),\\
 A_1-4A_4&=0.8\alpha[(1-u)Y_\alpha+(1-v_0)X_\alpha],\\
 2A_2-3A_3&=1.6\alpha[(1-u)uY_\alpha+(1-v_0)v_0X_\alpha].
\end{aligned}
\]
Indeed multiply the sampled values by the first two cosines and the
sampled derivatives by the negative first two sines, using orthogonality
modulo five. Also $g(1/2)=A_0-A_2+A_4-2^{-\alpha}$ and
$g'(1/2)=2A_1-6A_3-2\alpha 2^{-\alpha}+10g(1/2)$.
Substitution at $\alpha=0.5,0.65$ gives lower bounds $2.827,3.168$
for the first ratio. For the other three ratios, substitution at
$0.65$ gives lower bounds $0.399,0.131,0.052$ and at $1$ gives
$0.337,0.103,0.038$ in the limit. At one differentiate numerator
and denominator in $\alpha$ since all vanish there and
$-0.037<A_3'(1)<-0.036$. The logarithm and exponential estimates
in Section~\ref{lift:sec} suffice for these substitutions.

It remains to bound $A_3$ and compare it with $T$. Write
\[
 A_3=0.16+0.32\big[(u-\alpha(1-v_0)v_0)X_\alpha
                 +(v_0-\alpha(1-u)u)Y_\alpha\big],\qquad
 W=\frac{1+\alpha-2\alpha^2}{4\alpha^2}.
\]
We prove $A_3<0.026$ and $F_0:=1+TW-110A_3>0$ by convexity.
All derivatives here are in $\alpha$. The third derivative
of $(a+b\alpha)c^\alpha$ is
$c^\alpha(\log c)^2[(a+b\alpha)\log c+3b]$.
For the $X_\alpha$ term the bracket decreases and stays positive,
so its contribution to $A_3'''$ is at least its value at one,
which exceeds $0.038$. For the $Y_\alpha$ term the bracket
increases from a negative value, so the contribution is bounded
below by its value at $1/2$, greater than $-0.012$.
Thus $A_3'$ is convex and is negative since
$A_3'(1/2)<-0.05$ and $A_3'(1)<0$. Hence $A_3\le A_3(1/2)<0.026$.

On $[1/2,3/4]$ we have $A_3''\le A_3''(3/4)<0.051$.
Since $T\ge3/2$ and $T,W$ are nonnegative, decreasing and convex,
\[
 F_0''\ge \tfrac32 W''-110\cdot0.051>3,\qquad
 W''=(6+2\alpha)/(4\alpha^4).
\]
Substituting $5/8$ gives $F_0>0.007$ and $|F_0'|<0.12$ there.
The quadratic lower Taylor bound gives $F_0>0.007-0.12^2/6>0$.
On $[3/4,1]$ the function $A_3$ is convex since $A_3''(3/4)>0.05$.
Its endpoint values are below $0.0117$ and equal to zero,
respectively. With $t=1-\alpha\le1/4$ this gives
$A_3\le0.0468t$. Since $W\ge0.75t+t^2$ by expansion, we have
$F_0\ge1-4.023t+1.5t^2>0$.
The scalar bounds here use the same logarithm and exponential
estimates as above. This proves \eqref{pent:bounds}.

\subsection{A check in four angular variables}

We prove \eqref{pent:finite} for both coefficient rows. Let $p_k^*=\sum_j z_j^k$
and $a=p_1^*$. Since $|S_3|\le5$, any failure of strictness requires
$V\le25/110$. By Cauchy's inequality
\[
 |a|\le\sqrt{5V}<1.07,\qquad
 |p_2^*|\le |S_2|+\sqrt{5V}
 \le 5\sqrt{1/2.82+5/110}<3.17 .
\]
We handle $|a|,|p_2^*|\le0.07$ analytically. Put $P_*=\prod_j z_j$
and let $\sigma_k$ be the elementary symmetric polynomial of degree
$k$ in the phases. As $\sigma_{5-k}=P_*\bar\sigma_k$ and
$2\sigma_2=a^2-p_2^*$, Newton's identities give
\[
 p_3^*+\tfrac32 P_*\overline{p_2^*}
 =\tfrac32 a p_2^*-\tfrac12 a^3+\tfrac32P_*\bar a^2,
 \qquad p_4^*=a p_3^*-\sigma_2p_2^*+\sigma_3 a-4\sigma_4 .
\]
Thus $|p_3^*|<0.121$ and $|p_4^*|<0.30$. For any unit complex
$\xi$, the sum of the squares of $\Re(\xi z_j^2)$ is at most
$(5+|p_4^*|)/2$. Hence
\[
 |S_3+\tfrac32P_*\bar S_2|
 \le\big(0.21245\sqrt5+\sqrt{(5+|p_6^*|)/2}
           +1.5\sqrt{2.65}\big)\sqrt V .
\]
Indeed the displayed Newton identity contributes at most
$(0.21+0.07^2/2)|a|$, and the other two terms follow by applying
Cauchy's inequality to $\sum_j(w_j-1)z_j^k$ for $k=3,2$,
projecting in the direction of this sum. Since $|p_5^*|\le5$,
the recurrence
$p_6^*=a p_5^*-\sigma_2p_4^*+\sigma_3p_3^*-\sigma_4p_2^*+P_* a$
gives $|p_6^*|<0.45$. The coefficient of $\sqrt V$ is below $4.58$,
so Cauchy's inequality gives $|S_3|^2\le2.82|S_2|^2+104V$
since $1.5^2/2.82+4.58^2/104<1$. Equality in
\eqref{pent:finite} requires $V=0$ and $S_2=0$. Then all the
$\sigma_k$ for $1\le k\le4$ vanish, so the phases are the roots
of $z^5=P_*$, as claimed.

\paragraph{Eliminating the weights.}
The remaining verification involves only four angles. Index the
phases by $0,\ldots,4$ and write $z_j=\exp(\mathrm i\theta_j)$.
Define
\[
 K(t)=b\cos(2t)-\cos(3t)+c\cos(4t)-d_5\cos(5t)+f\cos(6t),
 \quad R_i=\sum_j K(\theta_i-\theta_j).
\]
Let $Z$ have rows $(\cos\theta_j,\sin\theta_j)$ and let $\Pi$
subtract the mean of a vector of length five. For any fixed
$\lambda\in\R^2$ write
\[
 H_*=\Pi(R+Z\lambda)/104,\qquad
 F=25d_5+\sum_i(R_i+2(Z\lambda)_i)-104\|H_*\|^2 .
\]
It suffices to prove $F>0$ for one choice of $\lambda$ at every
remaining point. Indeed, subtracting the left side of
\eqref{pent:finite} from the right gives $110V+25d_5+\sum_{i,j}w_iw_j K(\theta_i-\theta_j)$.
Put $\delta_i=w_i-1$. The terms quadratic in $\delta$ from $K$
are at least $-5(1+d_5)V$ by Cauchy's inequality on the two negative
harmonics. Add $2\sum_i w_i(Z\lambda)_i=0$. Completing the square
using $\sum_i\delta_i=0$ and $110-5(1+d_5)>104$ gives the lower
bound $F$. The choice of $\lambda$ only affects the sharpness of the bound.

With $L=|\lambda_1|+|\lambda_2|$, put $P_0=2(25+L)/104$ and
\[
 D_0=175(1+2P_0)+L(1+P_0)+(76+L)^2/104.
\]
For a box of half-width $h$ in each of $\theta_1,\ldots,\theta_4$,
with $\theta_0=0$, we test at the center whether
\begin{equation}\label{pent:box}
 F>h\sum_{i=1}^4|\partial_i F|+4D_0 h^2 .
\end{equation}
Indeed $|K|<5$, $|K'|<12$, $|K''|<35$, so $|(H_*)_i|\le P_0$.
Writing $H_i^*=(H_*)_i$, we have
\[
 \tfrac12\partial_iF=(1-H_i^*)\partial_i(Z\lambda)_i
       +\sum_j (1-H_i^*-H_j^*)K'(\theta_i-\theta_j).
\]
In any angular direction $v$ of norm one the second derivative
of $F/2$ is
\[
 \sum_{i<j}(1-H_i^*-H_j^*)K''(\theta_i-\theta_j)(v_i-v_j)^2
 -\sum_i(1-H_i^*)(Z\lambda)_i v_i^2
 -\|\Pi(\dot R+\dot Z\lambda)\|^2/104 ,
\]
where dots denote derivatives in that direction.
Since $\sum_{i<j}(v_i-v_j)^2\le5$ and
$\|\dot R\|^2\le 4\cdot12^2\sum_{i,j}(v_i-v_j)^2\le76^2$,
this is at least $-D_0$. Taylor's theorem proves the test.

\paragraph{Exact verification.}
Rotate and order the angles with $\theta_0=0$ and the largest gap
last. This gap is at most $\pi$, since otherwise the phases lie
in an open semicircle, contradicting $S_1=0$. Reflect and renumber
if necessary so that the first gap is at most the fourth.
Then
\[
 \theta_4\ge\pi,\qquad \theta_1+\theta_3\le\theta_4,\qquad
 \theta_i+\theta_4\le2\pi+\theta_{i-1}\quad(1\le i\le4).
\]
For rational arithmetic put $\theta_i=\phi(t_i)$, where
$\phi(m+u)=m\pi/2+2\arctan u$ for integers $m$ and $0\le u\le1$.
Thus $e^{\mathrm i\phi(m+u)}=\mathrm i^m(1+\mathrm i u)^2/(1+u^2)$,
and $\phi$ is increasing and $2$-Lipschitz.

Start with the $35$ nondecreasing quadruples of unit intervals in
$[0,4]$. For intervals of length $1/n$ keep only nondecreasing
interval indices. Assign each $t\in[0,4]$ the index
$\min(\lfloor nt\rfloor,4n-1)$. This convention preserves order
and assigns every point to a child of its previous interval.
All bounds are taken on the closed intervals.
Discard a box if any gap constraint fails even with its left
side minimized and its right side maximized. To compare a sum of
two angles with a third, subtract the integer multiples of $\pi/2$
in $\phi$, then use the tangent addition formula on the half
angles. The two fractional half angles sum to less than $\pi/2$
when grid endpoints are written with fractional parts in $[0,1)$.
Thus after accounting for the quadrants these comparisons are
rational. Test at the images of interval midpoints, with $h=1/n$
as an upper bound for the angular displacements. Keep $\lambda$
fixed throughout each application of \eqref{pent:box}.
Skip boxes excluded by the bounds on $|p_k^*|$
or covered by the local proof, allowing $4kh$ for each center error
($k=1,2$), since each of four moving phases changes its $k$th
power by at most $kh$. For each coefficient row solve
\[
 (Z^\top\Pi Z)\lambda=Z^\top(104\mathbf1-\Pi R),
\]
where $\mathbf1$ is the vector of five ones. If the matrix is singular, set $\lambda=0$.
Otherwise, truncate each coordinate toward zero to a multiple of
$1/128$ and clip it to $[-128,128]$. If either row fails
\eqref{pent:box}, bisect all four intervals. The check ends after
$278\,259$ boxes, including all $17\,389$ subdivided boxes,
with $n\le1024$. The counter \texttt{leaves} in the code counts
boxes that are subdivided. To reproduce the check, remove the first
percent sign from each line between the program markers and run
\texttt{pent.cjs} with Node.js. The program clears denominators
and uses arbitrary-precision integers for the tests. Grid indices
and endpoint comparisons use only integers below $2^{35}$ in absolute
value, hence are exact as well. In the notation of the code,
$B$ clears the denominators of the kernel and its derivative.
The arrays \texttt{rr} and \texttt{dd} store $B R_i$ and
$B K'(\theta_i-\theta_j)$. After centering, \texttt{hh} stores
$520 B H_i^*$. Thus the first quadratic test uses $2600 B^2 F$,
and the final comparison is \eqref{pent:box} multiplied by
$2600 B^2 n^2$. This completes the proof of \eqref{pent:finite} and
Theorem~\ref{pent:main}.

\clearpage
\paragraph{Use of Artificial Intelligence.}
The authors used OpenAI's Codex to assist with reviewing the proofs,
deriving the explicit height formula in Section~\ref{pent:sec},
checking references and revising the exposition. Codex also helped
write and run independent checks of the numerical estimates and
reproduce the computer-assisted verifications. The authors are
responsible for the mathematical arguments, the computational
results and the final text.

\bigskip
\noindent\begin{minipage}{\linewidth}
\small
\textbf{Zhiqiang Xu}\par
State Key Laboratory of Mathematical Sciences, Academy of Mathematics
and Systems Science, Chinese Academy of Sciences, Beijing 100190, China.\par
School of Mathematical Sciences, University of Chinese Academy of
Sciences, Beijing 100049, China.\par
\emph{E-mail address}\quad
\href{mailto:xuzq@lsec.cc.ac.cn}{\texttt{xuzq@lsec.cc.ac.cn}}
\end{minipage}

\bigskip
\noindent\begin{minipage}{\linewidth}
\small
\textbf{Zili Xu}\par
School of Mathematical Sciences, Key Laboratory of MEA (Ministry of
Education), Shanghai Key Laboratory of PMMP, and Nantong Institute
for Applied Mathematics and Artificial Intelligence, East China
Normal University, Shanghai 200241, China.\par
\emph{E-mail address}\quad
\href{mailto:zlxu@math.ecnu.edu.cn}{\texttt{zlxu@math.ecnu.edu.cn}}
\end{minipage}

\end{document}